\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Finite Linear Programs for Simplicial Seminorms}}
\makeatletter
\def\l@section{\@tocline{1}{3pt}{1pc}{}{}}
\def\l@subsection{\@tocline{2}{0pt}{2.5pc}{4pc}{\small}}
\let\plainsectionentry\tocsection
\renewcommand{\tocsection}[3]{\@ifempty{#2}{\textbf{#3}}{\plainsectionentry{#1}{#2}{#3}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Or}{\operatorname{Or}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\suppfile}[2]{#2}
\begin{document}
\title{Finite Linear Programs for Simplicial Seminorms}
\author{Luca Blanchi}
\date{January 3, 2027}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
For a product of closed oriented hyperbolic surfaces, we give a single rational linear program that computes the simplicial seminorm of every homology class in a given degree. A retraction onto a finite complex of ranked trees extends the computation from the fundamental class to arbitrary linear combinations of products of surface classes. Given a rational polyhedral norm and a positive even degree, we construct a closed aspherical manifold whose homology in that degree, modulo classes of seminorm zero, realizes the given norm.

For $k$ surfaces let $C_k$ be the simplicial volume of their product divided by the product of their simplicial volumes. We prove $\log C_k = k \log k + O(k)$ and $5.97543658<C_3<5.97543908$.

Given finite presentations of word-hyperbolic groups and a degree $n\ge2$, we construct a linear program that approximates the seminorm on all degree-$n$ classes of their direct product within a factor of $1+\varepsilon$. We also prove that stable commutator length is computable in word-hyperbolic groups. On a fixed closed oriented hyperbolic surface, cutting along a separating curve gives a fully polynomial-time approximation scheme for both the relative seminorm in degree two and stable commutator length.
\end{abstract}
\maketitle

\section*{Introduction}

Arrange five closed oriented surfaces of genus two around a pentagon. Each edge determines a four-dimensional class in their product. Take the fundamental class of the two incident surfaces, divide by sixteen and insert points in the remaining factors. How much does it cost to represent the sum of the five classes?

Each edge costs $3/2$, so separate representatives cost $15/2$. Allowing maps from products of surfaces and charging the simplicial volumes of the domains reduces the infimum to $5/2$. With arbitrary real singular chains it drops to $9/4$. The last saving comes from a cycle with six terms in a finite complex of trees (Theorem~\ref{t9.5}).

In general the simplicial seminorm of a class $\alpha$ is the infimum
of the masses of all real cycles representing $\alpha$. A finite list
of simplices can provide representatives and hence upper bounds.
Even if the list suffices to compute homology, it may miss cheaper
representatives. We ask when one finite linear program gives the
correct cost for every class in a fixed degree.

The lower bound is the essential issue. We obtain it in two ways.
For products of surfaces we recover finite dual solutions on the
boundary without increasing their norm. For hyperbolic groups we
allow a loss of $1+\varepsilon$ and compute a radius within which
one can perform the optimization. The distinction is that in the
first construction the size of the program stays fixed as the error
in the proof tends to zero.

\subsection*{The exact program}

Let $X=\prod_{i=1}^r\Sigma_i$ be a product of closed oriented hyperbolic
surfaces. In degree $2m$ take the products of $m$ normalized fundamental
classes, with points in the remaining factors. These give coordinates
on homology modulo the kernel of the seminorm. In odd degrees the
seminorm vanishes. For the resulting norm $N_{r,m}$,
Theorem~\ref{t5.2} gives a rational linear program depending only on
$r$ and $m$. In particular the unit ball is a rational polytope.

In top degree the program of \cite{b4} has a single homology coordinate.
In intermediate degrees even knowing the cost of each coordinate
separately need not determine the cost of their sum, as the pentagon
illustrates. We record a tuple of boundary points by a ranked tree
in each factor. A contractive retraction onto the resulting finite
complex retains all evaluations by products of area classes.
The proof computes the least norm among bounded lifts and works
without assuming their uniqueness. The comparison theorem of
\cite{psComp} then identifies the same dual program with the norm
on the entire continuous bounded cohomology of
$\mathrm{PSL}_2(\R)^r$.

\subsection*{Unit balls and fundamental classes}

In degree four the sharp factor for a single product of two
degree-two classes is $3/2$ \cite{b20,b25,b3}. For sums with one index
in each of two disjoint blocks the norm is $3/2$ times the projective
tensor norm on the two coordinate spaces with the maximum norm
(Theorem~\ref{t9.3}). For equal block sizes a face of this mixed section is affinely
isomorphic to a correlation polytope. As the block sizes grow, deciding whether the seminorm
of a rational mixed class is at most $3/2$ is NP-complete
(Theorem~\ref{t11.1}). Conversely, by taking torus bundles over
products of surfaces we realize every rational polyhedral norm as
the whole normed quotient in any prescribed positive even degree
(Theorem~\ref{t12.2}).

For the fundamental class write
\[
 C_k=\frac{\|\Sigma_1\times\cdots\times\Sigma_k\|}
                {\prod_i\|\Sigma_i\|}.
\]
Gluing relative cycles on products of simplices gives an upper
bound. For a lower bound we construct forms supported near medians
of trees. Together they give
\[
 \frac{3\sqrt3}{4e^2}\le\liminf_k\frac{C_k^{1/k}}k
 \le\limsup_k\frac{C_k^{1/k}}k\le\frac{4\pi}e .
\]
For three factors we improve the bounds of \cite{b4} by closing
chains without changing their evaluation and by testing the dual
inequalities on individual types. Along every efficient sequence, the lower limit
of the sampled mass on fifteen types of cyclic orders exceeds
$99.9173\%$ (Theorem~\ref{ee:three}).

\subsection*{Effective approximation}

Given finite presentations of word-hyperbolic groups, a degree
$n\ge2$ and a rational $\varepsilon>0$, Theorem~\ref{t19.1} constructs
a rational polytope whose support function $m$ satisfies
\[
 \|\alpha\|_1\le m(\alpha)\le(1+\varepsilon)\|\alpha\|_1
\]
on the whole degree-$n$ homology of their direct product. Thus one
can decide vanishing on rational classes.

For one hyperbolic group, Mineyev's straightening \cite{b14} gives
bounded representatives of ordinary classes in degrees at least two.
We need norm control arbitrarily close to one. Theorem~\ref{t14.1}
compresses chains into a larger Rips complex while fixing a prescribed
initial complex. The same construction controls fillings and computes
stable commutator length to arbitrary absolute precision
(Corollary~\ref{t17.2}). For closed surface groups, this answers
the computability question recorded by Marchand \cite[p.~1]{b13}.
Whether the values are always rational remains open.

For products the
usual comparison with a tensor product would introduce a fixed loss.
Instead we sample ordered tuples so that the law of each face is
controlled separately. Applications include proportionality constants
for products of rank-one symmetric spaces and effective support
bounds for ideal cycles in the complex hyperbolic plane.

\subsection*{Relative classes on a surface}

On a fixed closed oriented hyperbolic surface, prescribe a finite
list of curves by nontrivial words of total length $\ell$. Cutting along a
separating curve gives a program for the relative seminorm in degree
two and for stable commutator length. Its construction takes time
polynomial in $\ell+1$, $1/\varepsilon$ and the bit length of the
precision (Theorem~\ref{ra:scheme}). For some lists there is an exact
formula. On a surface of genus two, for every sequence of odd integers
$h_i\ge3$ we construct filling geodesics $\gamma_i$ such that
\[
 \operatorname{scl}\Bigl(\sum_i b_i\gamma_i\Bigr)
       =\frac12\sum_i h_i|b_i|
\]
for every finitely supported real sequence $(b_i)$
(Theorem~\ref{rb:main}).

\subsection*{Guide to the proofs}

Part I gives the common framework.
Parts II--IV treat products of surfaces. For the pentagon, go from
Sections~\ref{sec:trees}--\ref{sec:exact} to
Sections~\ref{sec:simultaneous}--\ref{sec:four}. For the estimates
on $C_k$ go instead to Part IV and Appendix B. Parts V--VI treat
hyperbolic groups, using only Lemma~\ref{t4.2} from the construction
of the exact model. In Part VII, Section~\ref{ra:relative} also applies
Theorem~\ref{t14.1} to relative classes. The polynomial approximation
scheme in Section~\ref{ra:poly} uses the surface description of these
classes and does not require compression.

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents

\clearpage
\section*{Part I. From seminorms to linear programs}
We begin with a restriction on the support of a cycle. The first question is which homology classes survive the restriction. The second is how much more it costs to represent them. We give criteria for the second question in terms of cycles and in terms of dual certificates.

\section{Restriction to a finite complex}
All chains have real coefficients unless otherwise specified. The mass of a chain is the sum of the absolute values of its coefficients in the indicated basis. For a cycle $z$ and a chain $y$ put
\[
 \|[z]\|_{1,C}=\inf_u\|z+\partial u\|_1,\qquad
 \operatorname{Fill}_C(y)=\inf_{\partial v=y}\|v\|_1,
\]
with empty infimum $+\infty$. For singular chains the first quantity on the fundamental class of a closed oriented manifold $M$ is its simplicial volume $\|M\|$.

\begin{proposition}\label{t1.1}
Let $A\subset B\subset C$ be subcomplexes with the induced norms. If a chain map $P:C\to B$ fixes $A$ and $\|P_q\|\le L$, $L\ge1$, then for all $z\in Z_q(A)$ and $y\in A_{q-1}$,
\[
\begin{aligned}
 \|[z]\|_{1,C}&\le\|[z]\|_{1,B}\le L\|[z]\|_{1,C},\\
 \operatorname{Fill}_C(y)&\le\operatorname{Fill}_B(y)\le L\operatorname{Fill}_C(y).
\end{aligned}
\]
For finite coordinate bases with the mass norm and rational matrices these problems in $B$ are linear programs with rational optima on feasible rational data.
\end{proposition}
\begin{proof}
Apply $P_q$ to $z+\partial u$ or to a filling of $y$. Inclusion gives the other inequalities. Split signed coordinates into positive and negative parts.
\end{proof}

\subsection{The alternating bar complex}
For a finitely generated group $\Gamma$ with word metric $d$, let $C_q$ be generated by tuples $[x_0,\ldots,x_q]$ of elements of $\Gamma$, modulo permutation with sign. Repeated entries give zero. The differential is the alternating sum of deletions, with augmentation in degree zero when working on the resolution. Orienting each $(q+1)$-element set gives a basis. Its mass norm agrees with the quotient norm and with the norm of the signed average over permutations in the ordered bar complex. This average commutes with the differential.

Write $C_*[s]$ for the subcomplex on tuples of diameter at most $s$, and $V_*(s),V_*$ for its coinvariants and those of the full complex under left translation. Each orientable orbit contributes a unit generator. An orientation-reversing stabilizer kills the generator. Thus inclusions of radii remain isometric. At finite radius we can enumerate the orbits by normalizing the first entry to the identity, given a solution to the word problem.

Coning to a fixed vertex contracts the full augmented complex. Set stabilizers are finite, so the signed permutation modules are projective over $\R\Gamma$ by averaging with the orientation character. For ordinary homology and tensor products we omit the augmentation, so $\partial_0=0$. The quotient and signed average are contractive comparison maps of resolutions and induce inverse isometries on homology.

\section{Coordinates and duality}
\subsection{Comparing two programs}
Let $\theta:Z_n(C)\to V$ be onto a finite-dimensional vector space and vanish on boundaries. Write $p(v)=\inf_{\theta z=v}\|z\|$. Define $q$ similarly for a finite-dimensional model $D$ with coordinates $\psi$ onto $V$. We assume $p$ is a norm, passing first to the quotient by the common null space when necessary.

\begin{theorem}\label{t2.1}
For $L\ge1$ the following conditions are equivalent.
\begin{enumerate}
\item $p\le q\le Lp$.
\item Each model cycle can be realized in $C$ with the same coordinates and arbitrarily small excess cost. Each cycle in $C$ can be realized in $D$ with the same coordinates at most $L$ times as expensively.
\item For every $\lambda\in V^*$ the minimum extension norm of $\lambda\theta$ from cycles to chains lies between that of $\lambda\psi$ and $L$ times that value.
\end{enumerate}
In the first realization one may allow converging coordinates with no increase in the limiting upper cost.
\end{theorem}
\begin{proof}
The minimum in $D$ exists by compactness on bounded sets. This proves the equivalence of the first two conditions by taking infima. Hahn--Banach identifies the two extension norms with $p^*,q^*$. Polarity gives $q^*\le p^*\le Lq^*$. To correct a coordinate error $\sum b_j e_j$, fix cycles $z_j$ over a basis $e_j$ and spend at most $\sum|b_j|\|z_j\|$.
\end{proof}

\begin{lemma}\label{t2.2}
Suppose $\|Q_{j-1}\partial-\partial Q_j\|\le\eta_j$, and a chain map through degree $j-1$ satisfies $\|P_{j-1}-Q_{j-1}\|\le a_{j-1}$. Suppose each unit basis vector $\sigma$ in the mass norm gives a cycle $P_{j-1}\partial\sigma-\partial Q_j\sigma$ admitting a filling of mass at most $F_{j-1}$ times its mass. Then $P$ extends with
\[
 \|P_j-Q_j\|\le F_{j-1}(\eta_j+\|\partial_j\|a_{j-1}).
\]
\end{lemma}
\begin{proof}
Add such a filling to each column of $Q_j$, choosing zero for zero defects. Insert $Q_{j-1}\partial\sigma$ to estimate the defect. The operator norm is the supremum of column masses. This preserves any based subcomplex already fixed. For equivariance one can average over finite stabilizers with the orientation character.
\end{proof}

The distinction between filling before and after taking coinvariants will matter. In the full resolution every positive-dimensional cycle bounds. The same assertion on coinvariants would destroy the homology we wish to measure.

\subsection{Dual certificates}
Write $\overline H_q$ for ordinary homology modulo classes of zero seminorm. We complete the chains only in Section 10 and where explicitly indicated.
\begin{proposition}\label{t2.3}
For every cycle $z$,
\[
 \|[z]\|_1=\max_{\delta f=0,\ \|f\|_\infty\le1}f(z).
\]
A functional on homology bounded for the seminorm has a representing cocycle of the same norm.
\end{proposition}
\begin{proof}
Assign $\|[z]\|_1$ to $z$ and zero to boundaries. The distance formula bounds this functional by one. Extend by Hahn--Banach. For the second assertion start on all cycles.
\end{proof}

In a finite mass complex let $T$ be a matrix of cocycles giving coordinates. The primal and dual norms are
\[
 \min_{\partial x=0,\ Tx=a}\|x\|_1,\qquad
 \min_h\|T^t\lambda+\partial^t h\|_\infty .
\]
Indeed two extensions agreeing on cycles differ by a functional factoring through $\partial$. For fixed $a$ the dual problem maximizes $\lambda^t a$ subject to $\|T^t\lambda+\partial^t h\|_\infty\le1$. Rational data admit rational optima of equal value. At equality the dual cochain takes the coefficient sign on every occupied column. Deleting a row of $T$ leaves the coordinate free. Prescribing zero keeps the row.

For example, three cycles with the sole boundary relation $e_1+e_2-e_3$ give the norm $\min_t(|a-t|+|b-t|+|t|)$ in the first two coordinates. A median of $0,a,b$ minimizes this sum, giving $\max(|a|,|b|,|a-b|)$. Dropping the third generator preserves the individual basis norms but doubles the cost at $(1,1)$.

For rational inputs a rational bound $m/(1+\epsilon)\le p\le m$ decides vanishing. Given a first upper bound $B>0$, choose $\epsilon B$ smaller than the desired absolute accuracy and intersect the new interval with the first. Enumeration of representatives alone gives only upper estimates \cite{b26}.

There are two distinct finiteness assertions here. Once the matrix is known, a pair of rational witnesses can be checked by matrix multiplication and comparison of rational numbers. Constructing the matrix from a presentation is a separate problem. Even a modest radius can give exponentially many words. In Part VI we shall compute a radius without computing the real coefficients of the operators that justify it.

\subsection{Comparison maps}
The mapping theorem \cite{b9,b11} gives an isometric isomorphism in bounded cohomology for maps of connected CW complexes surjective on fundamental groups with amenable kernel. By Proposition~\ref{t2.3} every class keeps its seminorm under pushforward, even if ordinary homology is not mapped onto the target.

The Alexander--Whitney map $\operatorname{AW}$ on a product of simplicial sets uses all weak compositions $q=\sum q_i$. Row $i$ retains the interval of positions from $\sum_{j<i}q_j$ through $\sum_{j\le i}q_j$. The shuffle $\operatorname{sh}$ sums over monotone unit-step paths in the box of side lengths $q_i$, signed by the permutation of the steps from block order. The Eilenberg--Zilber theorem gives inverse maps on homology. Counting paths gives
$\|\alpha\times\beta\|_1\le\binom{p+q}p\|\alpha\|_1\|\beta\|_1$
in degrees $p,q$. Terms with a degree-one factor have zero seminorm since loops generate first homology and circles have self-maps of arbitrarily large degree.

\clearpage
\section*{Part II. An exact model for products of surfaces}
The finite complex records one tree for each surface. We first construct the complex and compare it with configurations on circles. We then pass from bounded cochains to ordinary homology. The last step runs in the other direction, turning a finite solution into geometric cycles.

\section{The complex of ranked trees}\label{sec:trees}

\subsection{Restriction and orientation}
Write $T_q$ for the set of planar trivalent trees with leaves labelled
$0,\ldots,q$ and a total order on the internal edges. For one or two
leaves take a point or a segment. A planar structure specifies a cyclic
order at each vertex. Reflection reverses all these orders.

Each internal edge splits the leaves into two sets of size at least two.
To restrict a tree, restrict its splits, discard those with a side of
size less than two and keep the largest rank among equal splits.
Geometrically, one suppresses bivalent vertices and assigns to each
resulting path the maximum of the ranks along it. Associativity of the
maximum makes successive restrictions consistent.

Set
\[
 C_q(r)=\mathbb R[T_q^r],\qquad A_q(r)=\operatorname{Alt} C_q(r),
 \qquad B_q=A_q(1).
\]
Permutations act on the positions in all rows at once. The boundary $D$
is the alternating sum of the deletions of one position. Normalized
alternation identifies the signed quotient isometrically with its image.
We have $B_0=\mathbb R v_0$, $B_1=0$ and $B_2=\mathbb R v_2$, where
$v_2$ is the alternating projection of a positive triangle. Let
$\operatorname{Or}$ be $+1$ on positively ordered triples and $-1$ on
negatively ordered triples. Its four-point identity gives $D_3=0$ in
one row. Indeed, listing the four leaves in cyclic order gives four
positive triangles before the boundary signs are applied.

\begin{theorem}\label{t3.1}
Let $\pi$ project $B_*$ onto its terms in degrees zero and two.
There is an operator $h$ of degree one and norm at most one with
$Dh+hD=1-\pi$.
\end{theorem}

\begin{proof}
Set $h=0$ through degree two. With at least four leaves, the
highest-ranked edge separates two cyclic intervals $U,V$. Choose a side
$U$, subdivide the edge, and attach a new leaf immediately before $U$
in the cyclic order. Give the edge towards $V$ the highest rank and the
edge towards $U$ the next highest. Preserve the relative order of all
other ranks. Put the new leaf first in the oriented list, alternate,
and average over the two choices of side. The rule respects signed
relabelling and has norm at most one.

Deleting the new leaf gives the identity. Deleting an old leaf on a
side with at least three leaves preserves the maximal split. Both new
edges survive, even if one absorbs a segment of lower rank. This gives
the same tree as inserting after deletion, with the opposite boundary
sign because the old position has moved by one.

On a side with just two leaves the leaves meet at the same vertex.
The two faces obtained by deleting one of them coincide upon identifying
the surviving leaves. Their ranks agree and the leaves were adjacent in
the cyclic order. This remains true after either insertion. For positions
$i<j$, reordering the two faces costs $j-i-1$ transpositions. Together
with the boundary signs this gives opposite signs. Thus these faces cancel
separately in $Dh$ and $hD$, including the case of two pairs in degree
three. The low degrees follow from the description of $B_*$ above.
Averaging with the conjugate by reflection makes $h$ reflection equivariant.
\end{proof}

\subsection{Repeated leaves}
A degeneracy should repeat a position without choosing a rank.
Accordingly, let $\widetilde T_q$ consist of trees with a surjection
from the positions onto their leaves, up to isomorphism preserving the
positions. Restricting and repeating positions gives a simplicial set.
Write $\widetilde C_q(r)=\mathbb R[\widetilde T_q^r]$.

\begin{lemma}\label{t3.2}
The inclusion $i:C_*(r)\to\widetilde C_*(r)$ admits a contractive
chain retraction $E$. Both maps commute with alternation and induce
inverse homology isomorphisms, also on the alternating summands.
\end{lemma}

\begin{proof}
At a leaf occupied by several positions, choose a uniform linear order
of those positions and replace the leaf by a rooted comb in that order.
Starting from the stem one meets one leaf at a time until the last two,
which share a vertex. The order fixes the planar embedding. Rank the
new edges in decreasing order away from the stem, above all old ranks.
Use a uniform random order of blocks for the different groups.
A singleton needs no new edges. For two original leaves join the stems,
taking the maximum along the resulting path. For one original leaf
forget the root of the comb. In every case drop the ranks of external
segments. Make all choices independently in the different rows.
Averaging defines a contraction $E$ with $Ei=1$.

A sublist of a comb is a comb in the induced order. Whenever edges
merge, the one nearest the root supplies the rank. If at least three
groups remain, the old tree restricts to their core and the new internal
edges still outrank it. For two groups their connecting edge is internal
only if both groups retain at least two leaves. The larger stem rank
then exceeds every old rank along the path. For one group the attachment
disappears, leaving the unrooted comb. The restricted linear orders and
the restricted block order are uniform. Thus all face laws agree exactly.

For a homotopy, add an auxiliary leaf to each group before sampling the
orders. Write $a_j$ for the auxiliary leaf of the group of position $j$
and $b_j$ for its individual leaf in each row. Restriction to the $a_j$
recovers the original repeated list and restriction to the $b_j$ has
law $iE$. Average the prism with terms
\[
 (-1)^j(a_0,\ldots,a_j,b_j,\ldots,b_q).
\]
The shared faces of successive terms agree for each sample. The other
faces agree in law by the restriction argument, dropping the auxiliary
leaf of any vanished group. Thus $DH+HD=iE-1$. Composing with
alternation on both sides gives the assertion on alternating summands.
\end{proof}

On the enlarged complex alternation itself is homotopic to the identity.
On the universal tuple of indices cone
$t-\operatorname{Alt}t-H_{q-1}Dt$ to the first position, starting with
$H_0=0$. Repetitions allow evaluation of the resulting index lists on
any tuple. The cone identity proves the assertion inductively.

\subsection{Homology in several rows}
For $I\subseteq\{1,\ldots,r\}$ let $\Theta_I$ be the alternating cup
product of the orientations in the rows of $I$, taken in increasing
order.

\begin{theorem}\label{t3.3}
The map
\[
 L=(\operatorname{Alt}^{\otimes r})\operatorname{AW}:
 A_*(r)\longrightarrow B_*^{\otimes r}
\]
induces an isomorphism on homology. In degree $2m$ the $\Theta_I$ with
$|I|=m$ give a dual basis. Homology vanishes in odd degrees and above $2r$.
\end{theorem}

\begin{proof}
Apply Eilenberg--Zilber to the enlarged complex and alternate in each
factor. The inclusions of the complexes without repetitions on both
sides induce isomorphisms by Lemma~\ref{t3.2} and K\"unneth.
The square commutes since Alexander--Whitney takes only sublists.

On the tensor product use
\[
 K=\sum_{i=1}^r\pi^{\otimes(i-1)}\otimes h\otimes 1^{\otimes(r-i)}
\]
with sign $(-1)^{q_1+\cdots+q_{i-1}}$ in the $i$th term on multidegree
$(q_1,\ldots,q_r)$. Differentials in other factors cancel, and telescoping
gives $dK+Kd=1-\pi^{\otimes r}$ with $\|K\|\le r$.
Write $t_I$ for the tensor with $v_2$ on $I$ and $v_0$ elsewhere.
By the windows in Alexander--Whitney the coefficient of $t_I$ in
$\pi^{\otimes r}Lx$ is $\Theta_I(x)$. In particular, for a cycle $x$
of degree $n$ we have
\begin{equation}\label{eq:trees}
 Lx=\sum_I\Theta_I(x)t_I+dw,\qquad
 w=KLx,\qquad \|w\|_1\le r\binom{n+r-1}{r-1}\|x\|_1.
\end{equation}
The binomial coefficient counts the weak compositions of $n$.
\end{proof}

Row reflections act on $t_I$ by the character $\chi_I$ given by the
product of the signs on $I$.

\section{A retraction on the boundary}\label{sec:retraction}

\subsection{From configurations to trees}
Put $G=\operatorname{PSL}_2(\mathbb R)^r$ and $B_\infty=(S^1)^r$.
The amenable boundary resolution computes continuous bounded cohomology
isometrically on
$\mathcal C^q=L^\infty_{\mathrm{alt}}(B_\infty^{q+1})^G$
with Lebesgue measure class \cite{b22,b28}. Let $A^*$ be the dual of
$A_*(r)$.

\begin{theorem}\label{t4.1}
There are contractive cochain maps
\[
 A^*\xrightarrow{J}\mathcal C^*\xrightarrow{R} A^*,
 \qquad RJ=1,
\]
equivariant under row reflections and permutations. The cochain
$J\Theta_I$ is the corresponding alternating cup of ideal orientations.
\end{theorem}

We construct $J$ as in the top-degree model of \cite{b4}.
Translate the Farey tessellation according to the invariant probability
on $\operatorname{PSL}_2(\mathbb R)/\operatorname{PSL}_2(\mathbb Z)$.
Its dual is a planar trivalent tree. Nested Farey intervals along a
ray shrink to a point, by the distance formula $1/(bd)$ for adjacent
fractions with denominators $b,d$ in a bounded chart. Almost surely no
point in a fixed finite list is a vertex of the tessellation. Distinct
points give distinct ends. Take their hull, suppress bivalent vertices
and truncate terminal rays to leaves. Mark all dual edges independently
and uniformly in $(0,1)$, ranking internal paths by their largest marks.
The paths are edge-disjoint, so ties have probability zero.
The type is measurable since separations are read from a countable
family of intervals.

Use independent samples in the different rows and average the evaluation
of a tree cochain. The maximum over merged paths is the maximum of
their maxima, giving exact face laws. A reflection symmetry of the
initial tessellation gives invariance in law under orientation reversal.
Cyclic order is preserved, proving the assertion on products.

\subsection{Almost equal marginals}
\begin{lemma}\label{t4.2}
For every positive integer $D$ and $\eta>0$ there is a finitely
supported rational probability on increasing lists of $D$ positive
integers such that the law of each sublist of length $j$ differs in
$\ell^1$ by less than $\eta$ from the law of the first $j$ entries.
\end{lemma}

\begin{proof}
Gravin, Sun and Tang \cite[Lemma 2.4]{GST} give a quantitative version. We recall the separation argument from \cite{b4}.
Associate to a list the vector of differences of Dirac masses between
each sublist and the initial segment of the same length, in the finite
sum of the corresponding $\ell^1$ spaces. If zero lay outside the closed
convex hull, strict separation would give a sum of differences of bounded
functions uniformly above some positive number. Round their values finely
enough that the total error is smaller than that number. For each length
colour subsets by the vector of rounded values. There are finitely many
colours. Successive applications of infinite Ramsey give an infinite set
homogeneous for every length. A list from it makes the rounded sum zero,
a contradiction. Approximate a finite convex combination by a rational one.
For rational tolerances, exhaustive enumeration and the strict tests
give an algorithm.
\end{proof}

\subsection{Coordinates near a degeneration}
Fix a maximum arity. Take $D$ at least the maximum number of internal
edges and assign the initial entries of a sampled list to those edges
in increasing rank. Given the indices $i_e$ and scales
$s_1<s_2<\cdots$, sample lengths $\ell_e$ independently and uniformly
on $[s_{i_e},2s_{i_e}]$. Root the tree at leaf zero, placed at infinity.
The first vertex has base zero and width one. The children of a vertex
of base $x$ and width $w$ have bases $x,x+w$ in planar order.
An internal child across $e$ has width $w\exp(-\ell_e)$ and a leaf is
placed at its base. For large $s_1$ the geometric tails are smaller than
the separation of the two children.

For an internal edge take the first leaves $a,b$ of the two subtrees
of its child, the first leaf $c$ of the other child of its parent, and
the root $d$. With $[ab]$ denoting a homogeneous determinant,
\[
 -\log\left|\frac{[ab][cd]}{[ac][bd]}\right|=\ell_e .
\]
Indeed the two affine distances are exactly the two widths. Conversely
the distances between first leaves recover all bases and widths after
normalization. This gives smooth coordinates with smooth inverse on the
chart. The laws are absolutely continuous on configurations modulo
positive projectivities. For three leaves there is one point in each
orientation and for one or two leaves a single orbit.

\begin{lemma}\label{t4.3}
For every restriction the induced law in these coordinates approaches
the law for the restricted tree in total variation, uniformly up to the
fixed arity, as $s_1\to\infty$, $\max_i s_i/s_{i+1}\to0$ and
$\eta\to0$.
\end{lemma}

\begin{proof}
The distance between finite leaves is the width of their lowest common
ancestor times $1+O_D(e^{-s_1})$. After division by this width each
remaining term contains at least one factor $e^{-\ell_e}$. The first
derivatives of the error obey the same bound. Absolute determinants
with the old root are one in this normalization.

In the negative logarithm of the cross-ratio, count the pairs $ab,cd$
entirely on the side of an old edge away from the root, and subtract the
corresponding count for $ac,bd$. This gives coefficient one for the
split $ab|cd$, minus one for $ac|bd$ and zero otherwise. The leaves
defining a new coordinate lie in the four branches at the ends of its
restricted path. Thus the nonzero coefficients are precisely the ones
along that path, all positive. This also covers a change of root.

For the largest-ranked edge $e$ of the path, the new coordinate satisfies
\[
 \ell'_e=\ell_e+b_e+E_e,\qquad
 b_e=\sum_{f\ne e\ \mathrm{on\ path}}\ell_f,\qquad
 |E_e|+\sum_f|\partial_{\ell_f}E_e|=O_D(e^{-s_1}).
\]
The paths are edge-disjoint. Condition on the indices and on all
lengths except the selected maxima. On the remaining box the map is
$z\mapsto z+b+E(z)$ with constant $b$. For large $s_1$ the derivative
of $E$ has norm less than one, giving injectivity, and the Jacobian is
$1+O_D(e^{-s_1})$. Points sent outside lie within strips of widths
$|b_e|+\sup|E_e|$ along the faces. The missing fraction of the box is
at most the escaping fraction plus the Jacobian error. Since
$b_e\le 2Ds_{i_e-1}$ whenever nonzero, change of variables bounds the
mass error by $O_D(e^{-s_1}+\max_i s_i/s_{i+1})$. The retained indices
depend only on the given ranks. Lemma~\ref{t4.2} adds at most $\eta$.
In the small arities only cyclic order matters.
\end{proof}

\subsection{Recovering the ranks}
For a quartet with adjacent pairs $a,b$ and $c,d$, let $L$ count the
sides of the translated tessellation separating the two pairs. Its laws
are uniformly tight on compact subsets of the space of nondegenerate
quartets modulo projectivities. Indeed, after normalizing three points,
the two arcs containing the endpoints of a separating side are uniformly
apart on the circle. All such sides meet a fixed compact subset of the
plane, so local finiteness gives an almost surely finite common bound.

As the cross-ratio length for $ab|cd$ tends to infinity, normalize
$a,c,d$ and let $b\to a$. Almost surely $a$ is not a Farey vertex.
Arbitrarily many nested intervals on its dual ray contain $a$ in their
interiors and exclude $c,d$. Any fixed number of them contain $b$ as
well once $b$ is sufficiently close. Thus $L$ diverges in probability,
uniformly beyond a length threshold, by bounding the probability that
the random threshold has yet to be reached.

Fix the finite law of indices. Choose $s_1$ large enough to recover all
quartet splits simultaneously with small error. Each relevant path has
cross-ratio length at least $s_1-O_D(e^{-s_1})$. These quartets determine
the tree, since a split is present precisely when all choices of two
leaves on each side give the prescribed separation. For each internal
edge choose a leaf in each of the four branches at its ends. On correct
recovery the Farey path for that quartet is the path for the edge and
the cross-ratio length is $\ell_e+O_D(e^{-s_1})$.

At each chosen scale take a uniform upper quantile of $L$, of error
$\eta$, on $[s_i-1,2s_i+1]$. Choose the next scale so large that with
probability at least $1-\eta$ its $L$ exceeds all earlier quantiles by
a factor $1/\eta$, also imposing $s_i/s_{i+1}<\eta$. Continue over the
finite range of indices. For two disjoint paths of lengths $L_e,L_f$
the conditional probability given the tessellation that the largest mark
lies on $f$ is $L_f/(L_e+L_f)$. A union bound over pairs recovers the
ranks without any independence assumption on the path lengths.

\begin{proof}[Conclusion of the proof of Theorem~\ref{t4.1}]
At step $k$ cover arities up to $k$ with total errors below $1/k$.
Symmetrize the laws in each row under relabelling and reflection and
use identical rules in all rows. Restriction of a uniform ordering is
uniform, so Lemma~\ref{t4.3} still applies. Write $\mu_t^k$ for the
product law associated to $t$. An essentially invariant function descends
almost everywhere to the orbit space by normalizing three points per
row and applying Fubini in the Haar measure class. Equivalently, lift
the laws using a positive probability density in the group variable.
The lifts and their face projections are absolutely continuous.
For a fixed free ultrafilter $\mathcal U$ put
\[
 Rf(t)=\lim_{\mathcal U}\int f\,d\mu_t^k ,
\]
using zero in the finitely many initial steps of insufficient arity.
This is well defined on almost-everywhere classes. Linearity of the
limit and the mass bound give a contraction. The marginal estimates
give $R\delta=\delta R$, and recovery in probability on each finite
type set gives $RJ=1$.
\end{proof}

\section{The exact program in homology}\label{sec:exact}

\subsection{The comparison kernel}
Let $\omega_i$ be the class of area divided by $\pi$ in row $i$.
The orientation cocycle represents its bounded lift $\omega_{b,i}$
by the prism between interior and ideal vertices. Indeed, sample each
ideal vertex independently from visual measure at its interior vertex.
Averaging the prism identity for normalized triangle area gives a bounded
coboundary, since coincidences at infinity have measure zero. By van Est, or by
computing the invariant forms on the symmetric space,
\[
 H_c^*(G)=\mathbb R[\omega_1,\ldots,\omega_r]/
 (\omega_1^2,\ldots,\omega_r^2),\qquad |\omega_i|=2.
\]
Write $\omega_I$ for the square-free monomials and $\omega_{b,I}$
for their bounded products.

\begin{lemma}\label{t5.1}
For $I\ne\varnothing$ the $\chi_I$-component of continuous bounded
cohomology vanishes below $2|I|$ and is spanned by $\omega_{b,I}$ in
that degree.
\end{lemma}

\begin{proof}
Use the total boundary resolution whose term in multidegree $(q_i)$
consists of essentially bounded functions on
$\prod_i(S^1)^{q_i+1}$ alternating in each row. Before taking invariants,
the terms are relatively injective by amenability of the boundary actions
and alternating projection. Integration in one position against a
probability in the Lebesgue class contracts each augmented row.
This operation preserves continuous vectors because the translates
of the integrating measure vary continuously in total variation.
Applying the row contractions successively, projecting earlier rows to
constants as in the tensor homotopy of Theorem~\ref{t3.3}, gives a
bounded contraction in each degree. One may rescale the norms degree
by degree for a strong resolution. Only algebraic comparison is needed
here. By uniqueness up to homotopy the comparison of resolutions
\cite{b28,b22} respects reflections.

In a single row the invariants in degrees zero, one and two are
respectively the constants, zero and the multiples of orientation.
Indeed distinct pairs can be interchanged, while distinct triples
have two oriented orbits. Fubini allows the remaining variables as
parameters. Every row on which reflection acts by a minus sign costs at
least two degrees. At equality only one multidegree and one dimension
remain, and the indicated product has nonzero ordinary comparison.
\end{proof}

Define $s(\omega_I)=\omega_{b,I}$. By Theorem~\ref{t3.3} and
Lemma~\ref{t5.1}, $R^*$ kills the kernel of comparison $c$. Indeed the
target in even degree has only characters of cardinality half the degree,
on which comparison is injective. In degree zero comparison is the identity.
Since $J^*$ sends the orientation products to their bounded lifts,
\[
 J^*R^*=sc,\qquad R^*J^*=1,\qquad
 H_{cb}^n(G)=sH_c^n(G)\oplus\ker c.
\]
The section is isometric for the norm on ordinary classes obtained by
taking the infimum over bounded representatives. All lifts have the same
image under $R^*$ and both maps are contractive. In particular $sc$ is
a contractive projection. The argument so far does not require injectivity of $c$.

\subsection{Coordinates and matrices}
Let $X=\prod_{i=1}^r\Sigma_i$ for closed oriented hyperbolic surfaces.
Set $u_i=[\Sigma_i]/\|\Sigma_i\|$ and write $u_I$ for the product with
points in the remaining factors. Since
$\|\Sigma_i\|=\operatorname{area}(\Sigma_i)/\pi$, we have
$\langle\omega_I,u_J\rangle=\delta_{IJ}$ for $|I|=|J|$.
Every remaining K\"unneth component has seminorm zero. Write
\[
 N_{r,m}(a)=\left\|\sum_{|I|=m}a_Iu_I\right\|_1,\qquad
 C_m=N_{m,m}(1).
\]

\begin{theorem}\label{t5.2}
In degree zero the seminorm is the absolute value of the augmentation.
For $n=2m$ with $m\ge1$,
\begin{align*}
 N_{r,m}(a)&=\min\{\|x\|_1:x\in A_n(r),\ Dx=0,\ \Theta_I(x)=a_I
 \text{ for all }I\},\\
 N_{r,m}^*(\lambda)&=\min_{h\in A^{n-1}(r)}
 \left\|\sum_I\lambda_I\Theta_I+\delta h\right\|_\infty .
\end{align*}
The balls are rational polytopes. The seminorm in every odd degree
vanishes identically.
\end{theorem}

\begin{proof}
Restriction to the product lattice does not increase the norm of
a bounded representative. Conversely, average cochains on the symmetric
space over the compact lattice quotient of $G$. This gives a contractive
transfer compatible with ordinary comparison. Compactness permits
averaging even unbounded continuous primitives locally on configurations.
Averaging is a left inverse to restriction on invariant classes.
For the comparison with discrete cochains, interpolate equivariantly
from a free orbit using a locally finite partition of unity and use the
prism between the vertex maps.

Thus the cost of each linear combination of area products equals its
cost on the lattice. Bounded functionals vanish on all components
containing a degree-one factor, so these exhaust the dual coordinates.
The isometric section above identifies their cost with the finite
cohomological norm. Duality on the finite complex gives the first
formula and attainment. Alternation, boundary and evaluation have
rational matrices.
\end{proof}

To generate the matrices, start with both orientations of a triangle,
insert a leaf along each edge in either planar position, enumerate
all internal rankings, and remove duplicates using splits and cyclic
order. Conversely one can delete the new leaf. Form $r$-tuples and
take the lexicographically least representative in each simultaneous
orbit. Discard orbits with an odd stabilizing permutation. Recompute the
representative and sign for each face. In degree four one may forget the
order of the two internal edges of each row, since each face has just one
internal edge. Choosing arbitrary ranks on each term and then alternating
lifts every cycle without increasing mass. In top degree one may also
project to the character of all row reflections, retaining the sole
coordinate.

For $|J|=m-1$ a useful special case is
\begin{equation}\label{eq:star}
 N_{r,m}\left(\sum_{i\notin J}a_i u_{J\cup\{i\}}\right)
 = C_m\max_{i\notin J}|a_i|.
\end{equation}
Here we identify coordinates with the corresponding combinations of
classes. Projection gives the lower bound. Take cyclic covers of the
variable surfaces with equal Euler characteristic. A common covering
surface maps diagonally with the desired signs, realizing each cube
vertex after normalization and multiplication by the fixed factors.
Mixed degree-one components cost zero. Convexity concludes the proof.
For $m=1$ the result is the maximum norm.

\subsection{Primal and dual certificates for two rows}
We recover the Bucher--Karlsson constant \cite{b20} directly from the
program. Write $[c,d]$ for the simultaneous alternating projection of
a pair of trees on five positions with cyclic orders $c,d$ and leaf
zero attached to the central vertex in each row. The other four leaves,
in successive pairs after zero, form the two terminal pairs. Set
\[
 X_0=[01234,02413],\qquad Y_0=[01234,03142].
\]
On each face normalize the first order to $0123$ and its split to the
pair $01$. Among such relabellings take the lexicographically least
second order and split, recording the pair containing zero. The ten
faces of $X_0,Y_0$ give the following three types.
\[
 A=(0132,02),\qquad B=(0213,02),\qquad C=(0213,03).
\]
Multiply the relabelling sign by the deletion sign. This gives
\[
\begin{array}{c|ccccc}
 \text{deleted position}&0&1&2&3&4\\ \hline
 X_0&B&-A&C&C&-A\\
 Y_0&B&-A&C&C&-A
\end{array}
\]
For example, deleting zero from $X_0$ leaves $0123$ and $1302$ after
renumbering. The pairs are $01,23$ and $13,02$ respectively. Rotating
the second word to start at zero gives $0213$. No simultaneous sign
change is needed. For any other deletion retain the terminal pair
missing the deleted leaf. Thus $D(Y_0-X_0)=0$.

For $\Theta=\operatorname{Alt}(\operatorname{Or}_1\smile
\operatorname{Or}_2)$, fixing the first order gives the distribution
\[
\begin{array}{c|rrrrr}
 120\Theta&-80&-40&0&40&80\\ \hline
 \text{multiplicity}&1&6&10&6&1
\end{array}
\]
on the $24$ second orders starting at zero. Sum over $\sigma\in S_5$
the sign times the orientations of $\sigma(0),\sigma(1),\sigma(2)$
in the first order and $\sigma(2),\sigma(3),\sigma(4)$ in the second.
The orientation of a triple is the sign of the order of its positions,
since cyclic rotation of three entries is even. The two extremes occur
at $X_0,Y_0$ respectively. Hence
\[
 x=\tfrac34(Y_0-X_0),\qquad \Theta(x)=1,\qquad \|x\|_1\le\tfrac32.
\]
The dual cochain $\frac32\Theta$ has norm one and pairs to $3/2$.
Thus $C_2=3/2$. Only ten faces enter the primal certificate, whereas
the dual test must cover all orders.

\subsection{The norm on continuous bounded cohomology}

For $G=\mathrm{PSL}_2(\R)^r$, the comparison map is an isomorphism
in every degree by \cite[Corollary 1.2]{psComp}. Hence $sc=1$.
It follows that $R^*$ and $J^*$ are inverse contractions, so
\[
 \left\|\sum_{|I|=m}\lambda_I\omega_{b,I}\right\|_\infty
 = N_{r,m}^*(\lambda),\qquad 1\le m\le r .
\]
Thus the second minimum in Theorem~\ref{t5.2} computes the norm
of every continuous bounded class of positive even degree.
For an irreducible torsion-free uniform lattice with $r\ge2$,
the same formula holds on restriction below degree $2r$ by the
isometric restriction theorem recalled in Section~\ref{sec:lattices}.
Only this identification with the full bounded cohomology uses
the comparison result of \cite{psComp}.

\section{From finite optima to geometric cycles}\label{sec:geometric}

\subsection{Moving the vertices inside}
We now turn a specified cycle $x$ of the program into cycles on $X$ of
mass at most $\|x\|_1+o(1)$ in the exact pure class. The ultralimit in
Theorem~\ref{t4.1} does not directly produce finite chains.

In row $i$ use tuples from a free orbit $\Gamma_i o_i$ in the hyperbolic
plane, modulo the lattice. Straightening by geodesic cones and equivariant
rounding of the vertices of a lifted simplex are contractions inducing
inverse homology maps by comparison of resolutions. We may therefore
work with measures on geometric tuples and round at the end.

At any fixed stage of the ideal construction the normalized supports
are compact among distinct configurations. There are finitely many
types and restrictions. For sublists with at least three entries the
changes of normalization range over a compact subset of the group by
continuous dependence on distinct triples. At $\infty$ in the half-plane
choose a random interior point
\[
 (x,y)=(\pm e^U,e^V),\qquad U,V\ \text{independent uniform on }[J,2J],
\]
with a fair independent sign. At other ideal points transport this law
by the rotation about $o_i$ carrying $\infty$ to the chosen point.
The samples approach the prescribed direction. For $g$ in a compact
set, the pushforward by $g$ differs in mass from the law at the image
point by $O(1/J)$ uniformly. Conjugating by the two rotations reduces
the comparison to $(x,y)\mapsto(ax+c,ay)$ with $a,a^{-1},|c|$ bounded
and $a>0$. Dilation shifts each logarithmic interval by $\log a$.
Horizontal translation costs at most $|c|$ times the variation of the
horizontal density, which is $O(e^{-J})$ including the four endpoint
jumps.

Choose $J$ after the ideal scales. Replace positions independently and
symmetrize under relabelling. Denote the one-row law by $b_q$ and their
product by $b$, extending linearly to chains. By Lemma~\ref{t4.3} and
the preceding comparison, for sublists of at least three positions the
error tends to zero uniformly against invariant Borel tests of norm at
most one. The mean normalized area of a positive triangle tends to one
by boundedness and continuity at distinct ideal vertices.

\subsection{Exact boundary correction}
Let $S_i$ average the rounded translates on the orbit against probability
Haar measure on $\Gamma_i\backslash\operatorname{PSL}_2(\mathbb R)$.
Choose Borel equivariant rounding of bounded displacement. Average
independently in each row for $S$. These maps on ordered tuples are
contractive chain maps. Compactly supported measures give finite chains
since one can take quotient representatives in a compact set and the
orbit is locally finite.

Let $f_i$ map $B_q$ into alternating orbit chains by $S_i b_q$ for
$q\ge2$, by the point in degree zero and by zero in degree one.
In degree two the boundary vanishes exactly. Indeed the alternating
average of any pair is zero by the half-turn about its midpoint.
The cycle $f_i(v_2)$ represents $c_i u_i$ with $c_i\to1$.
To see this apply the prism between the original and the rounded
vertices to the area cocycle. The difference is the coboundary of a
degree-one cochain whose alternating average is zero by the same
half-turn. The pairing thus equals the mean area before rounding.
In higher degrees the chain defects tend to zero by the face estimates.
Put $f=\bigotimes_i f_i$.

On ordered geometric tuples let
$P=\operatorname{sh}(\operatorname{Alt}^{\otimes r})\operatorname{AW}$.
With $*$ denoting prepending a vertex, the recursion
\[
 H_0=0,\qquad H_q(v)=v_0*(v-Pv-H_{q-1}\partial v)
\]
gives $\partial H+H\partial=1-P$, since the cone argument is a cycle
by induction. All vertices lie in the product of the original row
projections and
$\|H_q\|\le1+\|P_q\|+(q+1)\|H_{q-1}\|$.

For a cycle $x$ of degree $n=2m\ge4$ write
$Lx=t(a)+dw$ as in \eqref{eq:trees}, with $t(a)=\sum_I a_I t_I$.
We claim that
\[
 \|SH\partial b(x)\|_1\longrightarrow0,\qquad
 \|SPb(x)-\operatorname{sh}fLx\|_1\longrightarrow0 .
\]
For the first estimate, $SH$ is invariant and bounded. Replacing the
faces by separately sampled faces gives zero since $Dx=0$. For the
second, in each Alexander--Whitney term the rows are independent, and
averaging after the shuffle amounts to shuffling the averaged rows.
Windows with at least three entries admit the face comparison. On two
entries alternation followed by averaging gives zero, and a single
entry gives the point. If $\delta$ bounds the sublist errors, the two
costs are at most
\[
 (n+1)r\|H_{n-1}\|\delta\|x\|_1,\qquad
 \binom{n+r-1}{r-1}r^{n+1}\delta\|x\|_1
\]
by counting cuts and shuffles.

Now put
\[
 z=\partial SHb(x)+\operatorname{sh}\bigl(f t(a)+d f w\bigr).
\]
This is an exact cycle because the factors of $f t(a)$ are cycles
and the other terms are boundaries. Subtraction gives
\[
 z-Sb(x)=\operatorname{sh}\bigl(f t(a)+d f w\bigr)
             -SPb(x)-SH\partial b(x).
\]
Expanding the tensor differential bounds $\|df-fd\|$ in degree $n+1$
by $r(n+2)\delta$. By \eqref{eq:trees} the error on $w$ tends to zero.
The class of $z$ is pure with coordinates $a_I\prod_{i\in I}c_i$.
Add fixed cycles for $u_I$ multiplied by
$a_I(1-\prod_{i\in I}c_i)$. This costs $o(1)$ and gives the exact
class. In degree two use the diagonals of \eqref{eq:star} and correct
any mixed degree-one components by cycles of arbitrarily small mass.

For rational data include a fixed rational representative and a finite
chain witnessing the homology in the boundary equations. On these
supports the system is rational, so rational solutions are dense.
This argument gives no running time for sampling Haar translates.

\subsection{Prescribed degrees}
Set $v_I=\prod_{i\in I}\|\Sigma_i\|$. Consider maps $F:M^{2m}\to X$
from closed connected oriented manifolds with prescribed integer degrees
$d_I$ after projection onto the subproducts of $m$ surfaces.

\begin{theorem}\label{t6.1}
For $m\ge2$ the minimum of $\|M\|$ is $N_{r,m}((v_Id_I)_I)$.
If only some coordinates are prescribed, the stable minimum is the
value of the program retaining just those constraints. It is attained
after a common positive integer multiple of the prescribed degrees,
with cost divided by that multiple.
\end{theorem}

\begin{proof}
Functoriality gives the lower bound. A disjoint union of signed copies
of the subproducts represents the desired integral class. For zero use
a constant map from a sphere. Connect components by tubes mapped along
paths and take connected sums with copies of $S^1\times S^{2m-1}$
mapped through loops to obtain a surjection on fundamental groups.
Its kernel is finitely normally generated since both groups are finitely
presented, as seen by writing a presentation of the target on the same
generators. In dimension at least four general position gives disjoint
embedded circles for these generators. Their oriented normal bundles
are trivial over a circle. Surgery kills precisely their normal closure
by van Kampen and codimension at least three. The map extends over the
bordism since the image loops are nullhomotopic. The represented class
is unchanged, and the mapping theorem identifies the final volume with
its norm. This is the realization argument of \cite{b25} with the integral
representative supplied directly. For partial coordinates clear the
denominators of the degrees of a rational optimum.
\end{proof}

\clearpage
\section*{Part III. Applications and the geometry of the unit ball}
We apply the model first to lattices and then to sums of products. In degree four, the pentagon from the introduction separates the cost of a class from the cost of representing it by products. This leads to questions about the size of a program and the shapes of the unit balls it can describe.

\section{Lattices and arithmetic groups}\label{sec:lattices}

\subsection{A transfer criterion}
Let $\Gamma<G$ be a lattice. Suppose in a given degree that bounded
restriction is an isometric isomorphism and ordinary restriction is
injective on the area algebra. By naturality the bounded lifts of a
combination of area classes on the lattice are exactly the restrictions
of its bounded lifts on $G$. Every bounded functional on ordinary
homology arises in this way. Thus by duality the quotient by zero
seminorm has coordinates with norm $N_{r,m}$, or is zero if there
is no area monomial in the degree in question. Independence of the
finitely many coordinate functionals gives surjectivity onto the
coordinate space.

\begin{theorem}\label{t7.1}
For every compact quotient
$Y=\Gamma\backslash(\mathbb H^2)^r$ by a torsion-free lattice in $G$,
\[
 \overline H_{2m}(Y)\cong
 \left(\mathbb R^{\binom rm},N_{r,m}\right)
\]
isometrically. In odd degrees the quotient is zero. For manifolds with
factor permutations or reversals take the invariant subspace on the
finite regular cover preserving the oriented factors.
\end{theorem}

\begin{proof}
For irreducible lattices with $r\ge2$ use Monod's restriction theorem
\cite[Corollary 1.11 in the preprint]{b29} below degree $2r$. Bounded
transfer gives the isometry and ordinary transfer gives injectivity.
In top degree the comparison image has dimension one since the volume
class survives. Ordinary and bounded transfer determine its cost.
For a single surface the assertion follows directly.

In the reducible case pass to a finite cover that is a product of
irreducible quotients \cite{b31}. By K\"unneth and the product inequality
all components with a factor of zero seminorm disappear in the quotient.
The remaining area monomials are independent and descend when the
oriented factors are preserved. Transfer over the compact quotient gives
the costs of all their combinations. Finally, chain transfer divided by
the covering degree and projection are contractions. Their composite
upstairs averages over the deck group. This same average shows that
taking invariants commutes with the quotient by zero seminorm.
\end{proof}

\subsection{Relative classes at the cusps}
Let $Y$ be a Hilbert modular variety of degree $r\ge2$ for a torsion-free
finite-index subgroup. Truncating the cusps gives a compact classifying
space $W$ whose boundary components are aspherical, $\pi_1$-injective
and have amenable fundamental groups, by the Borel--Serre description
used in \cite{b27}. In passing to relative classes we need to control
the ordinary primitives at the cusps.

\begin{lemma}\label{t7.2}
If a continuous bounded cocycle $b$ of degree $n\ge2$ on $G$ is
ordinarily exact, its bounded relative lift for any finite list of
conjugates of the minimal parabolic $P$ is ordinarily exact in the
restriction cone. The same holds after restriction to the peripheral
subgroups of the lattice.
\end{lemma}

\begin{proof}
Write $b=\delta a$ for a continuous $a$ and choose a continuous bounded
$v$ with $\delta v=b|_P$ by amenability. Then $u=a|_P-v$ is a cocycle.
Restriction to the split torus $A$ induces an isomorphism in ordinary
continuous cohomology of $P$. Indeed for one affine factor the form
dual to dilation is closed and the differential of the form dual to
translation is, up to sign, their exterior product. By van Est and
products the resulting cohomology is $\bigwedge^*(\mathbb R^r)^*$.

For a Weyl representative $w$, conjugation on invariant homogeneous
cochains is homotopic to the identity by the prism $K_w$ of right
multiplication, which preserves boundedness. Restrict
$w^*a-a=\delta K_w a+K_w b$ to $A$ and subtract the difference of the
two pullbacks of $v$ along $A\to P$. This represents $w^*u|_A-u|_A$
modulo ordinary coboundaries by a bounded cocycle. Amenability of $A$
therefore makes $[u|_A]$ Weyl invariant. Independent coordinate
inversions have no common fixed vectors in positive exterior degrees.
Since $n-1>0$, we have $u=\delta t$ on $P$. In the cone with differential
$(a,t)\mapsto(\delta a,a|_P-\delta t)$, the pair $(b,v)$ is consequently
a boundary. Use the same $a$ and separate primitives for each conjugate,
then restrict to the lattice and its peripheral subgroups.
\end{proof}

\begin{theorem}\label{t7.3}
For $1\le m<r$ the map from absolute to relative homology gives
isometric identifications
\[
 \overline H_{2m}(W)\cong\overline H_{2m}(W,\partial W)
 \cong\left(\mathbb R^{\binom rm},N_{r,m}\right).
\]
In odd degrees from $3$ to $2r-1$ both quotients vanish. With $k$
cusps, the degree-one relative quotient is the hyperplane
$\sum_{i=1}^k b_i=0$ with norm $\frac12\sum_i|b_i|$. The top relative
fundamental class has norm $C_r\operatorname{Vol}(Y)/\pi^r$.
\end{theorem}

\begin{proof}
Relative and absolute bounded cohomology are isometrically isomorphic
in degrees at least two by \cite[Theorem 1.2]{b21}. Asphericity and
injectivity on fundamental groups allow the cone for the peripheral
groups to compute the cohomology of the pair. By Monod's restriction
theorem below $2r$ and Lemma~\ref{t7.2}, the comparison kernel on $G$
creates no additional ordinary relative classes.

For independence of the area products use coordinates $z_i=x_i+iy_i$
in the cusps. The form $\beta_i=dx_i/(\pi y_i)$ is invariant under the
affine cusp action, has bounded norm and satisfies $d\beta_i=\omega_i$.
Choose a smooth cutoff $\chi$ equal to one deep in the cusps and zero
off the collars. The forms $\omega_i^c=\omega_i-d(\chi\beta_i)$ are
closed and compactly supported. For $|I|=|J|=m<r$,
\[
 \int_Y\omega_I\wedge\prod_{j\notin J}\omega_j^c
 =\int_Y\omega_I\wedge\omega_{J^{\mathrm c}}
 =\delta_{IJ}\operatorname{Vol}(Y)/\pi^r .
\]
Each replacement changes the integrand by the differential of a bounded
form. Apply Stokes with exhaustion cutoffs having uniformly bounded
gradients supported in tails of volume tending to zero. The first
integral vanishes if the ordinary class is zero because the complementary
product has compact support. Thus the absolute area products, and hence
their relative lifts, are independent. The bounded lift costs agree and
duality gives the asserted isometries.

In degree one the boundary vector has mass at most twice that of a
representative. Paths between boundary components transport the positive
part to the negative part at half the mass. Classes with the same boundary
differ by an absolute class of seminorm zero. Finally the relative and
Lipschitz simplicial volumes agree by \cite[Corollary 1.4]{b39} and
finiteness in \cite{b27}. Lipschitz proportionality \cite{b27} compares
$Y$ with a closed product of surfaces, giving the top-degree formula.
\end{proof}

\subsection{Totally real fields}
Let $K$ be a totally real number field of degree $r$, let $S$ contain
all archimedean places and at least one finite place, and suppose $S$
is finite. Set $\Gamma_S=\operatorname{SL}_2(\mathcal O_{K,S})$.

\begin{theorem}\label{t7.4}
For $\Gamma_S$ the description of Theorem~\ref{t7.1} holds for homology
modulo zero seminorm in every degree. For $\operatorname{SL}_2(K)$
it describes all real homology. Extensions of totally real number fields
induce isometric embeddings on the latter spaces.
\end{theorem}

\begin{proof}
Borel and Yang \cite[Theorem 2.1 and equation (2) in its proof]{b19}
identify the ordinary cohomology of the rational points with the
continuous cohomology of the archimedean product and give injectivity
of archimedean restriction at the indicated arithmetic stages.
Bounded restriction is an isomorphism for $n<2(r+|S_f|)$ by
\cite[Theorem D bis]{b30}, where $S_f$ consists of the finite places
in $S$. It is isometric since the projection from the full local product
to the archimedean product has a section and lattice restriction has
bounded transfer. Finite central kernels do not affect either comparison.
The proper action on the product of planes and Bruhat--Tits trees gives
real cohomological dimension at most $2r+|S_f|$, strictly below the
threshold. Apply the transfer criterion.

In the directed union every finite chain and every finite boundary
relation occurs at some stage. Homology commutes with the direct limit,
and the cost of a class is the infimum of its costs in later stages.
Its coordinates have the same norm throughout. The ordinary isomorphism
of Borel and Yang rules out a residual kernel in the union.

For $K\subseteq L$ restriction of real embeddings is a surjection
$\phi$. The new coordinate $a'_J$ equals $a_{\phi(J)}$ if $\phi$ is
injective on $J$, and zero otherwise since repeated areas square to zero.
The same coordinate map is induced by repeating a common surface
diagonally. Projecting to one factor in each fibre gives a retraction,
and both maps are contractive.
\end{proof}

For an infinite totally real algebraic extension of $\mathbb Q$, take
the direct limit over finite subfields. In degree two the maximum norm
identifies this space with the locally constant functions on the inverse
limit of the sets of real embeddings. Compactness gives a finite cover
by cylinders on which any such function is constant. Approximation by
cylinder partitions identifies the completion with the continuous
functions in the uniform norm.

\section{The cost of simultaneous products}\label{sec:simultaneous}

\subsection{The surface seminorm}
For $m\ge1$ consider sums
$\alpha=\sum_j t_j(f_j)_*[P_j]$ by maps from products of $m$ closed
connected oriented surfaces. Following \cite{b23}, put
\[
 |\alpha|_S=\inf\sum_j|t_j|\,|\chi(P_j)|,\qquad
 D_m(\alpha)=2^m C_m|\alpha|_S.
\]
A hyperbolic surface has simplicial volume $2|\chi|$. Thus for products
of hyperbolic surfaces the normalized cost charges the simplicial volumes
of the domains. On an aspherical target, a spherical factor forces the
image of the fundamental class to vanish. A torus factor gives a class
of zero seminorm.

Given $\gamma:\{1,\ldots,r\}\to\{1,\ldots,m\}$ and signs $s_i$, form the
vector
\[
 v_I=
 \begin{cases}
  \prod_{i\in I}s_i&\text{if }\gamma|_I\text{ is bijective},\\
  0&\text{otherwise}.
 \end{cases}
\]
Let $P_{r,m}$ be the convex hull of these vectors and put
$M(\lambda)=\max_{v\in P_{r,m}}|\lambda\cdot v|$.

\begin{proposition}\label{t8.1}
On $X=\prod_i\Sigma_i$ the surface and simplicial seminorms have the
same kernel. In the coordinates $u_I$ the unit ball of $D_m$ is
$C_m^{-1}P_{r,m}$ and $D_m^*=M/C_m$.
\end{proposition}

\begin{proof}
In each target surface group the images of the source factors commute
pairwise. A nonabelian subgroup has trivial centralizer, since two
noncommuting elements have cyclic centralizers with trivial intersection.
If all images are abelian the total image is cyclic or trivial and the
area vanishes. Otherwise just one source factor contributes, and the
map to that row factors up to homotopy through it.

Divide the source fundamental class by the product of the simplicial
volumes of its surface factors. In row $i$ the resulting degree
coefficient is the ordinary degree times the target-to-source volume
ratio, hence a number $d_i$ of absolute value at most one. Set $d_i=0$
and assign the row arbitrarily if its area vanishes. Two rows coming
from the same source surface have zero area product. Taking independent
signs of means $d_i$ now expresses the coordinate vector as an average
of the displayed vectors. Conversely use a common covering surface
in each block, with the chosen orientations as in \eqref{eq:star}.
The diagonal maps realize the vector at cost $C_m$. An empty block
gives zero.

Every remaining K\"unneth summand has a positive even number of
degree-one factors. Pair them and represent each pair by a torus using
two loops. The other positive factors are surface fundamental classes.
These products have Euler characteristic zero and span the kernel.
\end{proof}

\subsection{A universal upper bound}
Let $Y_i$ be path-connected spaces and let
$\alpha_i\in H_2(Y_i;\mathbb R)$ have seminorm one. Write
$\beta(a)=\sum_{|I|=m}a_I\prod_{i\in I}\alpha_i$ in the product of
the $Y_i$, with points in the remaining factors.

\begin{theorem}\label{t8.2}
For every $a$ we have $\|\beta(a)\|_1\le N_{r,m}(a)$.
One choice of spaces and classes attains equality simultaneously for
all $a$.
\end{theorem}

\begin{proof}
For a rational class choose a rational cycle of nearly minimal mass
by approximation on the supports of a boundary relation. Clear
denominators and glue opposite occurrences of each parametrized edge.
Separating vertices by link components gives closed oriented surfaces.
On a component with $F$ triangles and $V$ vertices,
$-2\chi=F-2V$. Modulo classes of zero seminorm we may discard spheres
and tori. We have expressed the class as a positive combination of
images of normalized hyperbolic surface classes. The sum $M_i$ of
coefficients lies between the seminorm of the class and that seminorm
plus the chosen error.

Divide by $M_i$ and sample independently in the rows, using the same
surface in every monomial involving a given row. With coefficients
$a_I\prod_{i\in I}M_i$, the expected image equals the required class
modulo zero seminorm. Convexity bounds its cost by
$N_{r,m}((a_I\prod_{i\in I}M_i)_I)$. Approximate real classes in finite
dimensional subspaces spanned by rational classes, allowing their norms
to tend to one. The seminorms are continuous there and products are
continuous by the shuffle bound. Letting all errors tend to zero proves
the inequality. The surfaces themselves give equality.
\end{proof}

Equality also holds if each $\alpha_i$ is calibrated by a homomorphism
$\pi_1(Y_i)\to\operatorname{PSL}_2(\mathbb R)$ pairing to one with
normalized area, or by a sequence with pairings tending to one.
Indeed the bounded representatives of area products in the proof of
Theorem~\ref{t5.2} pull back to give the lower bound. Restriction of
continuous cochains to a discrete group does not increase the supremum.

\subsection{A local coboundary correction}
We need two estimates for products on five positions. The first
controls an entire rectangular family of products by a single bilinear
norm. The second can be applied independently to several pairs of
positions in a longer cup product.

\begin{lemma}\label{t8.3}
For bounded alternating two-cocycles $u,v$ with $\|v\|_\infty\le1$
there is a natural bounded alternating three-cochain $h(u,v)$, linear
in $v$, such that on every simplex with five positions
\[
 |6\operatorname{Alt}(u\smile v)-\delta h(u,v)|
 \le\frac25\sum_{|I|=3}|u(I)|.
\]
Here $u(I)$ denotes evaluation on the indicated face. The construction
is continuous in the face values and applies to the bar complex, singular
simplices and continuous bounded homogeneous cochains.
\end{lemma}

\begin{proof}
On four positions first let $v$ be the orientation of a cyclic order.
List the positions in that order by a permutation $\sigma$.
In this list put
\[
 x_j=(-1)^j u(\widehat j),\qquad L(x)=3x_0+x_1-x_2-3x_3,
\]
where $\widehat j$ means omission. For the left cyclic shift $R$ set
\[
 M(x)=\tfrac12\bigl(\max_a L(R^a x)+\min_a L(R^a x)\bigr),\qquad
 h(u,v)=\operatorname{sgn}(\sigma)M(x)/10.
\]
A rotation sends $x$ to $-Rx$ and changes parity. Reversal has even
parity and negates $M$. The expression is therefore well defined,
alternating in the labels and odd under reversal of $v$. The orders
$0123,0132,0213$ have values on increasing triples
\[
 (1,1,1,1),\qquad (1,1,-1,-1),\qquad (-1,1,1,-1).
\]
They form an orthogonal basis of the cocycle hyperplane. Extend $h$
linearly in $v$. Signed equivariance follows by uniqueness, and the
finite formulas give boundedness and continuity.

On five positions the vertices of the unit ball of alternating
two-cocycles are the cyclic orders. Indeed the coordinates
$y_{ij}=(1+v(0ij))/2$, $1\le i<j\le4$, satisfy the cube constraints and
\[
 0\le y_{ij}+y_{jl}-y_{il}\le1\qquad(i<j<l).
\]
Coherently orienting the faces of the tetrahedron puts two opposite
entries in each column of the latter constraint matrix. It is totally
unimodular as a directed incidence matrix. The vertices are integral,
and the resulting tournaments have no directed triangle, hence are
transitive. By linearity and relabelling it suffices to treat the order
$01234$.

On the face omitting $i$, list the positions from $i+1$ to $i+4$
modulo five. The reordering sign $(-1)^i$ cancels the coboundary sign.
Writing $x^{(i)}$ for the resulting vector gives
\[
 \delta h=\frac1{10}\sum_i M(x^{(i)}),\qquad
 6\operatorname{Alt}(u\smile v)=\frac1{10}\sum_i L(x^{(i)}).
\]
For the second identity, in coordinates
$u(012),u(013),u(014),u(023),u(024),u(034)$ the alternating product
on the left has coefficients $(1,-1,1,1,-1,1)$, by summing the
$120$ permutations as in Section~\ref{sec:exact}. Expanding
$u(abc)=u(0bc)-u(0ac)+u(0ab)$ in the sum of the five $L$'s gives
$(10,-10,10,10,-10,10)$.

Since $\sum_jx_j=0$, we have $L(x)-L(Rx)=8x_0$. The oscillation
over rotations is at most $8\sum_j x_j^+=4\sum_j|x_j|$. Thus
$|L-M|\le2\sum_j|x_j|$. Each triple occurs twice among the five
faces, which gives the claim after division by ten.
\end{proof}

\begin{corollary}[Bilinear estimate]\label{t8.4}
For finite families of bounded alternating two-cocycles,
\[
 \left\|\sum_j[u_j]\smile[v_j]\right\|_\infty
 \le\frac23\sup_\tau\sum_j|u_j(\tau)|\,\max_j\|v_j\|_\infty .
\]
In particular, for classes $c_i,d_j$ of seminorm at most one,
\[
 \left\|\sum_{ij} B_{ij}c_i\smile d_j\right\|_\infty
 \le\frac23\|B\|_{\infty\to1},\qquad
 \|B\|_{\infty\to1}=\max_{s_i,t_j=\pm1}s^{\mathsf T}Bt .
\]
\end{corollary}

\begin{proof}
Scale the $v_j$ by their largest norm, add the correcting coboundaries
of Lemma~\ref{t8.3} and count the ten triples. A pair of surfaces
already gives sharpness. For the matrix estimate take representatives
of cost at most $1+\eta$ and use $u_j=\sum_i B_{ij}c_i$ at the cochain
level. At each triple the vector of $c_i$-values lies in the cube
of radius $1+\eta$. Let $\eta$ tend to zero.
\end{proof}

\subsection{A pointwise decomposition by signed cuts}
Use the twelve cyclic orders on five labels up to reversal, represented
lexicographically by words starting at $0$ with second digit smaller
than the last. For $p\in S_5$ let $R_p$ send each basis vector to the
vector of the relabelled order, with a minus sign if it must be reversed.
Put
\[
 \Pi(T)=\frac1{120}\sum_p\operatorname{sgn}(p)R_p T R_p^{\mathsf T}.
\]
Let $K$ be the matrix of the alternating cup of the two orientations,
including the factor $1/120$. For $u=\sqrt5$ set $s=(a+ub)/10$ with
\begin{align*}
 a&=(10,5,0,10,10,0,10,10,10,10,-10,-5),\\
 b&=(0,-1,-4,0,0,4,0,0,0,-4,0,1).
\end{align*}
All entries of $s$ have modulus at most one and
\[
 K=(u-1)\Pi(ss^{\mathsf T}).
\]
For the $144$ entries work in $\mathbb Z[u]/(u^2-5)$. For each pair
$i,j$ sum over all $120$ permutations the sign times the orientations
of positions $012$ and $234$, then multiply by $100$. On the other
side sum the signed products of entries $i,j$ of $R_p(a+ub)$ and
multiply by $u-1$. The constant coefficients agree and all coefficients
of $u$ vanish. The appendix gives the integer check.

Pairing even and odd permutations expresses $\Pi(ss^{\mathsf T})$ as
an average of $(ww^{\mathsf T}-zz^{\mathsf T})/2$ with $w,z$ in the
cube. For a row with order $i$ sample signs $S,T$ of means $w_i,z_i$,
negating both for the reversed order. Sample independently across rows,
even for coinciding orders. The variables $x=(S+T)/2$, $y=(S-T)/2$
assign each row with a sign to exactly one of two blocks. For distinct
rows of types $i,j$ the expected cross term is
$(w_iw_j-z_i z_j)/2$. Thus on a single simplex every linear combination
of the pair evaluations is bounded by $(u-1)M(\lambda)$.

\begin{corollary}\label{t8.5}
For the classes of Theorem~\ref{t8.2}, with $k=\lfloor m/2\rfloor$,
\[
 \frac{m!}{C_m m^m}\left(\frac2{\sqrt5-1}\right)^k D_m(a)
 \le \|\beta(a)\|_1\le N_{r,m}(a)\le D_m(a),
\]
where $D_m(a)$ always denotes the surface model norm.
\end{corollary}

\begin{proof}
Choose norming alternating cocycles by Proposition~\ref{t2.3}.
In each monomial average over all $m!$ assignments of its distinct
indices to the slots of the cup. Group the slots into $k$ pairs and
possibly one singleton, alternating each pair before taking the cup
between groups. These operations preserve the cohomology class.

For a fixed simplex independently assign each row to each specified
pair of slots with probability $2/m$, or to the singleton, if present,
with probability $1/m$. Each ordered assignment survives the restriction
to compatible rows with probability $4^k/m^m$. In a pair of slots,
the unit cocycle polytope on the five positions allows us to sample
cyclic orders independently in the rows. Separate linearity suffices
since each row occurs at most once in a monomial. Passing to unordered
pairs gives multiplicity two, and the signed cut decomposition contributes
$\sqrt5-1$. Use independent decompositions for different pairs and
sample signs of the prescribed means in the singleton. The resulting
sum is a signed transversal tested by $\lambda$, of modulus at most
$M(\lambda)$. Undoing the survival probability and the symmetrization
bounds the supremum by
\[
 \frac{m^m}{m!}\left(\frac{\sqrt5-1}{2}\right)^k M(\lambda).
\]
The pairing with $\beta(a)$ is $\sum_I\lambda_Ia_I$ by cup and cross
product duality. Optimize in $\lambda$ and use Proposition~\ref{t8.1}.
The remaining inequalities follow from Theorem~\ref{t8.2} and the
definition of $D_m$.
\end{proof}

\section{The geometry in degree four}\label{sec:four}

\subsection{Bipartite blocks}
Work with ordered real singular chains on path-connected spaces, with
$\partial=\sum_{j=0}^q(-1)^j d_j$ in degree $q$. Alternation by signed
averaging over affine vertex permutations is a contractive chain
projection homotopic to the identity by the cone recursion on the
standard simplex. The homotopy is bounded in each degree. The same
holds in the ordered homogeneous bar complex.

For simplices of the same dimension write $\sigma\boxtimes\tau$ for
$t\mapsto(\sigma(t),\tau(t))$ and extend bilinearly. Pairs of simplices
correspond bijectively to simplices in the product, with simultaneous
faces. Let $|z|$ denote the chain of absolute coefficients in the
ordered basis.

\begin{lemma}[Synchronization]\label{t9.1}
Let $z,w$ be nonzero alternating chains of degree $q>0$ and masses
$a,b$ respectively. Then
\[
 Q(z,w)=z\boxtimes\frac{|w|}{b}+\frac{|z|}{a}\boxtimes w
\]
is alternating, projects to $z,w$, has mass $\max(a,b)$ and satisfies
\[
 \|\partial Q(z,w)\|_1\le\|\partial z\|_1+\|\partial w\|_1 .
\]
For cycles it represents the sum of the classes inserted in the two
factors using base points.
\end{lemma}

\begin{proof}
A transposition exchanges the positive and negative parts of each
alternating chain. Their coefficients sum to zero and each sign has half
the mass. Summing out one variable gives the asserted projections.
Relative to the independent probabilities $|z|/a,|w|/b$, the coefficient
is $aS+bT$ for independent fair signs $S,T$. Its expected absolute
value is $(a+b+|a-b|)/2$. Also
\[
 d_j z=(-1)^j d_0 z=\frac{(-1)^j}{q+1}\partial z
\]
by moving position $j$ to the front while preserving the order of the
other positions. Bounding the two terms on each face separately gives
the boundary estimate.

For cycles every proper face of the signed row vanishes. Hence all terms
of positive bidegree in both variables vanish in Alexander--Whitney.
The extreme terms give $z$ tensored with a probability on vertices and
a probability on vertices tensored with $w$. Each probability represents
the point class. Eilenberg--Zilber gives the result.
\end{proof}

\begin{proposition}\label{t9.2}
For $X=\prod_{i=1}^r X_i$, $q>0$ and
$\alpha_i\in H_q(X_i;\mathbb R)$, let $\iota_i$ be the inclusions.
Then
\[
 \left\|\sum_i(\iota_i)_*\alpha_i\right\|_1
 =\max_i\|\alpha_i\|_1 .
\]
The sum of the pure components is the range of a contractive projection
on homology modulo zero seminorm.
\end{proposition}

\begin{proof}
Projection gives the lower bound. Alternate nearly minimizing cycles
and iterate Lemma~\ref{t9.1}, inserting a point for any zero chain.
For the coordinate projections $p_i$, the formula bounds the norm of
$\sum_i(\iota_i)_*(p_i)_*$ by one.
\end{proof}

The same applies to disjoint blocks of factors. For a sum of K\"unneth
terms join by a hyperedge the indices of positive degree in each
surviving term. The norm is the maximum over the connected components.
Given inner polytopes $B_i$ with a common distortion $1+\epsilon$ on
the components, their product has the same distortion. Overlapping
supports require further estimates.

\begin{theorem}[Bipartite blocks]\label{t9.3}
In each of the groups $G_1,\ldots,G_m,H_1,\ldots,H_n$ choose a
degree-two class of seminorm one, denoted respectively by $a_i,b_j$.
For every real matrix $A$, in the product of all groups with points
inserted elsewhere,
\[
 \left\|\sum_{ij}A_{ij}a_i\times b_j\right\|_1
 =\frac32\pi_{\infty,\infty}(A).
\]
Here $\pi_{\infty,\infty}$ is the projective tensor norm on
$\ell_\infty^m\otimes\ell_\infty^n$, the gauge of
\[
 K_{m,n}=\operatorname{conv}
 \{st^{\mathsf T}:s\in\{\pm1\}^m,\ t\in\{\pm1\}^n\}.
\]
The formula holds also for path-connected spaces.
\end{theorem}

\begin{proof}
Choose norming alternating cocycles $c_i,d_j$ of norm one by
Hahn--Banach on cycles. Pull back to the product. For any $B$ of
$\infty\to1$ norm at most one, Corollary~\ref{t8.4} gives a class of
cost at most $2/3$ pairing to $\sum_{ij}A_{ij}B_{ij}$ by naturality
and cup--shuffle duality. Maximizing gives the lower bound. Conversely
each atom $st^{\mathsf T}$ is realized by the product of
$\sum_i s_i a_i$ and $\sum_j t_j b_j$. Both sums have norm one by
Proposition~\ref{t9.2}. Apply the product bound of Heuer and L\"oh
\cite[Corollary 2.11]{b25}, or Theorem~\ref{t8.2} with $C_2=3/2$,
and use convexity.
\end{proof}

The primal minimizes $\frac32\sum_{s,t} p_{st}$ subject to
$p_{st}\ge0$ and $\sum_{s,t}p_{st}st^{\mathsf T}=A$.
The dual maximizes $\frac32\langle A,B\rangle$ subject to
$s^{\mathsf T}Bt\le1$ for every sign pair. To prescribe only the
entries on a bipartite graph, delete the other primal equations.
This gives the cut polytope in sign coordinates. For a sparse matrix
with specified zeros those equations must be retained.

\subsection{From rectangular matrices to complete graphs}
Take $r\ge2$ unit degree-two classes $a_i$ on distinct factors.
For a symmetric zero-diagonal matrix $A$ put
$z_A=\sum_{i<j}A_{ij}a_i\times a_j$. Then
\[
 \tfrac32\pi_{\infty,\infty}(A)\le\|z_A\|_1
 \le3\pi_{\infty,\infty}(A).
\]
For the lower bound apply Corollary~\ref{t8.4} with the same list of
cocycles on both sides. Diagonal cups pair to zero, and the other
pairings give the sum over ordered pairs. For the upper bound project
onto a random cut, assigning each vertex independently to either side
with probability $1/2$. The rectangular submatrix has projective norm
at most that of $A$. Each edge survives with probability $1/2$, so
Theorem~\ref{t9.3} and convexity give the estimate.

For unit edge weights the exact value is
\[
 \left\|\sum_{i<j} a_i\times a_j\right\|_1
 =\frac32\frac{\binom r2}{\lfloor r^2/4\rfloor}.
\]
Averaging balanced cuts gives the upper bound. For the reverse let $J$
be the all-ones matrix, $d=0$ for even $r$ and $d=1$ for odd $r$, and
$b=(r^2+d)/(2r)$. For $B=J-bI$ and $z=|\sum_i s_i|$,
\[
 \|Bs\|_1=\begin{cases}
 rb-z^2&z\le b,\\
 (r-b)z&z\ge b .
 \end{cases}
\]
The maximum is $(r^2-d)/2=2\lfloor r^2/4\rfloor$, by taking the smallest
allowed $z$ in the first interval and $r$ in the second. The pairing
with the off-diagonal ones is $r(r-1)$. Apply Corollary~\ref{t8.4}.
The diagonal correction reduces the certificate norm without changing
the pairing.

\subsection{Four surfaces}
For coordinates on the edges of $K_4$ put
\[
 A=\max_e|a_e|,\qquad
 T=\tfrac12\max_\triangle\sum_{e\in\triangle}|a_e|,\qquad
 Q=\tfrac12\max_{C,\epsilon}\sum_{e\in C}\epsilon_e a_e ,
\]
where $C$ ranges over quadrilaterals and the four signs have negative
product.

\begin{theorem}\label{t9.4}
We have $N_{4,2}=D_2=\frac32\max\{A,T,Q\}$.
The ball has $56$ vertices and $68$ facets.
\end{theorem}

\begin{proof}
Projection onto a pair gives the $A$ bound. For $T$, row reversals and
a global sign make all three triangle coefficients nonnegative. The
preceding certificate for $r=3$ gives $\frac34\sum_{e\in\triangle}|a_e|$.
For $Q$ take the $2\times2$ sign matrix across the corresponding cut.
Its $\infty\to1$ norm is two since for each sign input one row vanishes
and the other has modulus two. The dual cocycle sees only the four
indicated coordinates even when the other two edges are present.

For the upper bound compute the polar of $P_{4,2}$. Its defining cuts
come from $32$ signed cuts of type $1+3$ and $24$ of type $2+2$.
All are vertices of $P_{4,2}$, since entries of modulus one must persist
in every summand of a convex combination and their connected graph fixes
the bipartition. The proposed polar vertices, scaled by two, are the
$12$ signed double coordinate vectors, the $32$ signed triangles and
the $24$ quadrilaterals of negative sign product.

Here is the finite completeness check. Order the six columns
lexicographically. For each candidate $f$ all $56$ scalar products
with the cuts are at most two and the active rows have rank six.
By symmetry it suffices to check three tangent cones. For five active
rows form the matrix $B$ and the vector $d_j=(-1)^j\det B_{\widehat j}$
for $1\le j\le6$, deleting column $j$. Discard zero, divide by the
greatest common divisor and test both directions. Keep a direction if
$v\cdot d\le0$ for every active row $v$. Removing duplicates gives
$16,15,16$ directions respectively. Each is a positive multiple of
the difference of another candidate and $f$. An extreme ray has at
least five independent active constraints, so no neighbour is missing.
The graph of the bounded polar is connected. The integer check in the
appendix therefore proves completeness. Proposition~\ref{t8.1} gives
the formula for $D_2$, and the lower bounds above give equality.
\end{proof}

For three factors the signed cut polytope is the convex hull of
permutations of $(\pm1,\pm1,0)$, the cube cut by $\sum_e|a_e|\le2$,
as one sees in each orthant. For two factors the constant $C_2$ suffices.

\subsection{The pentagon}
\begin{theorem}\label{t9.5}
On the sides of a pentagon, with diagonal coordinates zero and cyclic
indices,
\[
 N_{5,2}(a)=\tfrac32\max\left\{\max_i|a_i|,
 \tfrac12\max_i(|a_i|+|a_{i+1}|+|a_{i+2}|)\right\}.
\]
For $p=\sum_i u_{\{i,i+1\}}$ we have $N_{5,2}(p)=9/4$, whereas
$D_2(p)=6|p|_S=5/2$.
\end{theorem}

\begin{proof}
On five leaves it suffices to record the cyclic order and the single
leaf attached to the central vertex. The next four leaves in successive
pairs form the two terminal pairs. Take the simultaneous alternating
projection of the following signed sum. The last column lists the five
single leaves.
\[
\begin{array}{c|ccccc|c}
 \text{sign}& I&II&III&IV&V&\text{singles}\\ \hline
 -&01234&01243&02314&02413&04123&00000\\
 +&01234&01243&02413&01423&02314&02002\\
 -&01234&01243&03142&02431&04123&12143\\
 +&01234&01243&04132&01423&02134&10311\\
 -&01234&01342&01423&04132&03124&42223\\
 +&01234&01342&03241&03142&04123&02001
\end{array}
\]
Deleting $j$ leaves the split determined by a pair missing $j$.
For the single leaf both choices give the same split. Renumber the
survivors increasingly and record the pair containing zero. For each
of the $24$ simultaneous permutations rotate the orders to start at
zero and keep the least list with its sign, setting it to zero if both
signs occur. The thirty faces cancel. The ten cup evaluations in
lexicographic order are
\[
 (0,-8/3,8/3,0,-8/3,0,8/3,0,0,8/3).
\]
The support follows $1,3,2,5,4,1$ with positive sign product.
Reversing and permuting rows gives $(8/3)p$. Mass at most six gives
cost at most $18/8$ for $p$. The quadrilateral on four consecutive
vertices with fourth side zero gives the reverse inequality.

On an odd cycle, row reversals and a global sign make all coefficients
nonnegative. The coordinate and quadrilateral bounds still give the
claimed lower bound for unequal moduli. In the first orthant the proposed
ball of radius $3/2$ has constraints $0\le x_i\le1$ and
$x_i+x_{i+1}+x_{i+2}\le2$. Solving each independent system of five of
the fifteen equalities and retaining feasible solutions yields the
$21$ binary vectors with no three consecutive ones and the single
fractional vertex $(2/3,\ldots,2/3)$. The appendix gives the calculation.
The support of each binary vector is a disjoint union of stars. Use
their bipartitions and multiply all signs on each component, including
isolated vertices, by an independent fair sign. The average kills
entries between components and gives the prescribed vector. The cycle
above realizes the fractional vertex. Convexity proves the formula.

Finally $\ell(a)=2\sum_{\mathrm{sides}}a_e-\sum_{\mathrm{diagonals}}a_e$
has absolute maximum six on signed cuts. For a $1+4$ cut sum the
absolute weights. For $2+3$ fix the signs of the two vertices and
sum the absolute column totals on the other side. Adjacent vertices
give four or six, nonadjacent ones always six. Since $\ell(p)=10$,
Proposition~\ref{t8.1} gives $D_2(p)\ge5/2$. A singleton cut with
side and diagonal sums $2,-2$ and an all-positive cut with two
nonadjacent vertices on one side and sums $4,2$ give $(3/5)p$ after
averaging over rotations and taking equal weights. This proves equality.
Inclusion and projection preserve the separation upon adding factors.
\end{proof}

\subsection{Graphs and completions}
For a bipartite graph $G$ prescribe only the edge coordinates in the
surface product and minimize over all others. The quotient ball of radius
$3/2$ is $\operatorname{conv}\{(s_i t_j)_{ij\in E(G)}\}$.
Indeed projection onto the cross terms is contractive, being half the
difference between the identity and reversal of all rows in one block.
Now apply Theorem~\ref{t9.3}. For graphs with no $K_5$ minor the
Barahona--Mahjoub theorem \cite{b18} describes this polytope by
$|x_e|\le1$ and
\[
 \sum_{e\in C}\epsilon_e x_e\le |C|-2,\qquad
 \prod_{e\in C}\epsilon_e=-1
\]
on cycles. One can also derive these cycle inequalities by adding
chords and peeling off quadrilaterals, assigning opposite signs to
the two occurrences of a chord so that each piece has negative sign
product. For $K_{k,n}$ with $k\le3$ there cannot be five mutually
adjacent branch sets, since two would lie in the independent part
of size $n$. The chordless cycles are rectangles. Thus coordinate
and rectangle inequalities suffice for all $n$.

On paths with all other entries fixed to zero, the formula of
Theorem~\ref{t9.5} holds with consecutive triples taken without
wraparound, omitting the triple bound on shorter paths. Quadrilaterals
again give the lower bound. The matrix of triples has consecutive
ones in each row and is totally unimodular. In any square submatrix
take successive column differences, retaining the first column.
This preserves the determinant and leaves at most two nonzero entries
per row, of opposite signs if both occur. Expand along a row with at
most one entry or use the zero sum of the columns otherwise. Adding
coordinate constraints preserves total unimodularity. The vertices are
therefore binary and the star averaging argument applies. For three
consecutive unit edges free completion costs $3/2$, while prescribing
zeros elsewhere raises the cost to $9/4$.

\section{Surfaces with boundary and summable chains}

Write $\mathcal H_q(G)$ for reduced $\ell^1$-homology, the cycles in the completed bar complex modulo the closure of the boundaries. A finite cycle has the same distance to the boundaries as before completion, since the boundary is continuous and every summable primitive is a limit of finite ones. Thus $\overline H_q(G)$ embeds isometrically in $\mathcal H_q(G)$, but the latter can have additional classes. By Hahn--Banach two summable cycles define the same class precisely when all bounded cocycles have the same pairings with them. The shuffle map is bounded in fixed degrees, so the cross product descends to these quotients.

\begin{theorem}\label{t10.1}
For arbitrary groups and $\alpha\in\mathcal H_2(G)$, $\beta\in\mathcal H_2(H)$,
\[
 \|\alpha\times\beta\|=\frac32\|\alpha\|\,\|\beta\|.
\]
More generally, over all groups and all $k$ unit classes of degree two, the supremum of the product norm is the normalized cost $C_k$ for closed surfaces. It is attained on $(F_2)^k$ using the same normalized pair-of-pants class in every factor.
\end{theorem}

\subsection{Capping boundary components}

Let $S$ be a compact connected oriented surface with $\chi(S)<0$. Choose a relative fundamental cycle, fill its boundary in the summable chains of the individual boundary circles, subtract the fillings and divide by $2|\chi(S)|$. Denote the resulting class by $u_S\in\mathcal H_2(\pi_1 S)$. For closed $S$ use the same normalization of the fundamental class.

In the ordered bar complex write $[g\mid h]=[1,g,gh]$. The operator
\[
 s[g]=\sum_{j\ge0}2^{-j-1}[g^{2^j}\mid g^{2^j}]
\]
has norm at most one and $\partial s[g]=[g]$ by telescoping. On a circle this provides singular caps of mass at most three times the mass of the boundary chain. Indeed, choose lifts of the vertices and hence paths from the base point. Each edge, with the paths at its ends, is homotopic to the corresponding based edge. Triangulate this square into two triangles. The vertex paths cancel on cycles, and the series fills the based edges using straight simplices on $\mathbb R$ modulo $\mathbb Z$. The caps are unique modulo the closure of the boundaries by Hahn--Banach and vanishing of bounded cohomology in degree two for the circle. Changing the relative representative adds a boundary and a chain in the circles, so gives the same reduced class after capping.

\subsection{Transfer between lattices}

Uniformize the interiors of $S,T$ by lattices $\Gamma,\Delta<L=\mathrm{PSL}_2(\mathbb R)$, respectively. Choose a Borel retraction $r:L\to\Gamma$ equivariant for left translation by $\Gamma$. In ordered homogeneous coinvariants set
\[
 P_{\Delta\to\Gamma}[\delta_0,\ldots,\delta_n]
 =\int_{\Gamma\backslash L}[r(g\delta_0),\ldots,r(g\delta_n)]\,dg
\]
with Haar probability. This is a probability on a countable set of tuples modulo translation. The coinvariants remove the choice of representative for $\Gamma g$, and right invariance deals with simultaneous translation of the $\delta_i$. The operator is contractive and commutes with faces and degeneracies.

Its dual induces transfer from $\Gamma$ followed by restriction to $\Delta$. To compare with continuous transfer, use a partition of unity subordinate to local sections of $L\to\Gamma\backslash L$ to construct a continuous $\Gamma$-equivariant probability kernel on $\Gamma$. For each local section write $x$ as a left translate of its selected lift and put the corresponding partition weight on the translating element. Sample independently at each vertex. The expected prism between the Borel and continuous kernels, integrated over the quotient, is bounded in each degree and identifies the two maps in cohomology after restriction to the discrete group. For the continuous kernel, equivariant pullback followed by averaging is the usual transfer. Applied to a restriction from $L$, the same prism comparison with the identity shows that transfer is a left inverse to restriction.

For $\beta\in H_b^2(\Gamma;\mathbb R)$ write $\operatorname{tr}_\Gamma\beta=\tau(\beta)\kappa_L^b$ in the normalization of Burger--Iozzi--Wienhard \cite[(3.1) and Proposition~3.6]{b36}. Then
\[
 \langle\beta,u_S\rangle=\tau(\beta)/2.
\]
Indeed, the relative representative given by the isomorphism for amenable boundary \cite{b21} vanishes on the caps. On the compact core of the cusped surface the pairing with the relative fundamental class is $\tau(\beta)|\chi(S)|$ by the cited formula. In the closed case the same equality follows by averaging in top degree and applying Gauss--Bonnet.

Consequently $P_{\Delta\to\Gamma}u_T=u_S$ by reduced duality. In a product take independent sections and Haar samples across factors, using the same Haar sample at all positions of a given factor. The product transfer then commutes with shuffles, including the repeated positions, and preserves the point class. Applying it in both directions gives equality of norms for all combinations of partial products of the normalized classes. In particular $\|u_S\|=1$, and the product of two such classes costs $3/2$ by Bucher--Karlsson \cite{b20}.

\subsection{Density with control of mass}

Approximate a summable two-cycle $z$ in the ordered bar complex by finite rational chains $c$. Their boundaries tend to zero in mass. Clear denominators by $D$ and pair equal parametrized edges with opposite signs as far as possible. Separate the components of each vertex link. This gives compact oriented surfaces mapping to the classifying space with a total of $F=D\|c\|_1$ triangles and $b=D\|\partial c\|_1$ free edges. Use the simplicial bar model, allowing degenerate simplices in the unnormalized complex. With the canonical lift of the vertex of the classifying space the singular-to-bar comparison recovers the original tuples. The same comparison is contractive on the caps. Naturality on classes under the induced homomorphism follows from the prism between choices of lifts.

The sum of the capped fundamental classes pushed forward and divided by $D$ thus differs from $[z]$ in reduced norm by at most $\|z-c\|_1+3b/D$. Components with nonnegative Euler characteristic contribute zero by amenability of their fundamental groups. For each remaining component,
\[
 2|\chi|=F_{\mathrm{comp}}+b_{\mathrm{comp}}-2V_{\mathrm{comp}}
\]
with $V_{\mathrm{comp}}$ the number of vertices. The sum of the coefficients in units of $u_S$ is therefore at most $\|c\|_1+\|\partial c\|_1$. Taking nearly optimal representatives and rescaling if necessary shows that the unit ball is the closed convex hull of zero and the images of the normalized classes.

\begin{proof}[Conclusion of the proof of Theorem~\ref{t10.1}]
Multilinearity, continuity of the shuffle and transfer give the upper bound $C_k$. For two factors choose norming bounded cocycles by Hahn--Banach in the completion and apply Corollary~\ref{t8.4} to their pullbacks. The pairing with the cross product gives the reverse inequality. The product of pairs of pants realizes $C_k$ by transfer, with fundamental group $(F_2)^k$. The class $u_S$ in $\mathcal H_2(F_2)$ cannot come from ordinary $H_2(F_2;\mathbb R)$, which vanishes.
\end{proof}

Two chain-level consequences will be useful. First, the maximum formula of Proposition~\ref{t9.2} for pure components in a common positive degree persists in reduced $\ell^1$-homology. For nonzero alternating cycles $z,w$ of masses $a,b$ use the synchronized chain $z\boxtimes |w|/b+|z|/a\boxtimes w$ of Lemma~\ref{t9.1}. In ordered coinvariants alternation balances the two signs, so its mass is $(a+b+|a-b|)/2$. Each face of an alternating cycle vanishes since $d_jz=(-1)^j\partial z/(q+1)$. Thus the synchronized chain is a cycle and all mixed Alexander--Whitney terms vanish. The two extreme terms recover the desired classes. All sums converge absolutely and the shuffle and Eilenberg--Zilber homotopy are bounded in fixed degree. Iterate and use the projections for the reverse bound.

Second, in $F(a,b)$ take $p=[a\mid b]$. For a suitably oriented pair of pants,
\[
 [p-s\partial p]=2u_S.
\]
Choose paths to the base point and parametrize the peripheral components by $[a],[b],-[ab]$, reversing the parametrization of the third. Adjust the relative fundamental cycle within the boundary circles to have precisely that boundary. In the bar complex its difference from $p$ is a finite cycle and hence bounds since ordinary $H_2(F_2;\mathbb R)=0$. The three capping series map to the indicated series by naturality. Pushing forward along $F_2\to G$ shows that the class of $[g\mid h]-s\partial[g\mid h]$ has norm at most two for every group $G$. The chain itself has the immediate mass bound four.

\section{Complexity at fixed relative error}

Take two blocks of $n$ copies of the closed surface of genus two, each fundamental class divided by four. The input consists of $n$ and a rational matrix of mixed coordinates between the two blocks. This description uses the factors, without requiring a polynomial-size triangulation of the entire product.

\begin{theorem}\label{t11.1}
In this family deciding whether the seminorm is at most $3/2$ is NP-complete. An exact linear extended formulation of this ball requires at least $(3/2)^{n-1}$ inequalities. More generally, if $C\ge1$ and $K_{n,n}\subseteq P\subseteq CK_{n,n}$, every extended formulation of $P$ with $L$ inequalities satisfies
\[
 \log(2+L)\ge c(n/C^2)^{1/3}
\]
for an absolute $c>0$.
\end{theorem}

By Theorem~\ref{t9.3}, $K_{n,n}$ is the ball of radius $3/2$. Multiply its coordinates by $2/3$ for the unit ball. The obstruction applies to larger models admitting this section by linear equations. It concerns a simultaneous formulation for all classes, leaving open algorithms that change the program for each input.

\begin{proof}
\emph{Exact formulations.}
On the face $\sum_i X_{ii}=n$ of $K_{n,n}$ the sign vertices $st^{\mathsf T}$ have $s=t$. Indexing from zero, the formulas
\[
 p_i=(1-X_{0i})/2,\qquad
 p_{ij}=(1-X_{0i}-X_{0j}+X_{ij})/4\qquad (1\le i<j<n)
\]
identify this face affinely with the correlation polytope on $n-1$ binary variables. The first formula applies to every $1\le i<n$. On vertices these are the moments of $x_i=(1-s_0s_i)/2$, and the formulas are invertible on the face. The exponential lower bound follows from Kaibel--Weltge \cite{b32}. The sign formulation itself uses $2^{2n-1}$ nonnegative variables, so the exponential order is sharp.

\emph{Membership.}
In the context of Pitowsky's theorem \cite{b34} we give the reduction explicitly to distinguish full from partial moment data. Given a graph with at least one vertex, take $m=3|V|$ events $X_{vc}$ for the possible choices of a colour, and one more event $B$. Set $p=1/(4m^2)$ and prescribe
\[
 \mathbb P(B)=p,\qquad \mathbb P(B\cap X_i)=p/3,\qquad \mathbb P(X_i)=mp.
\]
For distinct $X_i,X_j$ prescribe intersection probability zero for different colours of a single vertex or the same colour of adjacent vertices, and $p$ otherwise. On $B$ almost surely exactly one colour occurs at each vertex, giving a proper colouring. Conversely, use a proper colouring on $B$ with a uniform permutation of colours. Off $B$ fill the pair deficits by atoms with exactly the two indicated events true. The resulting marginals are at most $p/3+(m-1)p<mp$. Complete them with singleton atoms, then add the empty atom, possible since $p+m^2p<1$. All moments are specified and have polynomial bit size. The face identification gives the required instance. Membership in NP follows from Carath\'eodory's theorem and Cramer's rule applied to affinely independent sign vertices.

\emph{Approximate formulations.}
We adapt the method of Fawzi \cite[Theorem~2]{b33}. For a matrix $A$ of independent uniform signs the event $\|A\|_{\infty\to1}\le4n^{3/2}$ has probability greater than $3/4$ by Hoeffding's inequality and a union bound over $4^n$ pairs. For all such $A$ and all signs $s,t$ the slack matrix admits a nonnegative factorization
\[
 M(A,s,t)=1-\frac{s^{\mathsf T}At}{4Cn^{3/2}}
 =\sum_{j=1}^R\lambda_j(A) f_j(s,t),\qquad R\le L+1 .
\]
Indeed, fix a lift of each $st^{\mathsf T}$ and apply Farkas' lemma to the valid inequality on the extension. A residual constant accounts for the extra term. Remove zero terms and normalize $\mathbb E_{s,t} f_j=1$. Then $\sum_j\lambda_j=1$ and $\lambda_j\|f_j\|_\infty\le2$.

Put $B_j=\mathbb E_{s,t} f_j(s,t)st^{\mathsf T}$. We claim $\|B_j\|_F\le c_0(1+\log\|f_j\|_\infty)$. For $\|U\|_F=1$ two applications of Khintchine's inequality with Minkowski in $L^{p/2}$ give
\[
 \|s^{\mathsf T}Ut\|_p
 \le c_1\sqrt p\left(\sum_i\|(Ut)_i\|_p^2\right)^{1/2}
 \le c_1^2 p\qquad(p\ge2).
\]
H\"older bounds $|\langle U,B_j\rangle|$ by $c_1^2p\|f_j\|_\infty^{1/p}$. Take $p=\max(2,\log\|f_j\|_\infty)$.

The $B_j$ are fixed before the choice of row. A second Hoeffding union bound gives a good $A$ with $|\langle A,B_j\rangle|\le\sqrt{2\log(8R)}\|B_j\|_F$ for every $j$. Multiply the factorization by $s^{\mathsf T}At$ and average. Since $\mathbb E(s^{\mathsf T}At)^2=n^2$, taking absolute values gives
\[
 \frac{\sqrt n}{4C}\le c_2\sqrt{\log(2R)}
 \sum_{j:\lambda_j>0}\lambda_j(1+\log(2/\lambda_j))
 \le c_3(\log(2R))^{3/2}.
\]
The last step uses the entropy bound on $R$ points. This proves the claim.
\end{proof}

\section{Realization by torus bundles}

\subsection{The subspace detected by area classes}

Let $p:E\to X$ be a principal torus bundle with integral characteristic classes $e_1,\ldots,e_k$. Take $X$ to be a compact quotient of $(\mathbb H^2)^r$ by a torsion-free lattice in $\mathrm{PSL}_2(\mathbb R)^r$, so that each oriented factor is preserved. This includes products of closed oriented hyperbolic surfaces. Write $\mathcal R$ for the area subalgebra in $H^*(X;\mathbb R)$ and $I$ for the ideal generated by the $e_j$ in the full cohomology ring.

\begin{theorem}\label{t12.1}
Projection gives an isometric identification
\[
 \overline H_{2m}(E)\cong
 \bigl(\operatorname{Ann}(\mathcal R^{2m}\cap I),N_{r,m}\bigr)
 \subseteq(\mathcal R^{2m})^* .
\]
In odd degrees the seminorm vanishes.
\end{theorem}

\begin{proof}
The homotopy sequence gives a surjection on fundamental groups with abelian kernel. Hence $\|\alpha\|_1=\|p_*\alpha\|_1$ by the mapping theorem. By Theorem~\ref{t7.1} it remains to compute the kernel of ordinary pullback on area classes.

Choose connections $\eta_j$ with $d\eta_j=p^*e_j$ using harmonic representatives for the characteristic classes. To obtain these curvatures, adjust any initial connections by pullbacks of primitives of the differences. The invariant forms on the total space form the algebra $\Omega^*(X)\otimes\bigwedge(\eta_1,\ldots,\eta_k)$ with this differential. Inclusion induces an isomorphism on cohomology since the connected torus acts trivially there and averaging supplies invariant primitives for exact invariant forms.

The base is compact K\"ahler. The $dd^c$ lemma in the formality proof of \cite{b24} gives quasi-isomorphisms
\[
 \Omega^*(X)\longleftarrow \ker d^c\longrightarrow H_{d^c}^*(X)
 \cong H^*(X;\mathbb R).
\]
The differential induced on the right vanishes, and harmonic representatives belong to the middle algebra. Extend both arrows by adjoining the exterior generators with the stated differentials. Filter by the number of exterior generators, in increasing order. On the associated graded complexes only the base differential remains, so the maps are quasi-isomorphisms there. Induction on the finite filtration gives the assertion for the extensions. Both arrows commute with inclusion of the base.

In the resulting model the term of a boundary with no exterior generators comes entirely from the part of the primitive containing one generator and has the form $\sum_j e_j b_j$. Conversely every such sum is the boundary of $\sum_j\eta_j b_j$. Thus the kernel is $I$. Dualizing the restriction to $\mathcal R^{2m}$ gives the indicated annihilator with its inherited norm.
\end{proof}

If $e_j=\sum_i b_{ji}\omega_i$, the equations are
\[
 \sum_{i\notin J}b_{ji}a_{J\cup\{i\}}=0,\qquad |J|=m-1 .
\]
Indeed, lifting a form and averaging its translates over $\Gamma\backslash G$ gives a projection to invariant forms. It commutes with the differential and multiplication by invariant forms. Hence every element of $I$ lying in $\mathcal R$ already has multipliers in $\mathcal R$.

\subsection{A contact example}

For a circle bundle over a product of $r$ surfaces with $e=\sum_i\omega_i$, use the symplectic curvature form representing this class. Then $\eta\wedge(d\eta)^r$ is nowhere zero, so the connection is a contact form. The total space is closed and aspherical. In the area algebra let $U$ denote multiplication by $e$ and $D$ its adjoint in the orthonormal monomial basis. On subsets of size $j$,
\[
 DU-UD=(r-2j)\mathrm{id}.
\]
Terms replacing one index by another occur in both compositions. The diagonal counts are $r-j$ and $j$. Taking the inner product with a vector gives injectivity of $U$ for $j<r/2$. Complementing subsets gives surjectivity in the remaining levels. Thus
\[
 \dim\overline H_{2m}(E)
 =\max\left\{0,\binom rm-\binom r{m-1}\right\}.
\]
For $r=4,m=2$ the equations force $a_{12}=a_{34}=x$, $a_{13}=a_{24}=y$, $a_{14}=a_{23}=z$ and $x+y+z=0$. In Theorem~\ref{t9.4} the triangle term is half the sum of absolute values, equal to their maximum. In each quadrilateral the two values occur twice each and one pair cancels. The norm is $\frac32\max(|x|,|y|,|z|)$ with hexagonal unit ball.

\subsection{Universal realization}

\begin{theorem}\label{t12.2}
For every finite-dimensional real normed space with rational polyhedral unit ball and every $m\ge1$ there is a closed oriented aspherical manifold whose entire homology in degree $2m$ modulo the kernel of the simplicial seminorm is isometric to the given space.
\end{theorem}

\begin{proof}
Rational facet functionals identify the space with a rational subspace $W=\ker B\subseteq\ell_\infty^r$. In dimension zero take $r=1$ and $B=(1)$. Use $r$ variable surfaces and $m-1$ fixed surfaces indexed by $J$. For each pair of distinct variable factors use as a characteristic class a product $x_i x_j$ of nonzero integral degree-one classes from the two factors. Multiplying by the product of intersection-dual classes $y_i y_j$ shows that the ideal contains $\omega_i\omega_j$. Add the combinations $f_\ell=\sum_i B_{\ell i}\omega_i$ after clearing denominators. These integral classes classify a principal torus bundle.

Projection to the multidegrees even in every factor commutes with multiplication by each $f_\ell$. For $x_i x_j$ a multiplier can give a nonzero all-even term only if it has degree one in both indicated factors and even degree in all others. The contribution is then a multiple of $\omega_i\omega_j$ times an area monomial. Hence the intersection of the ideal with the area algebra is precisely the ideal there generated by the variable pairs and the $f_\ell$.

Every degree-$2m$ area monomial involves at least one variable factor. Before the linear relations, exactly the monomials with all fixed factors and one variable survive. The remaining relations are the rows of $B$ multiplied by $\omega_J$. Theorem~\ref{t12.1} and \eqref{eq:star} give $W$ with norm $C_m\|\cdot\|_\infty$. Divide the initial embedding by $C_m$, positive and rational by Theorem~\ref{t5.2}. Asphericity follows from the homotopy sequence since both base and fibre are aspherical. The orientations of base and torus orient the total space.
\end{proof}

\section{How much do the norms of the factors determine?}

The norm of a single product of two classes of degree two follows from Theorem~\ref{t8.2} and Corollary~\ref{t8.4}. For sums of products it matters whether several functionals admit simultaneous lifts to cocycles of small norm. We show that even isometric finite-dimensional homology spaces can behave quite differently in products.

\subsection{Simultaneous representatives}

Suppose that $a_1,\ldots,a_r$ in $H_2(G;\mathbb R)$ span an isometric copy of $\ell_1^r$ with its usual basis. Put
\[
 \Lambda(G;a)=\inf\left\{\sup_\tau\sum_i |u_i(\tau)|:
 \delta u_i=0,\ \langle u_i,a_j\rangle=\delta_{ij}\right\},
\]
where $\tau$ ranges over ordered triples in the bar resolution. We may alternate all representatives. Each basis vector gives the lower bound one. If $\Lambda(G;a)=1$, then for arbitrary $b_i\in H_2(H;\mathbb R)$,
\[
 \left\|\sum_i a_i\times b_i\right\|_1=\frac32\sum_i\|b_i\|_1.
\]
Indeed, choose norming cocycles $v_i$ of norm at most one for the $b_i$. The sum of the cup products of the pullbacks of $u_i,v_i$ pairs with the displayed class to give $\sum_i\|b_i\|_1$. By Corollary~\ref{t8.4} its cohomology class has norm at most $2(1+\delta)/3$ for a choice within $\delta$ of the infimum. The reverse bound follows by the triangle inequality. For $r=2$, take the half-sum and half-difference of norming cocycles for $a_1+a_2$ and $a_1-a_2$. Their pairings with the basis vectors are forced by equality in the triangle inequality, and $(|x+y|+|x-y|)/2=\max(|x|,|y|)$ gives simultaneous control.

\subsection{A free product}

Let $D$ be the fundamental group of a fake projective plane \cite{b35}. This torsion-free uniform lattice in the isometry group of the complex two-ball has a finite classifying space with $b_1=0$ and $b_2=1$. It is hyperbolic by negative curvature, so a generator of real second homology has positive norm by Mineyev's theorem \cite{b14}. Use the same unit vector in each copy.

For $L_r=*_{i=1}^r D_i$ with $D_i=D$, the wedge of classifying spaces identifies second homology with the direct sum of the second homologies of the factors. Take the Bass--Serre tree of the star with trivial central group and leaf groups $D_i$. At each vertex $gD_i$ attach a leaf for every mark $(gd,i)$ with $d\in D_i$. The ordered tuples of marks give a free resolution. Equivariant maps in both directions between marks and group elements induce contractive comparisons, inverse up to prism homotopy.

The directions at $D_i$ towards its leaves are indexed by $D_i$, as are the directions towards central vertices. Project each mark to the index of the first edge on its path from $D_i$. Pull back a norming alternating cocycle along this projection and translate it to every vertex of type $i$. Invariance makes the translate independent of the coset representative. For any triple, only its median can see three distinct directions. Thus the sum over vertices of each type is pointwise finite, and the sum of absolute values over all types is at most one. On the faces of a quadruple only finitely many vertices contribute, so the sums are cocycles. Their restrictions to the marks at a vertex recover the original cocycle for that type and vanish for all others. Taking arbitrary signed sums gives both the $\ell_1^r$ norm and $\Lambda(L_r;a)=1$.

\subsection{Unbounded simultaneous cost}

For independent uniform signs $\epsilon_i$ put
\[
 \ell_r=\mathbb E|\epsilon_1+\cdots+\epsilon_r|
 =r\,2^{1-r}\binom{r-1}{\lfloor(r-1)/2\rfloor}
 \sim\sqrt{2r/\pi},
\]
by telescoping the binomial sum and applying Stirling's formula.
Let $S$ have as rows the $m=2^{r-1}$ sign vectors with first coordinate positive. Then $x\mapsto Sx$ embeds $\ell_1^r$ isometrically in $\ell_\infty^m$. By K\"unneth and Proposition~\ref{t9.2}, the latter is precisely the second homology of $D^m$. The column space is rational because the normalization is the same in every factor.

Realize the $m-r$ independent equations defining that space by circle bundles. After clearing denominators the equations are represented by integral cohomology classes. Pull back each bundle to the total space obtained at the previous step. With real coefficients the relevant part of the Gysin sequence for a step $E\to B$ is
\[
 0\to H^1(E)\to H^0(B)\xrightarrow{\smile e}H^2(B)
 \to H^2(E)\to H^1(B)=0.
\]
The Euler class survives in the quotient by its predecessors by independence. Thus $H^1$ stays zero and $H^2$ loses exactly one dimension. The final total space is closed and aspherical. Its fundamental group $\Gamma_r$ surjects onto $D^m$ with abelian kernel, and the kernel stays abelian after taking a product with any group. The mapping theorem identifies $H_2(\Gamma_r;\mathbb R)$ isometrically with the column space. Denote the column basis by $a_i$.

Write $N_{G,H}(T)$ for the norm of the sum of products with coefficient matrix $T$ in the indicated bases. By Theorem~\ref{t9.3},
\[
 N_{\Gamma_r,D^n}(T)=\frac32\pi_{\infty,\infty}(ST),\qquad
 N_{\Gamma_r,\Gamma_r}(T)=\frac32\pi_{\infty,\infty}(STS^{\mathsf T}).
\]
We decompose into atoms on the base of the bundle, with no need to lift the individual atoms.

In fact $\pi_{\infty,\infty}(S)=r/\ell_r$. For the lower bound use $\|S\|_{\infty\to1}=m\ell_r$ by sign symmetry and $\langle S,S\rangle=mr$. For the upper bound put $w_s=\operatorname{sgn}(s^{\mathsf T}\epsilon)$ for each row $s$, with value zero at a tie. The variables $s_j\epsilon_j$ are exchangeable, so summing over $j$ gives $\mathbb E w_s\epsilon_j=s_j\ell_r/r$. Thus $\ell_r S/r$ is an average of tensors $w\epsilon^{\mathsf T}$ with $w$ in the cube, themselves averages of atoms. Taking $T=I$ gives
\[
 N_{\Gamma_r,D^r}(I)=\frac{3r}{2\ell_r},\qquad
 N_{L_r,D^r}(I)=\frac{3r}{2}.
\]
The second equality uses the free product cocycles. Thus the ratio $\ell_r$ is unbounded, although the norms of the factors agree.

In fact $\Lambda(\Gamma_r;a)=\ell_r$. Pairing the cup sum with the class for $T=I$ gives $r\le (2/3)\Lambda(\Gamma_r;a) N_{\Gamma_r,D^r}(I)$. Conversely, pull back norming cocycles $c_s$ from the $m$ copies of $D$. The cocycles $u_i=m^{-1}\sum_s s_i c_s$ are biorthogonal to the $a_j$ since $S^{\mathsf T}S=mI$. Maximizing over signs gives $\sup_\tau\sum_i |u_i(\tau)|\le\ell_r$.

\clearpage
\section*{Part IV. Growth and concentration for products of surfaces}
Theorem~\ref{t5.2} computes each $C_k$ in principle. To estimate its growth we use two smaller constructions. A relative cycle on a product of simplices gives an upper bound by gluing. A lower bound comes from evaluating forms on the trees of Part II. The two estimates determine the leading term of $\log C_k$. For $k=3$ we return to the exact program and study which simplices an efficient cycle must use.

\section{A relative program for products}\label{s24}

To bound the cost of a cross product, fix one simplex in each factor. We ask how cheaply the product cell can be replaced by a chain whose faces permit gluing.

\subsection{The local norm and its transfer}

Let $Q$ be an oriented convex $n$-polytope. In the complex of ordered tuples of its vertices take the quotient by tuples contained in a proper face. Each tuple defines an affine simplex. Let $\omega_Q$ be oriented $n$-volume divided by the volume of $Q$. Define
\begin{equation}\label{eq-polytope-relative}
          v(Q)=\min\{\|z\|_1:\partial_{\mathrm{rel}}z=0,\ \omega_Q(z)=1\}.
\end{equation}
The dual maximizes $\lambda$ subject to $\|\lambda\omega_Q+\delta u\|_\infty\le1$ for some relative $(n-1)$-cochain $u$.

\begin{lemma}\label{t24.1}
The value of~\eqref{eq-polytope-relative} is the polytopal Gromov norm of~\cite[Definition 2.1]{b6}. It is rational and depends only on the face lattice.
\end{lemma}

\begin{proof}
Allowing arbitrary points of $Q$ as vertices gives the same value. Send each point to a vertex of its smallest face. This is contractive on chains, and the affine prism to the identity stays in the same face on boundary simplices, preserving degree.

The full tuple complex is a cone. The boundary subcomplex is covered by the tuple complexes of the facets, all nonempty intersections being cones. It has the homology of the same nerve as the triangulated boundary. Indeed the alternating resolution of this cover has at each tuple the exact augmented simplex complex on the facets containing it. Hence top relative homology has dimension one. A vertex triangulation with coherently ordered vertices gives a generator $z_0$ since $\omega_Q(z_0)=1$ and the determinant identity gives $\delta\omega_Q=0$. Replace the degree condition by $z=z_0+\partial_{\mathrm{rel}} w$. A triangulation obtained by coning recursively at the first vertex of each face depends only on the face lattice and an ordering of the vertices. This gives a rational program even for irrational coordinates.
\end{proof}

\begin{theorem}\label{t24.2}
For real homology classes $\alpha_i$ of degrees $p_i\ge1$ on arbitrary spaces,
\[
  \|\alpha_1\times\cdots\times\alpha_k\|_1
                 \le v\left(\prod_i\Delta^{p_i}\right)\prod_i\|\alpha_i\|_1 .
\]
\end{theorem}

\begin{proof}
Take a minimizing degree-one chain $z$ on $Q=\prod_i\Delta^{p_i}$ with no terms on the boundary. Assign each term of $\partial z$ to one facet containing it. Average the chain and the assignment together over the vertex permutations in each factor, weighting by the orientation sign on the product. Degree is preserved and mass cannot increase.

For fixed $i$, pull the assigned boundary pieces back by the increasing parametrizations of the facets in that factor. They now agree up to the incidence signs. Indeed the permutation taking the omitted index $j$ to $j'$ while preserving the order of the rest has sign $(-1)^{j+j'}$. Averaging the assignment resolves the ambiguity for terms lying on several facets.

Choose rational cycles in the factors, clear denominators and represent integral coefficients by oriented copies. In each factor pair equal parametrized faces with opposite signs and glue them. This gives finite cell complexes mapping to the given spaces. Put the averaged chain on each product cell with the cell sign. The assigned boundary pieces cancel. The resulting cycle represents the product of the original integral classes since it has the right local degrees and top homology injects into homology relative to the lower skeleton. Push forward and divide by the denominators. The mass is bounded by $\|z\|_1$ times the product of the initial masses.

On each finite support rational cycles are dense in real cycles, since the boundary matrix is integral. The ordinary chain cross product is continuous in the mass norm by the finite shuffle formula. Passing to the limit and taking infima proves the inequality.
\end{proof}

\subsection{A determinant-weighted chain}

Put $n=\sum_i p_i$, $N=n+1$ and
\[
 B_p(N)=\frac{\sqrt N}{\binom{N-1}{p}}
       \sum_{\substack{a_0+\cdots+a_p=N\\ a_j\ge1}}(a_0\cdots a_p)^{-1/2}.
\]
\begin{theorem}\label{t24.3}
For $Q=\prod_{i=1}^k\Delta^{p_i}$ with $p_i\ge1$,
\[
\begin{aligned}
 v(Q)&\ge \frac{n!\,N^{(k-1)/2}}{\prod_i p_i!}
          \prod_i\left(\frac{p_i+1}{N}\right)^{(p_i+1)/2},\\
 v(Q)&\le \sqrt{\frac{n!}{N}}\prod_i
          \left(\sqrt{\frac{\binom{n}{p_i}}{p_i!}}\,B_{p_i}(N)\right).
\end{aligned}
\]
\end{theorem}

\begin{proof}
Label the columns $0,\ldots,n$ and orient $H=\mathbf1^\perp\subset\mathbb R^N$ by the basis $(e_j-e_0)_{j=1}^n$ of volume $\sqrt N$. Let $P$ denote orthogonal projection onto $H$ and $[W]$ the coefficient of a top form relative to the oriented unit volume form of $H$.

\emph{Sampling.}
Independently in each row $i$, put $p=p_i$ and choose a uniform ordered composition of $N$ into $p+1$ positive parts. Colour the columns uniformly with the chosen counts $a_0,\ldots,a_p$. Each column specifies a vertex of $Q$, so the ordered columns define a simplex $\sigma$. Write $u_j$ for the indicator of colour $j$ in this row. Identify vectors with forms by the inner product and put
\[
 A_i=\bigwedge_{j=1}^p(u_j/a_j-u_0/a_0),\qquad
 Y_i=\bigwedge_{j=1}^p P u_j.
\]
The two lists are dual bases of the same subspace. The Gram matrix of the first is $\operatorname{diag}(1/a_1,\ldots,1/a_p)+\mathbf1\mathbf1^t/a_0$. Thus
\[
       \|A_i\|^2=N/\prod_j a_j,\qquad Y_i=A_i/\|A_i\|^2 .
\]
Consider the signed chain $z=\mathbb E([\bigwedge_i A_i]\,\sigma)$.

\emph{Interior cancellation.}
Condition on all columns except column $t$. If some colour is absent from the remaining columns of a row, the face lies in the boundary. Otherwise write $b_j$ for the remaining counts in a row. The conditional probability of inserting $j$ is proportional to $b_j+1$, since each full colouring has probability proportional to $\prod_j a_j!$.

Writing $w_j=u_j/a_j$, expand
\[
           A_i=\sum_{j=0}^p(-1)^j w_0\wedge\cdots
                           \wedge\widehat{w_j}\wedge\cdots\wedge w_p .
\]
Contract with $e_t$. The term omitting $j$ and inserting colour $l\ne j$ cancels in expectation with the term omitting $l$ and inserting $j$. For $j<l$ the signs are $(-1)^{j+l-1}$ and $(-1)^{l+j}$, the remaining factors coincide, and the insertion probabilities cancel the divisors $b_l+1$ and $b_j+1$. The conditional mean of $A_i$ therefore annihilates $Pe_t$, since every $A_i$ annihilates $\mathbf1$. Rows remain independent under this conditioning. The wedge of their means is a top form on $H$ annihilating the same nonzero vector $Pe_t$, hence zero. This proves cancellation for every interior face.

\emph{Degree and mass.}
Every endomorphism of $\bigwedge^p H$ commuting with permutations is scalar. Indeed extend it by zero on the orthogonal complement in $\bigwedge^p\mathbb R^N$. In the basis indexed by $p$-subsets, a transposition of two indices belonging only to the first set forces the corresponding matrix entry to vanish. Only diagonal pairs and pairs differing by one index remain. Each orbit contributes at most one scalar, since equivariance fixes the signs. The identity and orthogonal projection onto $\bigwedge^p H$ are independent for $1\le p<N$ and thus span the ambient equivariant endomorphisms. Both restrict to the identity.

Put $D_i=\binom n{p_i}$ and $m=n!/\prod_i p_i!$. By symmetry and trace one,
\[
 \mathbb E(A_i\otimes Y_i)=I/D_i,\qquad
 \mathbb E\left((A_i/\|A_i\|)^{\otimes2}\mid(a_j)_j\right)=I/D_i .
\]
In an oriented orthonormal basis the coefficient of a wedge expands over $m$ ordered partitions with signs. Multiplying two expansions and taking expectations leaves only equal partitions by the identities above and independence. Thus
\[
 \mathbb E\left(\left[\bigwedge_i A_i\right]\left[\bigwedge_i Y_i\right]\right)
 =\frac{m}{\prod_i D_i},\qquad
 \|z\|_1\le\sqrt{\frac{m}{\prod_i D_i}}\,\prod_i B_{p_i}(N).
\]
For the mass bound apply Cauchy--Schwarz to the wedge of the unit forms conditional on the counts, then use $\mathbb E\|A_i\|=B_{p_i}(N)$.

The determinant of the column differences is the evaluation of $\bigwedge_i Y_i$ on $(e_j-e_0)_{j=1}^n$. Since $\operatorname{Vol}(Q)=1/\prod_i p_i!$ in standard simplex coordinates,
\[
         \omega_Q(\sigma)=\frac{\sqrt N}{m}\left[\bigwedge_i Y_i\right],
         \qquad \omega_Q(z)=\frac{\sqrt N}{\prod_i D_i}.
\]
Dividing the mass by this positive degree gives the upper bound.

For the lower bound any simplex on vertices missing a colour has zero volume. Otherwise Hadamard's inequality applied to orthonormal bases in the planes of the simple forms and the arithmetic--geometric mean inequality give
\[
    |\omega_Q(\sigma)|\le \frac{\sqrt N}{m}
            \prod_i\sqrt{\frac1N\left(\frac{N}{p_i+1}\right)^{p_i+1}}.
\]
The reciprocal of the right side is feasible in the dual of~\eqref{eq-polytope-relative} with $u=0$.
\end{proof}

\subsection{Powers of polytopes}

For fixed $p$ the composition sum gives
\begin{equation}\label{eq-polytope-dirichlet}
 B_p(N)\sim p!\frac{\pi^{(p+1)/2}}{\Gamma((p+1)/2)}N^{-p/2}.
\end{equation}
Indeed, for $s$ parts the sum of the products of $a_j^{-1/2}$ is $O_s(N^{s/2-1})$. Start with $s=1$ and convolve with $a^{-1/2}$, splitting at $N/2$. For $s\ge2$ the contribution from any part at most $\delta N$, with $0<\delta<1/2$, is then $O_s(\sqrt\delta\,N^{s/2-1})$. Away from the boundary the Riemann sums converge. The Dirichlet integral with all parameters $1/2$ equals $\pi^{s/2}/\Gamma(s/2)$, proving~\eqref{eq-polytope-dirichlet}.

\begin{corollary}\label{t24.4}
For every convex polytope $Q$ of dimension $p\ge1$,
\[
              \log v(Q^k)=\frac p2 k\log k+O_Q(k).
\]
\end{corollary}

\begin{proof}
Triangulate $Q$ into $t$ simplices. Apply the gluing argument of Theorem~\ref{t24.2} on the product cells, leaving the exterior faces free, to get $v(Q^k)\le t^k v((\Delta^p)^k)$. The upper bound follows from Theorem~\ref{t24.3}, \eqref{eq-polytope-dirichlet} and Stirling's formula. Hadamard bounds the volume of each simplex in $Q^k$ by $(\sqrt k\,\operatorname{diam}Q)^{pk}/(pk)!$. Comparing with $\operatorname{Vol}(Q)^k$ gives the lower bound.
\end{proof}

In particular the coefficient for the cube is $1/2$. The program permits real coefficients of both signs, whereas a triangulation counts each simplex once.

\section{Growth for products of surfaces}\label{s25}

\begin{theorem}\label{t25.1}
For closed oriented hyperbolic surfaces $\Sigma_1,\ldots,\Sigma_k$ put
\[
  C_k=\frac{\|\Sigma_1\times\cdots\times\Sigma_k\|}{\prod_i\|\Sigma_i\|}.
\]
With $n=2k$ and $N=n+1$ we have
\[
           C_k\ge \frac{(2k)!}{\sqrt N}
                      \left(\frac{3\sqrt3}{8N}\right)^k .
\]
Together with Theorem~\ref{t24.3} this gives
\[
 \frac{3\sqrt3}{4e^2}\le\liminf_{k\to\infty}\frac{C_k^{1/k}}k
 \le\limsup_{k\to\infty}\frac{C_k^{1/k}}k\le\frac{4\pi}{e},
 \qquad \log C_k=k\log k+O(k).
\]
\end{theorem}

Here $e$ is the base of natural logarithms. We prove the lower bound directly by constructing a volume cocycle. The key is to concentrate each of its two-form factors where a single vertex of a tree contributes.

\subsection{Forms compatible with faces}

In one row take distinct ideal endpoints of a hyperbolic plane and a planar trivalent tree respecting their cyclic order. On sublists take the induced tree with bivalent vertices suppressed. On the simplex of barycentric coordinates of the list, each internal vertex $v$ gives a map $\pi_v$ to the triangle by summing the coordinates in each of the three branches in cyclic order. Take a smooth symmetric nonnegative function $f$ of integral one with respect to $dx\,dy$ on the triangle $x+y+z=1$, supported in $\max(x,y,z)<1/2$. This region has coordinate area $1/8$, so by approximation from within we can take $\|f\|_\infty$ arbitrarily close to eight. Put
\[
             \omega=\sum_v \pi_v^*(f(x,y,z)\,dx\wedge dy).
\]
This form is closed and independent of the starting point in the cyclic order. It restricts to the corresponding form on each face. Indeed a vertex losing a branch gives a map of rank at most one there, and the remaining branch points are exactly those of the restricted tree. On three positions the integral is the orientation sign.

Replacing $f$ by the constant two gives $\omega^0$. To compare these forms put $g=f-2$ and set
\[
 A(x,y)=\int_0^x g(s,y)\,ds,\qquad P(y)=\int_0^y A(1-t,t)\,dt,
\]
\[
 \beta=A\,dy-d\left(\frac{xP(y)}{1-y}\right).
\]
Since $P(1)=0$ the quotient extends smoothly. The tangential restriction of $\beta$ vanishes on all three sides, on the sloping side because $P'(y)=A(1-y,y)$. Also $d\beta=g\,dx\wedge dy$. Replace $\beta$ by its signed average under $S_3$, preserving the differential by symmetry. Summing its pullbacks gives a primitive of $\omega-\omega^0$ compatible with every face, including at suppressed nodes.

Now take $k$ rows. Integration over the standard $n$-simplex of $\omega_1\wedge\cdots\wedge\omega_k$ gives a cochain on the configurations. Replacing one row at a time by $\omega_i^0$ changes the cochain by a coboundary. Indeed apply Stokes to the primitive in that row wedged with the closed forms of all the others. The integrated primitives are bounded for fixed $k,f$ since only finitely many combinatorial types occur.

\subsection{Identifying the constant forms}

Use $t_1,\ldots,t_n$ as coordinates with $t_0=1-\sum_a t_a$. Write $\mathrm{Or}_i$ for the orientation sign in row $i$. The constant form in this row is $2X_i$, where
\[
       X_i=\sum_{1\le a<b\le n}\mathrm{Or}_i(0,a,b)\,dt_a\wedge dt_b .
\]
Indeed on the face $0ab$ only its median contributes. The integral of the product of constant forms is
\[
        \frac{2^k}{n!}[X_1\wedge\cdots\wedge X_k],
\]
where the bracket now extracts the coefficient of $dt_1\wedge\cdots\wedge dt_n$.

This equals the alternated cup product of the orientations. Extend each skew matrix of $X_i$ by a zero row and column indexed by $0$. The orientation of a triple is the cyclic sum of the three corresponding entries by the cocycle identity. Expand these sums on the windows $(0,1,2),(2,3,4),\ldots,(n-2,n-1,n)$ of the permuted list. A choice using any position twice leaves at least two positions unused and cancels in the alternating sum by transposition. Otherwise the unique omitted position must carry the label $0$ for a nonzero term.

If position $j$ is omitted, the selected pairs are forced from the two ends. For even $j$ they are increasing pairs to the left and right of the omission. For odd $j$ the pair in the window centred at $j$ runs backwards, supplying the sign $(-1)^j$ for moving label zero to that position. Thus each ordered partition into pairs gives $n+1$ choices of omission and $2^k$ orientations, divided by $(n+1)!$, as required.

\subsection{Equivariant realization and the uniform bound}

Work on the homogeneous bar complex of the product lattice. For each row and position independently sample an endpoint from visual measure based at the corresponding orbit point, even on repetitions. In each row also choose an independent translate of the Farey tessellation according to invariant probability on $\mathrm{PSL}_2(\mathbb R)/\mathrm{PSL}_2(\mathbb Z)$ as in~\cite{b4}. Almost surely the endpoints are distinct and avoid tessellation vertices. The triangles crossed by a ray give an end of the dual tree, independent of the starting point up to an initial segment. Distinct endpoints are separated by an edge since the nested Farey intervals along a ray shrink to a point. Take the hull of the ends, reduce terminal rays to leaves and suppress bivalent vertices. This finite type is measurable by the separations in the countable dual tree and restricts coherently to faces.

Averaging is invariant and commutes with the coboundary. Closedness of the integrated cochain also follows directly by Stokes on one more position. Independence between rows identifies the mean cup product with the cup product of the means. Alternation acts as the identity on cohomology. The mean orientation represents area divided by $\pi$. Indeed normalized oriented triangle area extends to triangles with finite and ideal vertices and remains a bounded cocycle by passage to the limit. The prism from orbit vertices to the sampled endpoints, integrated over the samples, gives the required cohomology relation. The product cocycle thus pairs with the fundamental class as $\prod_i\|\Sigma_i\|$.

At any point of the simplex at most one internal vertex contributes in each row. For two distinct vertices the branches pointing towards each other cover all leaves, so they cannot both have mass below one half. For branch sizes $a,b,c$, the Euclidean norm of the pulled-back $dx\wedge dy$ on the tangent space $\sum dt_i=0$ is
\[
 \sqrt{(a-a^2/N)(b-b^2/N)-(ab/N)^2}
       =\sqrt{abc/N}\le\frac{N}{3\sqrt3}.
\]
The forms are simple. Orthonormalizing each pair in its own plane and applying Hadamard bounds the norm of their wedge by the product of their norms. The Euclidean simplex volume is $\sqrt N/n!$, so the sup norm of the averaged cocycle is at most
\[
             \frac{\sqrt N}{n!}\left(\frac{\|f\|_\infty N}{3\sqrt3}\right)^k .
\]
Duality and passage to the infimum over $f$ prove the lower bound in Theorem~\ref{t25.1}. For the upper bound combine $C_k\le v((\Delta^2)^k)$ from Theorem~\ref{t24.2} with Theorem~\ref{t24.3} and $B_2(N)\sim 4\pi/N$ from~\eqref{eq-polytope-dirichlet}. Stirling's formula gives $C_k\le(4\pi/e+o(1))^k k^k$ and the stated lower asymptotic. These bounds leave open the existence of the normalized root limit.

\section{Closing a chain without changing its evaluation}\label{ee:section}

The exact program is large even for three surfaces. A sparse candidate may have small boundary yet cost too much to close. We give an estimate in the tree complex before passing to geometric chains. In particular there will be no correction to the denominator in the estimate of \cite[Proposition 4.1]{b4}.

\begin{theorem}\label{ee:bound}
Let $r\ge2$, $q=2r-1$, and let $\Theta$ be the alternating product of all $r$ orientations. For $x\in C_{2r}(r)$ with $\Theta(x)>0$,
\[
 C_r\le\frac{\|x\|_1+K_r\|Dx\|_1}{\Theta(x)}.
\]
One may take $K_r$ to be the sum, over $0\le j<q$, of the number of words of length $q-j$ on $r$ letters with multiplicities $p_i$ satisfying
\[
 p_r<q-j,\qquad j+p_1\ge2,\qquad j+p_i\ge1\quad(i>1).
\]
For $r=3$ this gives $181$, which can be replaced by $66$.
\end{theorem}

\subsection{An alternating cancellation}
On $2r$ positions, every multilinear functional of $r$ alternating triangle cocycles on the full simplex that is symmetric in the rows and alternating in the positions vanishes. Indeed write $a_i=\delta u_i$ with
\[
 u_i(s,t)=(2r)^{-1}\sum_z a_i(z,s,t).
\]
This choice is equivariant and $\sum_t u_i(s,t)=0$. Expand in coordinates and project each monomial to both symmetries. Each row contributes one directed edge. Two unused positions kill the alternation. With exactly one unused position, two edges meet at a vertex. Direct both outwards, absorbing signs. Interchanging their other ends and the corresponding rows fixes the monomial and reverses the sign. With no unused position the alternation is proportional to the exterior product of the $u_i$ as two-forms. They all annihilate the constant vector, leaving dimension $2r-1$.

We also use the exterior formula on $2r+1$ positions \cite{b3,b4,eeW}. Regard each triangle cocycle as a two-form on the difference space, with value $a_i(s,t,u)$ on $e_t-e_s,e_u-e_s$. Then $\Theta$ evaluates their exterior product on the consecutive differences, multiplied by $2^r/(2r)!$. Indeed expand each triangle as the coboundary of an edge function based at a fixed vertex. Only disjoint edges survive alternation. Given the omitted position, the edge choices are forced from the two ends of the list. Their sign is the sign of moving that position to the front. This leaves $2^r$ choices of edge orientations for each omission with identical signed contributions, giving the coefficient $(2r+1)2^r/(2r+1)!$. In particular the rows enter symmetrically.

\subsection{Counting the terms of a homotopy}
Alternate positions and average row permutations. Take signed coinvariants for independent row reflections, each acting with sign minus, identified isometrically with the signed average. These operations preserve evaluation and do not increase mass. Work in the completion of Lemma~\ref{t3.2}. A row with at most two different leaves vanishes by reflection. On ordered lists use the Alexander--Whitney map followed by shuffle, $P=\mathrm{sh}\,\mathrm{AW}$, with no intermediate alternation. Set
\[
 H_0=0,\qquad H_k(v)=v_0*(v-P_kv-H_{k-1}Dv).
\]
Compute on formal index lists before restricting or repeating leaves in each row. The cone prefixes the first vertex. Its argument is a cycle by induction, so $DH+HD=1-P$.

Let $y=Dx$ after projection. Every term of $P_q$ has some row degree below two, so $DHy=y$. Also $\Theta(Hy)=0$. Indeed we may average the conjugates of $H$ by row permutations in this evaluation and alternate the input. All operations merely select indices for each triangle cocycle. The resulting functional satisfies exactly the symmetries of the preceding cancellation.

After output alternation the cone on the identity repeats a vertex. Of the recursive terms only the face dropping the first vertex can survive, since otherwise the next apex repeats the first. At depth $j$ the prefix is $(v_0,\ldots,v_j)$ followed by a shuffle of the consecutive windows of $(v_j,\ldots,v_q)$. Row one uses at most $j+1+p_1$ leaves and the others at most $j+2+p_i$. If only the last letter occurs the shuffle starts at $v_j$. This proves the claimed count, giving $80+65+26+8+2$ for three rows. The retraction $E$ of Lemma~\ref{t3.2} preserves evaluation. On triples with repetitions the two copies are exchangeable and give mean orientation zero, and rows are independent. Thus $E\Alt(x-Hy)$ gives the bound by Theorem~\ref{t5.2}.

\subsection{Three rows}
Instead separate the first row from the last two, using the same ordered construction on two blocks. The cancellation still gives $\Theta(Hy)=0$ by averaging in the evaluation. The binary count is $25+15+7+3+1=51$. We must now fill $Py$.

Only bidegrees $(3,2),(2,3)$ survive in $\mathrm{AW}y$. The first vanishes by interchanging the last two positions, which reverses the input sign but reflects both triangles in the second block. The other term is $v_2\otimes w$, where $v_2$ is the positive triangle, $Dv_2=0$ and $\|w\|_1\le\|y\|_1$. Here $w$ has two interchangeable rows of four distinct leaves and is alternating in the last three positions. The first position is shared with the triangle.

\begin{lemma}\label{ee:finite}
There is a chain $z$ on five positions with $Dz=w$, $\Theta_2(z)=0$ and $\|z\|_1\le\|w\|_1$, where $\Theta_2$ uses the two rows.
\end{lemma}

\begin{proof}
We give a finite certificate in \texttt{filling.py}. Modulo signed reflections, a row of four positions has three cyclic orders and two splits. Average the $36$ pairs under row exchange and alternate the last three positions. Multiplying by twelve gives four nonzero vectors up to equality, two up to sign. For representatives $v$ the file supplies integer chains with the following data:
\[
 \begin{array}{c|ccc}
 &D&\text{mass}&120\Theta_2\\\hline
 1&22v&264&0\\
 2&11v&66&0
 \end{array}
\]
To reproduce the check, list the twelve cyclic orders modulo reflection on five positions, each with five triangulations and two rankings. Index pairs in base $120$. Delete each label with alternating sign, retain the surviving split and multiply by the two reflection signs in reducing the orders. Compute the last column by summing the signed products of orientations over all permutations. Dividing by $264$ and $132$, respectively, gives fillings of the averages. Apply them term by term to the projected expression for $w$.
\end{proof}

Set $u=\mathrm{sh}(v_2\otimes z)$. Then $Du=Py$ and $\|u\|_1\le15\|y\|_1$. On each shuffle the first two-form vanishes on steps in the second block and conversely. Grouping steps introduces the shuffle sign and the ratio of exterior coefficients is $(8/6!)/(4/4!)=1/15$. Hence $\Theta(u)=\Or(v_2)\Theta_2(z)=0$. Now $E\Alt(x-Hy-u)$ proves Theorem~\ref{ee:bound} with $51+15=66$.

\section{Concentration for three surfaces}\label{ee:profile}

Write $V=\prod_{i=1}^3\|S_i\|$ for three closed oriented hyperbolic surfaces. For a real fundamental cycle of mass $RV$ choose a simplex with probability proportional to the absolute coefficient. Lift its vertices and sample an ideal point independently in each position and each row from the corresponding visual law, even at repeated vertices. Record the three cyclic orders up to permutation of positions, independent dihedral symmetries and permutation of rows.

\begin{theorem}\label{ee:three}
We have
\[
 \frac{56000000000}{9371700167}\le C_3\le
 U=\frac{500000028905124535}{83675864267876287}.
\]
For $R\le U$, each of the fifteen types below occurs with probability in the indicated interval, in percent. Together they have probability greater than $0.999173$. The bounds hold for the lower and upper limits along any sequence with $R\to C_3$.
\end{theorem}

The first order is $0123456$. The other two give ranks in position order. The endpoints have been rounded outwards.
\[
 \begin{array}{cc|rr}
 \text{second}&\text{third}&\text{lower}&\text{upper}\\\hline
 0125634&0361425&8.50&9.13\\
 0125634&0361524&11.93&12.56\\
 0135264&0314625&6.26&6.89\\
 0135264&0315624&1.15&1.78\\
 0135624&0315264&13.22&13.85\\
 0135624&0316254&14.19&14.82\\
 0135624&0362514&1.18&1.81\\
 0136254&0314625&1.07&1.70\\
 0136254&0315624&0.26&0.89\\
 0143652&0361425&8.20&8.83\\
 0146253&0253614&6.55&7.18\\
 0146253&0254613&0.80&1.43\\
 0146253&0315624&10.95&12.74\\
 0241635&0315264&7.43&9.20\\
 0246135&0362514&2.42&3.05
 \end{array}
\]

\begin{proof}
For the chain certified in \cite[Section 5]{b4} we have
\[
 \begin{aligned}
 \|x\|_1&\le100000005106557245, & \|Dx\|_1&\le10219207,\\
 5040\Theta(x)&=84345271182019297296.
 \end{aligned}
\]
Theorem~\ref{ee:bound} gives $U$ directly.

For the other direction we refine the coboundary correction of \cite{eeW,b4}. Put $t=5040\Theta$. For a set $A$ of order types we certify an integral cochain $h$ on unranked faces and integers $b,d$ with
\[
 |10^8t+hD|\le b+d\mathbf1_A.
\]
For a tree cycle of mass one, integrate against absolute coefficients and use cancellation of the signed coboundary. The resulting bound is $5040\cdot10^8|\Theta(x)|\le b+d\mu(A)$.

For the singular cycle, apply the random tree construction of Section~\ref{sec:retraction} after the ideal sampling. Deletion preserves all remaining laws, so the signed expected boundary vanishes. The signed expected evaluation summed with the original coefficients is $V$, by the prism from interior to ideal vertices. This argument works for any equivariant choice of atomless laws at the lifted vertices, possibly depending on all coordinates of a vertex. In the mixed prism use independent samples even at the two occurrences of the shared vertex. Internal faces then cancel in expectation, and the remaining side faces cancel on the cycle. Thus, with $\mu$ computed before any cancellation,
\[
 5040\cdot10^8/R\le b+d\mu(A).
\]
The case $(b,d)=(84345301503,0)$ proves the lower bound. For the complement of the table we have $(84345324178,-70000000)$. For each singleton the two signs of $d$ give the endpoints by comparison with $5040\cdot10^8/U$. Keeping $R$ in the inequality and passing to the limit proves the assertion about sequences.
\end{proof}

\subsection{Verification of the inequalities}
The script \texttt{profiles.py} normalizes one order to the identity and enumerates the residual symmetries, giving $1705$ order types. Each has $42^3$ triples of planar trees before quotienting by the stabilizer. Forgetting ranks commutes with deletion. On the six-position faces the same procedure with $14$ trees per row assigns a signed index to each orbit, zero for an orbit fixed with negative sign. The sign includes the position permutation and all row reflections. Deleting a position adds the boundary sign.

For each of the $32$ tests write $h=100h_0+c$ using the common integer table of \cite{b4}. For $v=10^6t+h_0D$ with $|v|\le835000000$ it suffices to check
\[
 83500000000+7\|c\|_\infty+|d|\le b.
\]
Of $126320040$ cases, $390854$ remain for direct evaluation. The checks $\|h_0\|_\infty<10^9$, $\|c\|_\infty\le120000000$, $|d|\le10^{10}$ keep the sums well within signed 64-bit arithmetic. Final ratios use arbitrary precision. The table extends the two necessary types found in \cite{b4}. It does not show that an optimal cycle can dispense with all other types.

\subsection{Edges with two amenable projections}
Put
\[
 P(R)=\frac{84345324178-5040\cdot10^8/R}{70000000}.
\]
In the graph of vertices and singular edges of the cycle choose three subgraphs $E_i$. Suppose the image of the fundamental group of each component of $E_i$ in $\pi_1 S_i$ is amenable. The image in the full product can be nonamenable, unlike the usual setting of amenable reduction \cite[Lemma 4]{eeA}.

\begin{corollary}
The probability that the simplex has an edge belonging to at least two of the $E_i$ is at most $2P(R)$, hence less than $0.001654$ when $R\le U$. Also, if $D_2$ is the minimum over its edges of the second smallest of the three projected lengths between lifted endpoints, then
\[
 \mathbb E\big[(1+\exp(2D_2))^{-1}\big]\le P(R).
\]
\end{corollary}

\begin{proof}
Call the fifteen types good. For each of them and each pair of positions, at most one single-row interchange of these positions remains good. The final loop of \texttt{profiles.py} checks the $15\cdot21$ cases by reducing each of the three neighbours to its least order representative. Thus at least two vertices of every square of independent interchanges in two rows are bad, since three good vertices would give one with two good neighbours.

In each component choose lifts in the relevant factor by transport along a spanning tree. The remaining transitions form a finite subset of the amenable image. Average an atomless law over a Følner set to get a common law within $\epsilon$ in total variation of its translates by these transitions. Extend equivariantly. In a lifted simplex the two endpoint laws of an edge in $E_i$ then differ by at most $\epsilon$ in row $i$. Choose a witnessing edge and two rows before sampling. Equalizing the two laws in each row costs at most $2\epsilon$ in total variation and gives invariance under both interchanges. The conditional bad probability is at least $1/2-2\epsilon$. The complement inequality in Theorem~\ref{ee:three} bounds total bad probability by $P(R)$. Let $\epsilon$ tend to zero.

With visual laws choose a minimizing edge and the two shortest rows. At distance $d$ the density ratio is between $e^{-d}$ and $e^d$ by the Poisson kernel. Conditional on the two unordered samples in each chosen row and all other samples, the two orderings are independent, with each choice having probability at least $(1+e^{2D_2})^{-1}$. The two smallest of the four products sum to the smaller of the two minority probabilities. This proves the second bound.
\end{proof}

\clearpage
\section*{Part V. Compression and fillings in hyperbolic groups}
Here a finite model depends on the accuracy requested. The main construction moves the vertices of a simplex towards one another while keeping the cost of correcting its boundary small. We first construct the compression and then apply it to cycles, fillings and proportionality constants.

Compression as in Theorem~\ref{t14.1} cannot work for arbitrary groups. The torus class in $H_2(\mathbb Z^2;\mathbb R)$ is nonzero and has seminorm zero by self-maps of arbitrarily large degree. If a compression fixed a cycle representing it, Proposition~\ref{t1.1} would give norm zero in a finite-dimensional quotient, making the cycle a boundary in the full complex.

\section{The geometry of a hyperbolic factor}

\begin{theorem}[Relative compression]\label{t14.1}
Given a finite presentation of a group promised to be hyperbolic, integers $n\ge2$, $s_0\ge0$, and a rational $0<\varepsilon<1/2$, one can compute an integer $s\ge s_0$ for which there is an equivariant augmentation-preserving chain map
\[
 P:C_*\to C_*[s],\qquad P|_{C_*[s_0]}=\mathrm{id},\qquad
 \|P_q\|\le1+\varepsilon\quad(2\le q\le n).
\]
After inclusion in $C_*$ the map is equivariantly homotopic to the identity relative to $C_*[s_0]$. One can take $s\le c(1+s_0)/\varepsilon$ with $c$ effective in $n$, the valence and a hyperbolicity constant.
\end{theorem}

Only the radius enters the linear programs. The coefficients of $P$ need never be computed. A uniform norm bound in degree one would be impossible for an infinite group. The function $d(x,\cdot)$ varies by at most $s$ on each allowed edge, so filling $[y]-[x]$ costs at least $d(x,y)/s$ for $s>0$.

First we construct distributions along sides which agree up to exponentially small errors on common initial segments. Then we choose the sampling depths of all vertices jointly. The two-coordinate marginal also determines the image of an edge. Finally we correct the boundary with a cost independent of the overall diameter of the cycle being filled.

\subsection{Side distributions}

Write $(x\mid y)_z=(d(x,z)+d(y,z)-d(x,y))/2$, with a superscript for the metric when needed. The total variation norm of the difference of two probabilities is at most two.

\begin{lemma}\label{t14.2}
There are a left-invariant metric $d\le\rho\le Ld$ and effective positive constants $L,h,b,A,\nu$ such that
\[
 (x\mid y)^\rho_z\ge\min\{(x\mid w)^\rho_z,(w\mid y)^\rho_z\}-h.
\]
For $0\le t\le\ell=\rho(x,y)$ there are equivariant probability measures $\mu_{xy}(t)=\mu_{yx}(\ell-t)$, Borel in $t$, supported on vertices $v$ with
\[
 |\rho(x,v)-t|\le b,\qquad |\rho(y,v)-(\ell-t)|\le b .
\]
If $a=(y\mid y')^\rho_x$, then
\begin{equation}\label{eq:side14}
 \|\mu_{xy}(t)-\mu_{xy'}(t)\|_1\le A e^{-\nu(a-t)}\quad(0\le t\le a).
\end{equation}
\end{lemma}

Exponential decay for homological bicombings is classical \cite{b14,b15}. We need exact reversal symmetry and bounds computable from the graph. We first construct a metric satisfying the rectangle estimate of \cite[Lemma 6.2]{b16}.

\begin{proof}
Under the hyperbolicity promise we can compute a thinness constant and solve the word problem \cite[Section 2.3.1]{b8}. Take an integer $\Delta\ge2$ dominating thinness, rounding errors and the product inequality constant for $d$. For $\delta$-thin triangles one may take $\Delta>100(1+\delta)$. For a word geodesic $I=[x,y]$,
\begin{equation}\label{eq:geo14}
 (x\mid y)^d_z\le d(z,I)\le(x\mid y)^d_z+3\Delta.
\end{equation}
The lower bound follows by routing both distances through a point of $I$. On $[z,x]$ the vertex at distance $\lfloor(x\mid y)^d_z+2\Delta\rfloor$, if present, is too far from $z$ to lie within $\Delta$ of $[z,y]$ by the triangle inequality. Hence it lies within $\Delta$ of $I$. Otherwise use $x$.

\emph{Local weights.}
Let $\lambda=(\log 2)/(2\Delta)$, $a_z(x,x)=0$ and $a_z(x,y)=\exp(-\lambda(x\mid y)^d_z)$ for $x\ne y$. The path metric $v_z$ on the complete graph with these weights satisfies $a_z/2\le v_z\le a_z$. Indeed, the direct weight is at most $\sqrt2$ times the maximum of the two weights through any intermediate point. In a path of weight $t$, isolate an edge crossing the halfway mark in weight. By induction the direct weights of the two outer subpaths are at most $t$, as is the middle edge. Two applications of the $\sqrt2$ bound give $2t$.

Let $\psi_0$ increase linearly from zero to one on $[1/4,1/2]$ and be constant off this interval. Write $w_z=\psi_0\circ v_z$ and $D(x,y)=\sum_z w_z(x,y)$. For $x\ne y$ each vertex of $[x,y]$ contributes one. A positive contribution requires $(x\mid y)^d_z<4\Delta$, hence lies in the $K$-tube about $[x,y]$ for $K=10\Delta$. If $N_0$ bounds the size of a ball of radius $K$, then
\begin{equation}\label{eq:weight14}
\begin{aligned}
 d(x,y)&\le D(x,y)\le N_0(d(x,y)+1),\\
 |w_z(x,y)-w_z(x',y)|&\le4\exp(-\lambda(x\mid x')^d_z).
\end{aligned}
\end{equation}
For $m\in[x,y]$ and $d(x,x')\le u$ we have
\[
\begin{aligned}
 |D(x,y)-D(x,m)-D(m,y)|&\le B_1=\frac{40N_0 e^{\lambda K}}{1-e^{-\lambda}},\\
 |D(x,y)-D(x',y)|&\le J_0(u)=\frac{8N_0 e^{\lambda(K+2u)}}{1-e^{-\lambda}}.
\end{aligned}
\]
For the first inequality all terms are supported in the same tube. If $z$ lies within $K$ of $v\in[x,m]$, then $(m\mid y)^d_z\ge d(v,m)-K$. Apply \eqref{eq:weight14} to $w_z(x,y),w_z(x,m)$ and to $w_z(m,y),w_z(m,m)$. Sum $8e^{\lambda(K-d(v,m))}$ with multiplicity at most $N_0$ along both arms. For the second inequality sum over the two tubes using $(x\mid x')^d_z\ge d(z,x)-u$.

In each word triangle choose one point on each side so that their pairwise distances are at most $6\Delta$. Indeed, the closed neighborhoods of the other two sides cover a side and meet there, with room for rounding. Split each side at its chosen point and compare the three pairs of arms. This gives the triangle inequality for $D$ up to $C=3B_1+3J_0(6\Delta)$. Thus
\[
 \rho(x,y)=D(x,y)+C\,\mathbf 1_{x\ne y},\qquad L=2N_0+C
\]
gives a left-invariant metric with the asserted bounds and additivity defect at most $B_0=B_1+C$ along word geodesics. Substitution of the six arms into the product formula gives $| (x\mid y)^\rho_z-\rho(z,m)|\le H=3B_0+20L\Delta$ at any of the three chosen points $m$. Also $\rho(z,[x,y])\ge(x\mid y)^\rho_z-B_0$ by approximate additivity. Apply thinness to the chosen point on $[x,y]$ in the triangle with third vertex $w$ to obtain the product inequality with $h=H+B_0+2L\Delta$.

\emph{Separated segments.}
Let $I=[x,x']$, $J'=[y,y']$, and $l=d(I,J')>10\Delta$. We claim that
\begin{equation}\label{eq:rect14}
 |\rho(x,y)+\rho(x',y')-\rho(x,y')-\rho(x',y)|\le C_1e^{-\lambda l/4}.
\end{equation}
The correction $C$ cancels. Applying \eqref{eq:geo14} and \eqref{eq:weight14} in both directions bounds the contribution at $z$ by $8e^{3\lambda\Delta-\lambda m_z}$, where $m_z=\max(d(z,I),d(z,J'))\ge l/2$.

To sum without paying for ball growth, observe that $\{z:m_z\le j\}$ has diameter at most $2j+10\Delta$. Otherwise the midpoint of a longer segment between two such points would lie within $2\Delta$ of $I$, by thinness of the quadrilateral formed with their projections onto $I$. The two short sides have length at most $j$. Repeating with $J'$ contradicts separation. In the four tubes about the cross segments the shell $m_z=j$ therefore contains at most $4N_0(2j+10\Delta+2K+2)$ vertices, by projecting onto intervals along the respective segments. We may take
\[
 C_1=32N_0 e^{3\lambda\Delta}\sum_{j\ge0}(2j+10\Delta+2K+2)e^{-\lambda j/2}.
\]
The quantity $T=(\rho(x,y)+\rho(x',y')-\rho(x,x')-\rho(y,y'))/2$ is at most $Ll+B_0$. Route the two cross paths through points realizing $l$ and use approximate additivity along $I,J'$. For $T>B_0+10L\Delta$ the right side of \eqref{eq:rect14} is thus bounded by $C_1e^{-\nu(T-B_0)}$, where $\nu=\lambda/(4L)$.

In the proof of \eqref{eq:rect14}, for each vertex $z$ the four terms can be paired either by changing $x$ to $x'$ or by changing $y$ to $y'$. We use the pairing with the more distant segment. To see the gain in the sum, write
\[
 e^{-\lambda j}=e^{-\lambda j/2}e^{-\lambda j/2}
 \le e^{-\lambda l/4} e^{-\lambda j/2}.
\]
The first factor gives the decay in the separation of the two segments. The second absorbs the linear count in each shell.

\emph{Normalization.}
Set $b=2+L+B_0$ and $\phi(u)=\min(1,(b-|u|)_+)$. Normalize the weights
\[
 \phi(\rho(x,v)-t)\phi(\rho(y,v)-\ell+t)
\]
to sum to one. Along $[x,y]$ the jumps in $\rho(x,\cdot)$ are at most $L$, so approximate additivity gives at least one unit weight. Symmetry and measurability follow from the formula and finite support for each side. On the support, $(v\mid y)^\rho_x\ge t-b$, hence the diameter is at most $4b+2h$ by the product inequality. Let $V$ bound the size of a word ball of that radius.

In comparing with $xy'$ we have $\rho(x,v)\le t+b$ throughout the union of the supports. For $[x,v]$ and $[y,y']$ the rectangle parameter satisfies $T\ge a-t-b$ by the triangle inequality. If $a-t>T_0=b+B_0+10L\Delta$, the second arguments of $\phi$ differ by at most $C_1e^{\nu(B_0+b)}e^{-\nu(a-t)}$. Normalization costs at most a factor two in norm since both sums are at least one. Otherwise use the bound two on the distance between probabilities. This proves \eqref{eq:side14} with $A=2e^{\nu T_0}+4VC_1e^{\nu(B_0+b)}$. Computing the infimum defining $v_z$ is unnecessary.
\end{proof}

For later use, consider a random depth with density bounded by $D$ on $[0,a]$, where $a=(y\mid y')_x^\rho$. Changing the target from $y$ to $y'$ changes the joint law of depth and sample by at most
\[
 D\int_0^a\min\{2,Ae^{-\nu(a-t)}\}\,dt\le DA/\nu .
\]
There is no factor proportional to the length of the common segment. This is the reason for the rectangle estimate. A fixed bound on the distance between two geodesics would not give this control of the mass norm.

\subsection{A direct construction in negative curvature}

Suppose the group acts freely, properly and cocompactly on a proper geodesic $\mathrm{CAT}(-1)$ space. Identify the group with an orbit which is a $b_1$-net, $b_1\ge1$. At each point $v$ normalize the weights $(2b_1-d(v,w))_+$ on orbit points $w$ to get a probability $p_v$. If $N_1$ bounds the number of orbit points within $5b_1$ of an orbit point, then $\|p_v-p_{v'}\|_1\le4N_1d(v,v')$. Each list has at most $N_1$ terms, the weights are $1$-Lipschitz and the sum is at least $b_1$.

Write $a=(y\mid z)_x$ in the ambient distance. For tripod arms $a,b',c'$ the comparison angle $\theta$ at $x$ satisfies
\[
 \sin^2(\theta/2)=\frac{\sinh b'\sinh c'}{\sinh(a+b')\sinh(a+c')}\le e^{-2a}.
\]
At depth $t\le a$ the comparison distance is $2\operatorname{arsinh}(\sinh(t)\sin(\theta/2))\le2e^{t-a}$, with degenerate cases by continuity. Taking $p_v$ at depth $t$ gives \eqref{eq:side14} with $A=8N_1$, $\nu=1$, $b=2b_1$. Comparing three rays at the smaller of the two branching depths gives the product inequality with $h=2$.

For this version replace $Ls_0$ below by a metric bound on the prescribed tuples. Effective passage to word balls requires bounds on generator displacements and on word length at bounded displacement, a rational upper bound on the net radius and a solution to the word problem. One can then count words to bound ball sizes. For a single class of degree $q$ it suffices to construct the maps through degree $q+1$.

\section{A common law for simplices and their faces}\label{s15}

Throughout this section products and distances use $\rho$ unless indicated otherwise. We fix the highest controlled degree $n$ and set $N=n+1$. Write
\[
 \psi(u)=\min(2,Ae^{-\nu u}),\qquad J=\int_0^\infty\psi(u)\,du\le A/\nu .
\]
Thus $\psi$ bounds the variation in \eqref{eq:side14} as a function of $a-t$.

A tripod suggests moving each vertex towards the branch point and stopping a random distance short of it. For four leaves there can be two branch points. Deleting a leaf can transfer the edge between them to a terminal branch. The same length enters the distribution first as an internal length and then as part of a new offset. We keep a single length budget for the whole tree.

\subsection{Finite trees}

\begin{lemma}\label{t15.1}
On a list of at most $N+2$ points there is a marked metric tree $T$ with
\[
 d_T\le\rho\le d_T+e,\qquad e=2(n+3)(1+h)
\]
on the marks. We can take the exact tripod for three points.
\end{lemma}

\begin{proof}
Root the list at one mark. Replace each product at the root by the maximum, over simple paths between the two marks, of the minimum product along the path. This is at most the smaller depth. Concatenating paths and removing loops gives the product inequality with zero error. Iterating the original inequality increases the product by at most $(n+3)h$. Glue the radial intervals up to the new products.
\end{proof}

Make marks into distinct leaves and resolve multiple branches by edges of length zero. For $3\le m\le N$ write $l_i$ for the terminal lengths of this trivalent tree and $W$ for its total internal length. Then
\[
 l_i=\min_{j,k\ne i,\ j\ne k}(x_j\mid x_k)^T_{x_i},\qquad
 W+\sum_i l_i=\frac12\min_{\pi}\sum_{a=1}^m d_T(x_{\pi(a)},x_{\pi(a+1)})
\]
with cyclic indices. Choose two leaves in different branches at the junction of $i$ for the first formula. For the second, each tour crosses every edge at least twice and a contour order crosses each exactly twice. Hence two admissible trees on the same list satisfy $|\Delta l_i|\le2e$ and $|\Delta W|\le3me$, even if the topology changes. Restricting to a face gives an admissible tree.

When estimating a pair of samples we may rebuild the tree with the two samples added. A sample at depth $t$ on $xy$ lies within $b+2e$ of the tree segment by the half-excess formula for distance to a segment. Its projection has coordinate within $2b+4e$ of $t$. In particular two samples along the same side at depths $t,t'$ have distance at most $|t-t'|+20(e+b)$.

\subsection{The distribution of offsets}

For a scale $R>0$ and $r\le N$ use the density
\[
 g_r(W;u)=\frac{N!}{(N-r)!\,R^r}
 \left(1-\frac{W+\sum_i u_i}{R}\right)^{N-r}
\]
on $u_i\ge0$, $W+\sum_i u_i<R$, and zero elsewhere, also when $r=N$. Integrating one coordinate gives $g_{r-1}(W;\cdot)$. The total mass is $(1-W/R)_+^N$. Every one-coordinate marginal is bounded by $N/R$, and monotonicity in $W$ bounds the change in mass norm by $N|\Delta W|/R$. Translation by $t$ in one coordinate costs at most $2N|t|/R$ in integrated norm, even after restriction of that coordinate to $[0,l]$. Indeed, each section is decreasing on the positive half-line up to its cutoff, and its total variation after extension by zero is twice its initial height. Integration of that height gives at most $N/R$.

One way to obtain all these measures at once is to start with uniform measure on the simplex
\[
 \{(v_1,\ldots,v_N): v_i\ge0,\ \textstyle\sum_i v_i<R\}.
\]
Its density is $N!/R^N$. Keep only the points with $v_1\ge W$ and subtract $W$ from the first coordinate. The resulting measure has constant density on the simplex of size $R-W$ when $W<R$, and is zero otherwise. Integrating out $N-r$ coordinates gives the displayed formula. In particular
\[
 \int_0^\infty g_r(W;u_1,\ldots,u_{r-1},v)\,dv
 =g_{r-1}(W;u_1,\ldots,u_{r-1}).
\]
We retain the missing mass as a loss. Conditioning on survival would introduce a factor depending on $W$, precisely the quantity that can change on a face.

For a tuple of $m=q+1$ distinct vertices with $2\le q\le n$, integrate against $g_m(W;u)$ the tuple of conditionally independent samples drawn from
\[
 \mu_{x_i y_i}(l_i-u_i),\qquad y_i\in\{x_j:j\ne i\}.
\]
At a nonpositive depth keep $x_i$ itself. The depth never exceeds the actual side length. Choose the root uniformly among marks and targets uniformly among the other vertices, independently of the offsets. Equivariance and exchangeability give a map $Q_q$ on alternating chains, zero on repetitions, of norm at most one.

The output diameter is at most $R+50m(e+b)$. In the original tree the ideal samples lie at distance $\min(l_i,u_i)$ from their respective junctions on the terminal edges. In the tree rebuilt with two samples the restriction to the original leaves has terminal lengths within $2e$ of the old ones, and internal length at most $W+3me$. Use the projection estimates above and $W+\sum_i u_i<R$.

\subsection{Flow along an edge}

Take $Q_0=\mathrm{id}$. For a side of length $\ell$ integrate edges with endpoint depths $s<t$, $s<\ell$, $t>0$, against the density
\[
 K(t-s),\qquad K(w)=\frac{N(N-1)}{R^2}(1-w/R)^{N-2}\mathbf 1_{0<w<R}.
\]
Use independent side samples at interior depths and the corresponding original endpoint outside the interval. Reversal $(s,t)\mapsto(\ell-t,\ell-s)$ preserves the law and reverses the output edge by exact symmetry of the side measures.

The cut is the point at which a third vertex would branch off. We want the edge contribution at that point to agree with the corresponding two-coordinate marginal, irrespective of where the third vertex lies. This determines the dependence on $t-s$. We integrate also over $s<0$ and $t>\ell$, clipping the sample positions only after choosing the depths. Otherwise a cut at an endpoint would have no crossing edges.

At every cut $a\in[0,\ell]$ the edges crossing the cut have density $g_2(0;a-s,t-a)$ in the two offsets, of mass $\int_0^R wK(w)\,dw=1$. At an interior depth the incoming and outgoing densities both equal $\int_0^R K(w)\,dw=N/R$. Since the same law is used at each end, the boundary is exact. The clipped depths differ by at most $R$, so the diameter estimate for two samples on one side applies. Replacing $Q_1$ by the original edge costs at most $3N\ell/R$. Edges with an interior endpoint have mass at most $2N\ell/R$, and the deficit of edges spanning the entire segment is at most $N\ell/R$ by considering the cut at zero.

\subsection{The triangular boundary}

For a triple $x,y,z$ let $a_x,a_y,a_z$ be its tripod arms. On the oriented side $xy$ split the domain up to null sets into
\[
 t\le a_x,\qquad s<a_x<t,\qquad a_x\le s .
\]
In the middle region the offsets $u=a_x-s$, $v=t-a_x$ give exactly the marginal $g_2(0;u,v)$ of the triangle. The depths from the two ends are $a_x-u$ and $a_y-v$. Switching the target at $x$ from $z$ to $y$ costs at most
\[
 \int_0^{a_x}(N/R)\psi(a_x-s)\,ds\le NJ/R
\]
since the product at $x$ equals $a_x$. Thus the middle region costs at most $2NJ/R$ per side.

Compare the first region with the corresponding part of $xz$, also oriented from $x$ and carrying the opposite boundary sign. The domains $s<t\le a_x$, $t>0$ agree. For $s\le0$ the first endpoint is $x$. Each interior depth has restricted marginal at most $N/R$, so changing the two endpoint laws successively costs at most $2NJ/R$ per arm. Reversal handles the last region. The three middle regions and three arm comparisons give a defect at most $12NJ/R$, including zero arms.

\subsection{Uniform comparison}

Changing the tree and the targets on $m$ leaves costs at most
\[
 mN(11e+J)/R.
\]
Indeed, changing $W$ costs $3meN/R$. Translate coordinates to align $l_i-u_i$, at cost $4meN/R$. On the common part the actual product of two distinct targets based at $x_i$ is at least $\min(l_i,l_i')-2e$. The part above the product costs at most $4eN/R$ per coordinate by the marginal bound. Below the product integrate $\psi$ at cost $NJ/R$. Nonpositive depths cost nothing. Telescope the conditional product measures. The same target comparison applies on a marginal when the former target has been deleted, using the tree before deletion and the original terminal lengths.

\subsection{Deleting a leaf}

For $m\ge4$ use the induced tree on each face in comparing $\partial Q_{m-1}$ with $Q_{m-2}\partial$. The preceding estimate pays for the change from the face's own tree. The marginal of the full tuple has density $g_{m-1}(W;\cdot)$.

If the junction of the deleted leaf has no other adjacent leaf, two internal edges merge. The internal length and all surviving terminal lengths are unchanged. Only targets need to be compared.

Now suppose leaves $i,j$ meet at $v$ and let $l$ be the internal length from $v$ to the next junction $v'$. On deleting $i$ the internal length becomes $W-l$ and the new terminal length at $j$ is $l_j+l$. On $u'_j\ge l$ put $u_j=u'_j-l$. The depth returns to $l_j-u_j$ and the density agrees with the full marginal since $(W-l)+u'_j=W+u_j$.

This accounts for exactly the portion of the new terminal branch outside the old internal edge. In particular the matching is an identity of measures, with Jacobian one. On the remaining interval the face samples a point on the edge from $v$ to $v'$. The full tuple has no such terminal sample. A comparison with its marginal one face at a time would therefore leave an error that need not tend to zero uniformly in $l$.

Pair the residual part $0<u'_j<l$ with its counterpart on deleting $j$. For each fixed leaf use another fixed leaf as target, possible even for $m=4$. For the moving leaf choose the same opposite target $x_k$ on both faces. By reversal, the sample towards $x_j$ viewed from $x_k$ has depth
\[
 d_T(x_k,v')+u'_j+\delta_j,\qquad
 \delta_j=\rho(x_k,x_j)-d_T(x_k,x_j)\in[0,e].
\]
The analogous expression holds towards $x_i$. Translate to align depths at cost at most $2Ne/R$ including the interval cutoff. The product $(x_i\mid x_j)_{x_k}$ is at least $d_T(x_k,v)-2e$. The interval above it has length at most $3e$, and the rest costs $NJ/R$. The total error per pair is at most $N(8e+J)/R$. For $i<j$ moving the surviving leaf between the two positions has sign $(-1)^{j-i-1}$, so the two boundary signs are opposite after reordering.

For instance, on the four-leaf tree $01\mid23$ the extra terms from deleting $0$ and $1$ both sample the internal edge from the end adjacent to $2,3$. The two fixed samples use $2$ and $3$ as targets for one another. The moving sample occupies the first position in each ordered face, so the two boundary signs alone give cancellation up to the comparison error. Deleting $2$ and $3$ gives a second pair with the roles reversed.

Each deletion belongs to at most one pair. For $m=4$ the two pairs use the same internal edge but distinct boundary terms. If $W\ge R$ only residual terms can survive. An internal edge of zero length leaves no residue.

\subsection{Fixing the prescribed tuples}

On tuples of word diameter at most $s_0$ we have $W\le mLs_0/2$ and $l_i\le Ls_0$. Replacing $Q_{m-1}$ by the identity costs at most $NW/R+2mNLs_0/R$ by the missing mass and the union of the events $u_i<l_i$. Make this replacement in every degree including degree one. The modified maps still have norm at most one in degrees $2,\ldots,n$. For $2\le q\le n$ we obtain
\[
 \|\partial Q_q-Q_{q-1}\partial\|\le
 \eta=\frac{100(n+2)^4(1+e+J+Ls_0)}{R}.
\]
Each face pays at most two uniform comparison costs and a residual cost. The relative change adds at most $q+2$ times the maximum replacement cost.

\subsection{Filling before taking coinvariants}

Let $z$ be a vertex and let a $p$-cycle, $1\le p<n$, have $\rho$-diameter at most $D$ per tuple, where $D\ge100(e+b)+1$. We fill it at cost at most
\[
 F_p=(p+1)(8+J)
\]
times its mass with diameter at most $4D$ per tuple. Use the constant law $\delta_z$ at level zero. At level $j\ge1$ use $\delta_x$ if $\rho(z,x)\le jD$, and $\mu_{zx}(jD)$ otherwise. Between successive levels use the expected prism
\[
 \sum_{u=0}^p(-1)^u[a_0,\ldots,a_u,b_u,\ldots,b_p],
\]
with independent samples from the two levels, even at the repeated index $u$. Alternate the input and the output. The marginals on common faces agree, giving the prism identity. Once all vertices have stopped, each term contains a repetition. The sum over levels therefore telescopes on the cycle, starting with the zero chain in positive degree.

The number of prisms in this sum can depend on the distance to the root. We estimate the sum of their norms on each input tuple before summing over the cycle. Close to the root the radial laws are nearly independent of the target. Near the outermost vertex we use the elementary mass bound for a prism.

In the tree on the root, two vertices and their samples, truncation at a common depth is nonexpanding and passing to the next level costs at most $D$. Each sample lies within $10(e+b)$ of its ideal truncation by the projection estimates. The actual diameter is thus at most $2D+22(e+b)$. If $r$ is the largest distance to $z$ on a tuple, all products at $z$ are at least $r-2D$. When $(j+1)D\le r-2D$, take two positions at the same level in each term, possible even for $p=1$. Making their laws equal while keeping the samples independent kills the alternating expectation by transposition. The cost is zero at level zero and otherwise at most $\psi(r-2D-(j+1)D)$. By monotonicity its sum over these levels is at most $2+J/D$. At most five further levels contribute. This proves the filling bound.

\subsection{Correction and extension}

\begin{proof}[Conclusion of the proof of Theorem~\ref{t14.1}]
We now have two estimates with different roles. The boundary defect tends to zero as $R$ increases. A filling can enlarge the diameter by a fixed factor, but its mass relative to that of the defect stays bounded as the diameter grows. This allows correction in increasing degree.

Take $P_0=Q_0$, $P_1=Q_1$ after the relative changes. For each oriented tuple $S$ in degree $q$ the defect $P_{q-1}\partial S-\partial Q_q S$ is a cycle by induction. Set
\[
 a_1=0,\qquad a_q=F_{q-1}\bigl(1+(q+1)a_{q-1}\bigr).
\]
If $\|P_{q-1}-Q_{q-1}\|\le a_{q-1}\eta$, the defect costs at most $(1+(q+1)a_{q-1})\eta$. Fill with root the first vertex and alternate in the input. This preserves the required boundary since the defect is already alternating. Adding the filling to $Q_q$ gives $\|P_q-Q_q\|\le a_q\eta$. The correction vanishes on the prescribed tuples by induction.

Take $R\ge1$ with $\eta\max_{q\le n}a_q<\varepsilon$. The initial diameter bound $R+100(n+2)(1+e+b+Ls_0)$ quadruples at most $n-1$ times. Choose an integer $s$ above the final bound and $10\Delta+10$. All bounds can be rounded strictly upwards by interval arithmetic, with ball sizes bounded by counting words. This gives the asserted dependence on $s_0,\varepsilon$.

For $t\ge10\Delta+10$ the augmented complex $C_*[t]$ is acyclic. In a finite word ball about $o$, remove a farthest vertex $x$ of radius $r>t$ by moving it $2\Delta+2$ steps towards $o$ to $x'$. For every remaining Rips neighbor $y$, we have $d(o,y)\le r$. If $x'$ is within $\Delta$ of $[x,y]$, then $d(x',y)\le t-(2\Delta+2)+2\Delta$. If it is within $\Delta$ of $[o,y]$, then $d(x',y)\le 4\Delta+2$. Thus the move is contiguous to the identity. The remaining ball of radius at most $t$ is a cone, and every finite cycle lies in some ball.

For $q>n$ retain the identity on the small tuples. On every other orbit choose a filling $w$ of $P_{q-1}\partial S$ in $C_q[s]$. Average it over the finite setwise stabilizer $H$ with orientation signs, taking $|H|^{-1}\sum_{h\in H}\operatorname{sgn}(h)hw$. The boundary is unchanged and the choice extends equivariantly. Finally take $H_0=0$ in the full complex and define $H_q$ by coning $P_qS-S-H_{q-1}\partial S$ to the first vertex and alternating in the input. Inductively the chain being coned is a cycle and vanishes on small tuples. This gives the relative homotopy.
\end{proof}

The extension beyond $n$ matters. In the truncation at degree $n$ there are no boundaries in that degree. For example, in $\mathbb Z$ take $n+2$ distinct powers of two multiplied by an integer greater than $s$. Their facets have distinct translation orbits by uniqueness of positive differences, and none is small. Their signed sum cannot be homologous to its compression in the truncation, although it bounds in the full complex.

\section{Homology, comparison and simplicial volume}

\subsection{Two programs at the same radius}

For $z\in Z_q(V_*(s_0))$ and $y\in V_{q-1}(s_0)$ let
\[
 m_s(z)=\min_{u\in V_{q+1}(s)}\|z+\partial u\|_1,\qquad
 f_s(y)=\min_{\substack{v\in V_q(s)\\\partial v=y}}\|v\|_1.
\]
Set $f_s(y)=+\infty$ when the constraints are infeasible.

\begin{theorem}\label{t16.1}
With the data of Theorem~\ref{t14.1} a single radius $s$ gives, for every $2\le q\le n$ and all initial data at radius $s_0$,
\[
 \frac{m_s(z)}{1+\varepsilon}\le\|[z]\|_1\le m_s(z),\qquad
 \frac{f_s(y)}{1+\varepsilon}\le\operatorname{Fill}(y)\le f_s(y).
\]
In particular the existence of a filling is decidable for rational input.
\end{theorem}

\begin{proof}
Equivariance makes $P$ descend to coinvariants with the same operator bounds in the quotient norm. Apply Proposition~\ref{t1.1}. Even for $q=n$, the image of $u$ has the required support.
\end{proof}

Take $s_0\ge10\Delta+10$. By acyclicity and projectivity of the orbit modules, $C_*[s_0]$ and $C_*[s]$ are resolutions. The inclusions induce isomorphisms on the homology of coinvariants. Rational linear algebra thus identifies the same homology basis at all these radii.

\begin{corollary}\label{t16.2}
In each degree $q\ge2$ the seminorm on $H_q(\Gamma;\mathbb R)$ is a norm. Given $\varepsilon$ as above one can construct a rational polytope $B_s$ such that the unit ball $B_\infty$ satisfies
\[
 B_s\subseteq B_\infty\subseteq(1+\varepsilon)B_s .
\]
\end{corollary}

\begin{proof}
Intersect the $\ell^1$ unit ball of $V_q(s)$ with the kernel of the boundary and project to homology. This gives the ball of a finite-dimensional quotient norm. Every class has a representative at radius $s_0$, so Theorem~\ref{t16.1} gives both inclusions and nondegeneracy.
\end{proof}

\subsection{The minimum norm in a comparison fibre}

For $\alpha\in H^q(\Gamma;\mathbb R)$ let $N(\alpha)$ be the infimum of the sup norms of bounded cocycles representing $\alpha$ in ordinary cohomology. Equivalently, take the infimum of the seminorms of classes over $\alpha$ under comparison $H_b^q(\Gamma;\mathbb R)\to H^q(\Gamma;\mathbb R)$. We can use the alternating model by the two contractive comparisons in Section~1.

\begin{theorem}\label{t16.3}
For $q\ge2$ a cocycle attains the infimum. If $N_s$ denotes the support function of $B_s$, then
\[
 N_s(\alpha)\le N(\alpha)\le(1+\varepsilon)N_s(\alpha).
\]
\end{theorem}

\begin{proof}
The functional $z\mapsto\alpha([z])$ on the cycles of $V_q$ is bounded by Corollary~\ref{t16.2}. Every bounded representative majorizes its norm. A norm-preserving Hahn--Banach extension is a cocycle since it vanishes on boundaries and represents $\alpha$ by algebraic duality over a field. Its norm is the support function of $B_\infty$, even when chain infima are unattained. Now apply the two inclusions.
\end{proof}

This recovers Mineyev's surjectivity theorem \cite{b14}. The program minimizes over the whole fibre. It need not compute the seminorm of a specified bounded class in that fibre.

\subsection{From a triangulation to the program}

\begin{corollary}\label{t16.4}
The simplicial volume of a triangulated closed oriented connected manifold with hyperbolic fundamental group is a computable real. More generally one can compute the seminorm of every rational homology class of a finite connected simplicial complex with hyperbolic fundamental group.
\end{corollary}

\begin{proof}
Choose a maximal tree in the one-skeleton. Edges outside the tree and triangle relations give a finite presentation. Order the vertices. For a simplex $[v_0,\ldots,v_q]$ with successive edge labels $g_1,\ldots,g_q$ obtained by basing paths along the tree, take the tuple
\[
 [1,g_1,g_1g_2,\ldots,g_1\cdots g_q].
\]
The triangle relations give the internal faces and the first face is renormalized by translation. Lifting vertices to the universal cover identifies this with the classifying map. A sum of word lengths bounds the required initial radius.

For a classifying space the bar and singular norms agree. On its contractible universal cover extend vertex tuples equivariantly to simplices by induction on faces in the ordinary bar complex. Conversely send singular vertices equivariantly to the orbit. These contractive maps are inverse on homology by comparison of resolutions. For the original space the bounded cohomology mapping theorem \cite{b9,b11} applies to the classifying map since it induces an isomorphism on $\pi_1$. Duality gives equality of the seminorms even without asphericity.

Apply Theorem~\ref{t16.1}. An initial finite upper bound converts relative error to arbitrary absolute precision. In degree zero use the absolute value of the augmentation. In degree one the seminorm vanishes since classes are sums of images of circle classes and the circle admits maps of arbitrary degree.
\end{proof}

\section{The exact filling cost of one edge}\label{s17}

For now $\Gamma$ is arbitrary. Let $[g]$ denote the edge $[1,g]$ in alternating coinvariants and $F(g)$ its filling cost. If the image of $g$ in the abelianization has infinite order, then $F(g)=+\infty$ by the description of $H_1$. Otherwise let $d$ be the order of the image and put
\[
 \operatorname{scl}(g)=\lim_{j\to\infty}
 \frac{\operatorname{cl}(g^{dj})}{dj},
\]
where $\operatorname{cl}$ denotes commutator length. The limit exists by subadditivity.

\begin{theorem}\label{t17.1}
If the image of $g$ in the abelianization has finite order, then
\[
 F(g)=
 \begin{cases}
 0&g=1,\\
 1-2/m&\operatorname{ord}(g)=m\ge2\text{ finite},\\
 1+4\operatorname{scl}(g)&\operatorname{ord}(g)=\infty .
 \end{cases}
\]
\end{theorem}

\begin{proof}
In the infinite-order case take $k$ a positive multiple of $d$ and $h=\operatorname{cl}(g^k)$. The triangles $[1,g^i,g^{i+1}]$, $1\le i<k$, have total boundary $k[g]-[g^k]$. A genus $h$ surface with one boundary reading $g^k$ is obtained from a $(4h+1)$-gon using the commutator factorization. A fan triangulation gives $4h-1$ bar triangles, with boundary oriented as required. Divide the total cost by $k$ and take the limit to get $F(g)\le1+4\operatorname{scl}(g)$. For finite order $m\ge3$, an $m$-gon with all sides labelled $g$ gives the bound $(m-2)/m$. For an involution $[g]=-[g^{-1}]=-[g]$, and the identity edge has a repetition.

For the converse suppose $g\ne g^{-1}$. On fixed support the boundary equations are rational, so rational solutions are dense among real solutions. Clear denominators to get $T$ oriented triangles of boundary $k[g]$, with original mass $T/k$. Label the edge from $a$ to $b$ by $a^{-1}b$. Around every triangle the product is one. Double the list and both counts so each involutive label occurs an even number of times. Leave $k$ oriented occurrences of $g$ free. The boundary relation lets us pair all remaining edges with inverse labels, gluing with opposite induced orientations.

Vertex links are unions of intervals and circles. Separating their components gives oriented surfaces mapping to $B\Gamma$ by the labels and triangle relations. Discard closed components. Let $T'\le T,E,V$ count the remaining triangles, edges and vertices. The boundary is a one-manifold with $k$ edges and hence $k$ vertices, even for one-edge circles. This vertex count accounts for the additive term in the formula. We have
\begin{equation}\label{eq:edge17}
 2E=3T'+k,\qquad V\ge k,\qquad -2\chi=T'+k-2V\le T-k.
\end{equation}

If $g$ has infinite order there are no discs. For a homogeneous quasimorphism $\varphi$ of defect $D_\varphi$ the oriented sum of its values on the boundaries of a pair of pants has absolute value at most $D_\varphi$, by conjugacy invariance and the product relation. On annuli the sum vanishes. Cutting into pairs of pants and cancelling interior boundaries gives $k|\varphi(g)|\le-\chi D_\varphi$. Bavard duality on $g^d$ and homogeneity give $4k\operatorname{scl}(g)\le-2\chi$ \cite{b2,b7}. Apply \eqref{eq:edge17}. In order $m$ each disc uses at least $m$ free edges. Thus $\chi\le k/m$ and \eqref{eq:edge17} gives $T/k\ge1-2/m$.
\end{proof}

The formula concerns the edge in the alternating bar complex. Passage from the ordinary to the alternating bar preserves homology seminorms, whereas a filling cost depends on the specified boundary.

\begin{corollary}\label{t17.2}
Given a finite presentation of a hyperbolic group and a word representing $g$, one can decide whether its image in the abelianization is torsion. In that case one can compute $\operatorname{scl}(g)$ to any prescribed absolute precision using filling programs for the single edge $[g]$.
\end{corollary}

\begin{proof}
Use Smith normal form for the first test. Take $n=2$ and let $s_0$ be the length of the given word. With $f_s=f_s([g])$ the two theorems give
\[
 \frac{(f_s/(1+\varepsilon)-1)_+}{4}
 \le\operatorname{scl}(g)\le \frac{(f_s-1)_+}{4}.
\]
Indeed in finite order $\operatorname{scl}(g)=0$ and $F(g)\le1$. An initial run with $\varepsilon=1/4$ gives $B'\ge F(g)$. If $B'\le1$ we are done. Otherwise $\varepsilon<\min(1/2,4\tau/B')$ gives width less than $\tau$ since the positive part is $1$-Lipschitz and $f_s/(1+\varepsilon)\le B'$.
\end{proof}

The intervals determine stable commutator length to any prescribed precision, even when the value is irrational. For general word-hyperbolic groups Peng and Wu \cite{b37} report examples realizing every positive real algebraic number as stable commutator length.

\section{Proportionality constants in rank one}\label{s18}

Let $X$ be an irreducible rank-one symmetric space of noncompact type, with minimum sectional curvature normalized to $-1$. By proportionality \cite{b12} the ratio
\[
 c(X)=\frac{\|M\|}{\operatorname{Vol}(M)}
\]
is independent of the closed oriented quotient $M$ of $X$.

\begin{theorem}\label{t18.1}
The real number $c(X)$ is uniformly computable from the family and dimension of $X$.
\end{theorem}

\begin{proof}
We construct both the finite topological input for Corollary~\ref{t16.4} and a procedure for the Riemannian volume.

\emph{The model.}
Use the Cartan pair description \cite{b10}. For real dimension $d$ the Lie algebra dimensions in the real, complex, quaternionic and Cayley families are respectively
\[
 d(d+1)/2,\quad (d/2+1)^2-1,\quad
 (d/4+1)(d/2+3),\quad 52\quad(d=16\text{ in the last case}).
\]
Low-dimensional coincidences give the same spaces after normalization. Enumerate structure constants and involutions $\theta$ over the real algebraic numbers. Test the Lie identities, simplicity, the automorphism condition, positivity of $-B(\cdot,\theta\cdot)$ for the Killing form $B$, dimension $d$ of the negative eigenspace $\mathfrak p$, and absence of independent commuting pairs in $\mathfrak p$. These conditions are first-order over the reals, including the absence of proper nonzero ideals, tested by considering bases of each possible dimension. Classification and transfer to the real algebraic numbers guarantee termination.

The group $G=\operatorname{Aut}(\mathfrak g)^\circ$ and its conjugacy orbit of $\theta$ are effectively semialgebraic \cite{b1}. This orbit realizes $X$. At the base point identify $u\in\mathfrak p$ with $[\operatorname{ad}u,\theta]$ and use a multiple of $B$. Compute the scale by minimizing sectional curvature over orthonormal pairs using $R(u,v)w=-[[u,v],w]$. Transport by $G$ gives a semialgebraic metric tensor. The midpoint of $x,y$ is the unique $m$ whose symmetry, conjugation by $m$, sends $x$ to $y$. Thus the midpoint map too is semialgebraic.

\emph{A finite atlas.}
Use projection onto the tangent space at the base point as a chart. Find a semialgebraic neighborhood on which projection is injective and regular by quantifier elimination. Search for concentric coordinate balls $U'\Subset U$ of rational radii with $\overline U$ in the chart. Require $U$ and its closure to be closed under midpoints. Then $\overline U$ is convex by dyadic approximation. Its interior is convex since radial contraction by any factor in $(0,1)$ is a diffeomorphism of a Hadamard manifold. Arbitrarily small such balls exist by local positivity of the Hessian of the squared coordinate norm.

Enumerate simultaneously the radii, the number of copies of $U$, and for each pair of charts either no identification or an algebraic $g_{ij}\in G$, with $g_{ji}=g_{ij}^{-1}$ and $g_{ii}=1$. Identify $x$ in chart $i$ with $g_{ij}x$ in chart $j$ whenever both belong to $U$. Test transitivity of the relation, coverage by the copies of $U'$ and connectedness of the intersection graph. The relation is relatively closed as a finite union of relatively closed graphs. The projection is open, so the quotient is Hausdorff. Each chart embeds as an open set and the closures of the smaller charts cover. This gives a compact connected oriented manifold locally isometric to $X$.

A uniform lattice and Selberg's lemma \cite{b5,b17} supply a real example. Use charts of diameter less than a quarter of the injectivity radius, with smaller charts covering by compactness. Two different transition maps for one pair would give distinct lifts too close together. For fixed chart data and overlap pattern, transfer gives algebraic solutions to the same conditions. Hence the enumeration terminates.

\emph{The two volumes.}
Continue charts along paths to obtain a local isometry of the universal cover into $X$. The cocycle relation on triple overlaps and uniqueness of an isometry on an open set give homotopy independence. By completeness this map is a covering of $X$, hence an isometry. The fundamental group is hyperbolic by its geometric action in uniformly negative curvature.

Each nonempty intersection of large charts is convex in the first chart as an intersection of translates of $U$. The nerve, computable by quantifier elimination, is homotopy equivalent to the manifold. Smith normal form gives a primitive generator of integral $H_d$, even if the nerve has dimension greater than $d$. Corollary~\ref{t16.4} computes its seminorm, the required numerator.

For the denominator assign each point to the first small chart containing it. The resulting regions are semialgebraic with boundaries of measure zero. On each small chart closure the Riemannian density is continuous with extrema and modulus of continuity computable by quantifier elimination. Lower and upper box sums, testing containment and intersection, converge to the same integral. Divide once the volume has a positive lower bound.
\end{proof}

\clearpage
\section*{Part VI. Products and rank-one spaces}
In a single factor, two different faces can cancel in the boundary. In a product the other rows can distinguish them. We first construct a sampling rule for which each face separately has nearly the right law. We then compare this rule with the chain map of Part V and use both maps to extend a dual solution.

\section{Local charts for products of hyperbolic groups}\label{s19}

\begin{theorem}\label{t19.1}
Given finite presentations of $r\ge1$ groups $G_i$ promised to be hyperbolic, an integer $n\ge2$ and a rational $\epsilon>0$, one can construct a rational polytope in the dual of $H_n(\prod_i G_i;\mathbb R)$ whose support function $m$ satisfies
\[
  \frac{m(\alpha)}{1+\epsilon}\le\|\alpha\|_1\le m(\alpha)
   \qquad\text{for every }\alpha\in H_n\Bigl(\prod_i G_i;\mathbb R\Bigr).
\]
\end{theorem}

One program thus computes the seminorm to prescribed relative accuracy on rational classes and decides vanishing. Its feasible set projects to an outer approximation of the dual unit ball on the normed quotient. The size of the program depends on the accuracy. Rationality of the seminorm does not follow.

The difficulty with using the compression of each factor separately is that Alexander--Whitney and shuffle can increase mass. We keep a primitive on the ordered tuples of the product. To transfer its coboundary we must control the law of each face separately, whereas the compression of Section~\ref{s15} uses cancellations between different faces. We construct a second operator, a probability kernel on ordered tuples, and compare the two by coning after alternation. Only the error in this comparison will be multiplied by the norms of the chain equivalences.

Consider a pair of boundary terms that cancel in the first factor after deleting positions $i$ and $j$. On a product tuple these terms are tensored with the $i$th and $j$th faces of the second row, which can have disjoint support. The cancellation says nothing about the difference of the two product terms. Our first goal is therefore an estimate for a specified deletion, with the remaining labels still ordered.

A long internal edge illustrates the obstruction. The law of Section~\ref{s15} has mass zero as soon as $W\ge R$, but after deletion the remaining leaves may lie in a small ball. We cut the long edges and sample a configuration at each resulting node. The lengths of the cut edges will determine how to reassemble these configurations, without imposing their original distances on the output.

We work in one factor through Section~\ref{s20}. The random choices in different factors are independent. Assume $n\ge3$ for now and put $M=n+2$. We use the word metric $d_G$ and the auxiliary metric $d_G\le\rho\le L_0d_G$ of Lemma~\ref{t14.2}. Let $e$ bound the tree error for up to $M+2$ points, $b_0$ the support error of the side measures, and $J$ the integral of their decreasing variation bound. We take $\mu_{xy}(0)=\delta_x$ and $\mu_{xy}(\rho(x,y))=\delta_y$ throughout. This convention preserves the variation estimate with bound two at zero separation. Use the densities $g_j$ of Section~\ref{s15} with $N=M$. The norm of a signed measure is the mass of its total variation.

On a tuple of $3\le p\le M$ group elements choose a trivalent tree with labelled leaves and $d_T\le\rho\le d_T+e$ on the labels, using the exact tripod for $p=3$. Zero lengths accommodate repeated entries and internal markings. We can make the choices on ordered orbits, then symmetrize by a uniform permutation. The tree is chosen before the scale, the offsets and the random words. The estimates hold for any such tree, including on tuples with repeated entries.

\subsection{A common scale for a tuple and its faces}

Fix a rational $0<\tau<1/(100M)$. For the initial radius $s_0$ choose an integer $R_0$ with
\[
 (1+e+b_0+J+L_0s_0)/R_0<\tau.
\]
Choose $R$ uniformly from $K>M/\tau$ terms of a geometric progression starting at $R_0$, with integral ratio greater than $200/\tau$. A scale is bad if some internal edge has length in $[\tau R,100R]$. Each edge rules out at most one scale, so the probability is at most $M/K<\tau$. At every scale contract the internal edges shorter than $10R$. Call the contracted components nodes, and weight the surviving internal edges by their original lengths. At a good scale each component has diameter at most $M\tau R$ and the remaining internal edges have length greater than $100R$.

At a good scale delete a leaf, leaving at least three. In the induced tree either the internal lengths are unchanged, two are added, or one is absorbed into a terminal edge. Two contracted lengths sum to less than $2\tau R<10R$, whereas a sum involving a surviving edge exceeds $100R$. Thus contraction gives the pruned tree of nodes, with a bivalent node suppressed if necessary.

For example, consider two branch points joined by a short edge, with two leaves at each point. At a good scale they form a single node. Removing a leaf changes the position at which one of the three remaining branches attaches, by at most the length of the short edge. If the joining edge is long, there are two nodes and the deletion removes one of them entirely. It is the chart at the surviving node that has to agree with the new tripod.

To compare with an independently chosen tree for the face, the length of the edge inducing a split $U\mid V$ with at least two leaves on each side, taken as zero if absent, is
\[
 \max\left\{0,\min_{\substack{a\ne b\in U\\ c\ne d\in V}}
 \frac{\min(d_{ac}+d_{bd},d_{ad}+d_{bc})-d_{ab}-d_{cd}}2\right\}.
\]
Indeed the inner expression gives the distance between disjoint segments $[a,b]$ and $[c,d]$, and is nonpositive if they meet. Taking the minimum compares the convex hulls of the two sets of leaves. If disjoint, the path between them cannot branch towards any other leaf. Changing trees changes the formula by at most $2e$. The surviving splits determine the tree of nodes, as is seen by rooting at one leaf and ordering the opposite sides by inclusion. In the second tree the contracted internal edges have length at most $2\tau R+2e$, the others at least $100R-2e$. Surviving weights differ from their prescribed values after pruning and addition by at most $2M\tau R+2e$, allowing for absorbed short segments. This gives a relative error on each surviving edge.

Three surviving leaves in distinct directions at a surviving node have median in its component in both trees. The distance from any leaf $x$ to this median is the largest of the three Gromov products at $x$ of pairs in the triple, by projection onto the tripod. Hence distances from surviving leaves to arbitrary representatives of the corresponding components change by at most
\[
 B=10M(\tau R+e).
\]

\subsection{Sampling the charts}

Given the labelled tree and the scale, fix all witnesses before drawing any offsets. For each direction $a$ at each node choose a leaf $x$ in that direction and a leaf $y$ in another. At a node of valence $j$ sample the offsets $u_a$ with joint density $g_j(0;u)$, independently from node to node. Let $v$ be the original attachment of this incidence to the component. Then $v\in[x,y]_T$. Sample the position assigned to the incidence from
\[
       \mu_{xy}\bigl(\max\{0,d_T(x,v)-u_a\}\bigr).
\]
Conditional on the offsets and witnesses, sample the positions independently. The chart consists of these positions modulo a common left translation at that node.

The diameter of every chart is bounded even at bad scales. Components have diameter at most $10MR$. Reconstruct a tree on the leaves and two sampled points. Each sample lies within $2b_0+3e$ of its segment, with projected coordinate from $x$ within $3b_0+5e$ of the prescribed height, by the two support inequalities. The attachment $v$ is within $10MR$ of the median of $x,y$ and a leaf in a third direction. The coordinate of this median changes by at most $2e$. Two reconstructed medians are at distance at most $10MR+4e$, since their distances from any leaf change by at most $2e$ each and the maximum difference of distances to leaves gives the distance within the hull. The offsets are at most $R$. Thus in the word metric it suffices to take an integral diameter bound
\[
 m>200M(R_{\max}+1+e+b_0).
\]

\subsection{Comparing charts before inserting words}

On each surviving incidence first change the witnesses in the original tree to surviving leaves, then keep the witnesses fixed while changing trees. Integrating out a deleted incidence at a surviving node gives the required density for the remaining offsets by the marginal identity for $g_j$. A disappearing chart integrates out independently.

\begin{enumerate}
\item
Changing $y$ at fixed $x$, the two targets have product at $x$ at least $d_T(x,v)-2e$ since their paths coincide up to the attachment. For offsets below $2e$ use the mass bound two. On the remaining positive heights integrate the variation bound against the marginal density at most $M/R$. At height zero the two outputs coincide. The total cost is at most $M(4e+J)/R$.
\item
A change of $x$ is necessary only on an internal direction. Make this change before pruning, even if the direction becomes terminal. Fix $y$ outside the direction. The long internal edge prevents clipping at zero. By symmetry the height from $y$ is $d_T(y,v)+u_a+\theta_x$ with $0\le\theta_x\le e$. Translating the offset to align the heights costs at most $2Me/R$ by monotonicity of the density in that coordinate. The two targets have product at $y$ at least $d_T(y,v)+100R-2e$, above both heights on the common part. Integration now costs at most $MJ/R$.
\item
Changing the tree at fixed witnesses costs at most $2MB/R$ by translating the offset to align the heights before clipping. All translations compare joint densities extended by zero, leaving the other coordinates fixed.
\end{enumerate}

To spell out the integration, fix all witnesses and write $K_a(u_a)$ for the conditional law in direction $a$. Before passing to translation classes the integrand is a tensor product of the $K_a$. Replacing just $K_c$ gives a mass error at most
\[
 \int g_1(0;u_c)\,\|K_c(u_c)-K'_c(u_c)\|_1\,du_c,
\]
because the other probability factors have norm one and can be integrated out. If the comparison requires a shift in $u_c$, first change variables in the joint density, paying its integrated translation error. No conditional density given the other offsets needs to be bounded.

We may telescope these comparisons even for dependent offsets at a node. There are fewer than $2M$ oriented internal incidences and at most $M$ terminal ones. Summing also over the faces, the chart errors, the relative weight errors and the discarded scales are covered by
\[
                 \xi=10^5M^5\tau,
\]
which we take below $1/2$. These bounds hold for each pair of trees chosen before the scale, hence also after averaging. In comparisons between two deletions we first simulate both faces from the same full tree at the same scale.

\subsection{The star contribution}

On a good scale with a surviving internal edge, the total internal length $W$ exceeds $R$, so the raw operator of Section~\ref{s15} vanishes. On a star $W\le M\tau R$. Replacing $g_p(W;u)$ by $g_p(0;u)$ costs at most $MW/R$. The heights defined by the original attachments are precisely those given by the terminal lengths. Use the same rule for trees and targets in the two constructions on stars. Bad scales cost at most $2\tau$ and repeated entries give zero after alternation by symmetry. Thus, before adding terminal words, the alternating star contribution is within $\xi$ of the average of the raw operators in degrees two through $n$.

\section{Coning across merged edges}\label{s20}

Fix a tree of at most $M$ labelled leaves with internal valences at least three, positive internal weights and charts of diameter at most $m$ as above. The construction uses two facts from Section~\ref{s19}. Up to events of probability at most $\xi$, deletion leaving at least three leaves gives the pruned tree. The joint law of the surviving charts restricted to the surviving incidences agrees with the face law within $\xi$ in mass, modulo separate left translations. When a branch is extended, its incidence at the surviving node is retained. The weights restrict, adding on a merged edge, to relative error at most $\xi$ before sampling the charts. We allow repeated group entries, keeping the labels distinct.

There are two tasks in joining the charts. When two internal edges merge, the longer random word should determine the scale of the result. When a chart disappears, the short displacement between its two surviving incidences should be undetectable in the joined word. The first task concerns lengths, the second the law of the letters given the length.

\subsection{Reconstruction by random words}

Conditional on the weighted tree, give the internal edges independent exponential clocks with rates equal to their weights, independently of the charts and offsets. With $p$ edges the ranks run from $1$ to $p$, the smallest time receiving rank $p$. Deleting an edge restricts this order, and merging two edges keeps the higher rank, with ranks then renumbered consecutively. Indeed the minimum of independent exponentials has rate the sum of their rates. A relative error $\xi<1/2$ in each rate costs at most $4M\xi$ in mass, since the derivative of $ae^{-at}$ with respect to $\log a$ has integral in absolute value at most two.

Put $D=\max(1,M-3)$. Independently choose a finitely supported rational law on positive integers $i_1<\cdots<i_D$ as in Lemma~\ref{t4.2}, with every increasing sublist of size $j$ within $\xi$ of the first $j$ indices in mass. Given the clock order, the surviving indices form a prescribed sublist. This comparison therefore applies after averaging over indices, before conditioning on their values.

Choose an integer $L\ge\max(4,m)$. For $p$ internal edges use the first $p$ indices. An edge of rank $h$ has scale $L^{i_h}$ and receives an integral length uniform in $[u,2u)$ for its scale $u$. Conditional on the scales, the lengths are independent. Distinct scales differ by a factor at least $L$. Let $n_*$ be the largest possible scale and fix an integer $T\ge L(2n_*+m)$. Terminal lengths are independently uniform in $[T,2T)$.

Use a symmetric generating alphabet of $d$ letters including the identity. Join the two incidences of an internal edge by a word of the chosen length in independent uniform letters. Starting from a root chart, translate each successive chart on the left so that the arrival point is the departure point multiplied on the right by the word. Reversing the traversal reverses and inverts the letters, preserving their law. Append a word to each terminal incidence in the same way. All words are independent. This gives an ordered tuple modulo simultaneous left translation, with law independent of the root. The diameter, including any point along an internal word, is at most
\[
             4T+M(2n_*+m).
\]

Denote the law on $q+1$ leaves by $R_q$ and its alternating image by $A_q$. On a tree with internal edges choose an apex uniformly among the positions along the highest-ranking internal word, including its endpoints. Prepend the apex to the tuple and alternate. Write $H_q$ for the expectation, using zero on a star. Write $Q_q$ for the expected alternating tuple with the indicator of a star. These operators have norm at most one. Randomly permuting the input positions and undoing the permutation on the leaves makes the laws equivariant under permutations. On a face the induced permutation is again uniform.

\subsection{The cost of inserting a word}

Every displacement in a chart can be written with exactly $m$ letters by padding with identities. In a word of $t$ independent uniform letters, forcing such a fixed block at position $j$, counted from zero, gives density $D_j=d^m\mathbf1_{\{\text{block at }j\}}$. It has mean one and variance at most $d^m$. Two such densities are independent at distance at least $m$. Let $b$ denote the recorded data, including $t$, and let $p_{b,j}$ be joint weights of total mass at most one. Forgetting the position but retaining $b$, the cost of replacing the forced block by random letters is at most
\begin{equation}\label{eq-insert-word}
 \sum_b\left\|\sum_jp_{b,j}(D_j-1)\right\|_1
 \le\sum_b\sqrt{2md^m\sum_j p_{b,j}^2}
 \le\sqrt{2md^m\,\#\{b\}\max_{b,j}p_{b,j}} .
\end{equation}
The first inequality follows by bounding covariances and using $2xy\le x^2+y^2$, the second by Cauchy--Schwarz. In each application we can fix the charts and the data outside the concatenated path. This fixes the block without revealing its position. The tuple is obtained by a pushforward, which cannot increase the error.

The estimate depends on which variables are recorded. If the position $j$ were part of the output, the forced block could be detected by inspecting $m$ letters. For instance, for a single fixed position the mass distance is $2(1-d^{-m})$, independently of the length of the word. In the next comparisons we specify the data retained when the position is forgotten. This is especially important when the output includes the apex of a cone.

\subsection{Three types of suppression}

\emph{Two internal neighbours.}
Orient the merged path from the smaller scale $u$ to the larger scale $v$. The concatenation has an independent word at either end and the displacement in the suppressed chart in between. Conditional on the scales, record its total length $b=t$, with $j$ the shorter length. There are at most $5v$ values of $t$ and each weight is at most $1/(uv)$. Equation~\eqref{eq-insert-word} costs at most $\sqrt{10md^m/u}$. The length distribution is within $2(2u+m)/v$ of uniform on $[v,2v)$ by shifting the latter law for each shorter length.

If the apex lies on the longer bridge, first replace it by a uniform position on the entire concatenation, at cost at most $2(2u+m)/v$. The new choice is a kernel of the concatenation and its length alone, so it does not reveal the cut in~\eqref{eq-insert-word}. An apex elsewhere can be retained. The shorter bridge cannot have highest rank. The length and apex changes together cost at most $12/L$.

\emph{A terminal neighbour, apex elsewhere or absent.}
Two leaves at a trivalent node form a cherry. Deleting either leaf concatenates an internal bridge of scale $u$, a fixed block of length $m$ and the remaining terminal word of scale $T$. With at most $4T$ total lengths and weights at most $1/(uT)$ the cost of a fresh terminal word is at most
\[
                    \sqrt{8md^m/u}+2(2u+m)/T .
\]
An apex on any other bridge can be kept by conditioning on that bridge.

\emph{A terminal neighbour, apex on the disappearing bridge.}
We compare the two deletions of the cherry directly. Orient the bridge towards the disappearing node and let $N_e$ denote its length. Record $b=(\ell,t)$, the distance in letters to the apex and the length from there to the surviving leaf. The prefix of length $\ell$ has independent uniform letters in both comparisons. In the suffix the block starts at $j=N_e-\ell$. Given $\ell,t,j$, both $N_e$ and the terminal length are fixed. The uniform apex thus gives joint weights at most $1/(u^2T)$, and there are at most $8uT$ pairs $(\ell,t)$. Replacing the block costs at most $\sqrt{16md^m/u}$. After this replacement the surviving leaf has the same joint law with the apex in both deletions. The different displacements in the disappearing chart were the only distinction.

Recording the total length and the apex does not force us to record the end of the bridge. Indeed, for fixed $\ell,t$ the possible cuts have
\[
 N_e=\ell+j,\qquad
 \text{terminal length}=t-j-m.
\]
For each admissible $j$ the two length probabilities contribute at most $1/(uT)$ and the choice of apex at most $1/u$. This explains the extra factor $1/u$ in the joint weights. It compensates for recording a position with order $u$ possible values.

\subsection{Face and homotopy estimates}

Set
\[
  E=\xi+1/L+\sqrt{md^m/L},\qquad C_M=100(M+1)^2 .
\]
For each deletion leaving at least three leaves, the mass norm on ordered generators satisfies
\[
        \|d_i R_q-R_{q-1}d_i\|\le C_M E .
\]
Indeed either one forgets a position, merges two bridges or suppresses one terminal bridge. Use the comparisons without an apex, then those of the charts, clocks and indices. The constant covers the costs $4M\xi$ for the clocks, $\xi$ each for charts and indices, twice the probability of discarded events, and the length and insertion costs above.

On alternating chains, for $q\ge2$ and $H_1=0$, we also have
\begin{equation}\label{eq-cone-merge}
     \|A_q-Q_q-\partial H_q-H_{q-1}\partial\|
           \le 10(M+1)C_ME .
\end{equation}
In degree two only the star occurs. In higher degrees the boundary of the cone on a nonstar tuple is the tuple minus the signed sum of the cones on its faces with the inherited apex. Faces of stars are stars except on the discarded events. For a deletion outside a cherry the apex is retained or treated by internal merging. This compares the inherited cone with $H_{q-1}d_i$.

For a cherry with indices $i<j$, the two inherited cones cancel up to the terminal errors just proved. Moving the surviving leaf between the two positions takes $j-i-1$ transpositions, so the boundary signs give opposite total signs. The two corresponding terms of $H_{q-1}\partial$ also cancel up to the stated error. For this cancellation simulate both deletions from the same full tree at the same scale. Use the surviving charts, restricted order and surviving indices, a fresh terminal word in the direction of the suppressed bridge and the apex on the highest surviving bridge. If none survives both terms vanish. These data are common to the two deletions. The comparison is made after averaging over indices and clocks, with the cherry determined by the tree before drawing either. Thus one never needs to match an apex on a disappearing bridge to a newly chosen apex. Summing the face errors gives~\eqref{eq-cone-merge}.

For example, on a tree of type $2+1+2$ the middle deletion merges two bridges. Each of the other four deletions belongs to one of two cherries, one of which removes the bridge carrying the apex. In type $2+2$ both cherries remove the only bridge.

\section{Extending the dual solution}\label{s21}

Let $G=\prod_{i=1}^r G_i$ for discrete groups $G_i$. Write $B_i$ and $B$ for the ordered homogeneous bar complexes of coinvariants of the factors and the product. In degree $q$ we have an isometric identification $B_q=\bigotimes_i (B_i)_q$ with simultaneous face maps. All norms are mass norms, using the projective tensor norm and the sum over multidegrees in total complexes. We use completions only for bounded operators.

Let $D_i$ be the alternating bar complex of coinvariants with degree one quotiented out. This is a chain quotient since $\partial_1=0$, and now $\partial_2=0$. Let $a_i:B_i\to D_i$ be alternation followed by the quotient. Write
\[
 D=\operatorname{Tot}\bigotimes_iD_i,\qquad
 A=(\otimes_i a_i)\mathrm{AW}:B\longrightarrow D .
\]
Here $\mathrm{AW}$ is Alexander--Whitney, using all ordered cuts with one position shared by consecutive windows. Thus $\|A_q\|\le d_q=\binom{q+r-1}{r-1}$. The suffix $s$ denotes the subcomplex given by diameter at most $s$ in each row separately.

Two spaces of test chains occur in the program. The coordinates of an ordinary homology class are easiest to read in $D$, where the degrees in the different factors can vary. The unit norm constraint belongs on $B$, where a basis element is a single ordered tuple. Even when $F$ is known on $D$, bounding $F A_n$ alone could be too expensive. We keep a variable $h$ on the ordered complex so that the coboundary $\delta h$ can lower the cost of the representative without changing its values on cycles.

\subsection{A decomposition with bounded primitive}

Every bounded $n$-cocycle $f$ on $B$ of norm at most one has a decomposition
\[
 f=F A_n+\delta h,\qquad
 \delta F=0,\qquad \|F\|\le b,\quad \|h\|\le c,
\]
with integers $b,c$ computable from $n,r$. We impose no finite tensor rank condition on $F$.

In one completed ordered bar complex put
\[
 s_1[g]=\sum_{j\ge0}2^{-j-1}[g^{2^j}\mid g^{2^j}],
\]
and take $s_1$ zero outside degree one. Here $[a\mid b]=[1,a,ab]$. Since $\partial[a\mid a]=2[a]-[a^2]$, the partial sum through $j$ has boundary $[g]-2^{-j-1}[g^{2^{j+1}}]$. Thus $\|s_1\|\le1$ and $\partial s_1=1$ on degree one in the completion.

The series defining $s_1$ explains why we passed to the completion. The tail of the series after index $j$ has mass at most $2^{-j-1}$. Thus a bounded cochain can be evaluated on the filling, although the edge $[g]$ need not bound in the ordinary bar complex. In particular we cannot infer that the quotient by degree one preserves ordinary homology.

It follows that $p=1-\partial s_1-s_1\partial$ kills degree one and has norm at most four. If $E$ is the alternating projection in the ordered bar complex, then $pE=Ja$, where $J$ is the alternating inclusion except that in degree two we also apply $1-s_1\partial$. This is a chain map since $a$ is a chain surjection. We have
\[
 1-Ja=\partial U+U\partial,\qquad U=V+s_1 E,\qquad
 \partial V+V\partial=1-E .
\]
Before taking coinvariants, construct $V$ recursively by coning the cycle $(1-E)x-V\partial x$ to the first vertex of the tuple $x$. We can use $V_0=0$ and the norm bounds $v_0=0$, $v_q=2+(q+1)v_{q-1}$.

Likewise on the product construct $W$ with
$1-\mathrm{sh}\,\mathrm{AW}=\partial W+W\partial$, using the usual shuffle and Alexander--Whitney chain maps on unnormalized chains. These cones are equivariant under translations in the respective rows. The shuffle has norm at most $q!$ in total degree $q$, so take $w_0=0$ and $w_q=1+q!d_q+(q+1)w_{q-1}$. Tensor the first homotopies, using $Ja$ on preceding factors, $U$ on the current one and the identity on the rest, with the Koszul signs. This gives a homotopy $L$ from the identity to $\otimes_i J_i a_i$. Thus
\[
 1-\mathrm{sh}(\otimes_iJ_i)A=\partial T+T\partial,
 \qquad T=W+\mathrm{sh}\,L\,\mathrm{AW}.
\]
Take $F=f\,\mathrm{sh}(\otimes_iJ_i)$ and $h=fT_{n-1}$. We may use
\[
 b=n!4^r,\qquad c=w_{n-1}+n!d_{n-1}r4^{r-1}(v_{n-1}+1).
\]
The only infinite fillings used here are evaluated by bounded cochains. No closed range hypothesis on coboundaries is required.

\subsection{Data required in each row}

Fix $0<\eta\le1$ and a common final radius $s$. We require the following data in each row.
\begin{enumerate}
\item
Probability kernels $R_{i,q}:(B_i)_q\to(B_i)_{q,s}$, extended linearly, for $0\le q\le n$. They commute with permutations and commute with each face to mass error at most $\eta$ for $3\le q\le n$. If $n=2$ require this also for $q=2$. In degree zero the vertex is unique. Equivariance under permutations gives $a_iR_i=S_i a_i$ for a contraction $S_i:D_i\to D_{i,s}$. In particular the alternating output vanishes on repeated entries.
\item
A chain map $P_i:D_i\to D_{i,s}$ through degree $n+1$, of norm at most two through degree $n$, identical in degree zero. Prescribe ordinary cycles in the initial radius, before quotienting out degree one. For each of their images $z$ under $a_i$, the chains $P_i z$ and $z$ must be homologous in $D_{i,s}$.
\item
Operators $H_{i,q}:(D_i)_q\to(D_i)_{q+1,s}$ through $q=n$, zero in degree zero, with
\[
  \|S_i-P_i-\partial H_i-H_i\partial\|\le\eta
\]
through degree $n$ in the truncated complex. No separate quantitative bound on $H_i$ is needed.
\end{enumerate}
In the application to hyperbolic groups we treat $n=2$ separately, avoiding any condition on two-position marginals.

\subsection{The finite program}

\begin{theorem}[Extension by rows]\label{t21.1}
Suppose the three conditions hold and the truncated spaces have finite bases. Consider classes spanned in the ordinary K\"unneth decomposition by products of the prescribed initial cycles and terms with at least one degree-one factor. On these classes the program below gives simultaneous bounds
\[
 \|\alpha\|_1\le m_s(\alpha)\le
 \bigl(1+r\eta[b d_n(n+(1+\eta)^{r-1})+c(n+1)]\bigr)\|\alpha\|_1.
\]
\end{theorem}

\begin{proof}
Maximize $F(t)$ over $F\in D_{n,s}^*$ and $h\in B_{n-1,s}^*$ subject to
\[
 F\partial_{n+1}=0,\qquad \|F\|\le b,\quad \|h\|\le c,\qquad
 |F A_n x+h\partial x|\le1
\]
for every ordered product tuple $x$ of row diameters at most $s$. To form $t$, decompose $\alpha$ in ordinary homology, discard terms involving degree one and tensor the $a_i$-images of the chosen cycles in the remaining terms. This represents $A_*\alpha$ in the full complex, since $\mathrm{AW}\,\mathrm{sh}$ induces the identity on homology. Restricting the preceding decomposition of a norming cocycle proves $m_s(\alpha)\ge\|\alpha\|_1$ by Hahn--Banach.

\emph{The primitive on ordered tuples.} Fix a feasible pair $(F,h)$.
Fix an input $x$ and denote by $\lambda_i$ the law of row $i$ after sampling and then deleting column $j$. Let $\lambda'_i$ be the law obtained by first deleting that column and then sampling. For this face the difference of the two product laws is
\[
 \sum_{i=1}^r
 \left(\bigotimes_{k<i}\lambda'_k\right)
 \otimes(\lambda_i-\lambda'_i)
 \otimes\left(\bigotimes_{k>i}\lambda_k\right).
\]
Testing with $h$ costs at most $cr\eta$ on this face. In particular it would not suffice to know that the signed sum of the row errors was small.

Let $R_q$ be independent sampling in the rows at the common degree $q$. Telescoping one row at a time gives
\[
 \|\partial R_n-R_{n-1}\partial\|\le(n+1)r\eta,\qquad
 \|A_nR_n-(\otimes_i S_i)A_n\|\le d_nrn\eta .
\]
For the first inequality compare deleting a column after sampling with sampling on that face. Each row contributes at most $\eta$ for each of $n+1$ faces, since all other factors are probability laws. This comparison must precede alternation. A repeated entry in one row need not give a repeated product vertex.

\emph{The windows of a cut.}
For the second inequality fix a cut of $\mathrm{AW}$. For example, in degree four with two factors the cut $(2,2)$ keeps positions $0,1,2$ of the first row and $2,3,4$ of the second. Each window can be extracted by two deletions. Although position $2$ occurs twice, its two entries belong to independent row samples. There is no analogous independence for two overlapping windows of a single row.

Degree-one windows vanish on both sides, and degree-zero windows always give the unique vertex. A longer window is obtained by successive deletions of outside columns. Suppressing degree indices, the defect is
\[
 D_k\cdots D_1R-RD_k\cdots D_1
 =\sum_{j=1}^k D_k\cdots D_{j+1}(D_jR-RD_j)D_{j-1}\cdots D_1
\]
for the ordered face operators $D_j$. Each is contractive, and even the last deletion leaves at least three positions. Thus the cost is at most $n\eta$ per row. Windows may share columns, but they act on independent rows for each fixed input. Alternating now gives the asserted estimate.

\emph{Correcting the tensor term.}
The operator $S_i$ has the required norm but may fail to commute with the boundary. The map $P_i$ acts correctly on homology but may be far from $S_i$. Adding the homotopy boundary to $P_i$ keeps its homological action and brings it within $\eta$ of $S_i$.

Set
\[
 U_i=P_i+\partial H_i+H_i\partial,\qquad U=\otimes_i U_i .
\]
Set $H_{i,n+1}=0$, retaining $H_{i,n}\partial$ in $U_{i,n+1}$. These are chain maps through degree $n+1$ since $\partial^2=0$. Through degree $n$ we have $\|U_i-S_i\|\le\eta$ and $\|U_i\|\le1+\eta$. Consequently
\[
       \|U-\otimes_iS_i\|_n\le r\eta(1+\eta)^{r-1}.
\]
On a prescribed cycle $z$, $U_i z-P_i z=\partial H_i z$. Replacing one factor at a time shows that $U$ preserves the prescribed products in truncated homology.

The global cochain
\[
                     f'=F U A_n+\delta(hR_{n-1})
\]
is closed because $U,A$ are chain maps and $F$ vanishes on truncated boundaries. We have
\[
\begin{aligned}
 f'-(F A_n+h\partial)R_n
   &=F(U-\otimes_i S_i)A_n\\
   &\quad+F\bigl((\otimes_i S_i)A_n-A_nR_n\bigr)
         +h(R_{n-1}\partial-\partial R_n).
\end{aligned}
\]
The term $(F A_n+h\partial)R_n$ averages feasible evaluations and has norm at most one. Estimating its two summands separately would lose this bound. The three errors give
\[
 \|f'\|_\infty\le 1+b d_nr\eta\bigl(n+(1+\eta)^{r-1}\bigr)+c(n+1)r\eta .
\]
Since $U$ takes the full homology relation defining $t$ into the truncated complex and preserves the prescribed products there, $\langle f',\alpha\rangle=F(t)$. Duality gives the upper bound.
\end{proof}

\subsection{Matrices of the program}

Normalize the first column to the identity in each row and retain only lists of row diameters at most $s$. In $D$ reduce by signed permutations in each factor and discard orbits with odd stabilizers. Form the rational matrices
\[
       B'=\partial^D_{n+1,s},\qquad C=A_{n,s},\qquad E'=\partial^B_{n,s}.
\]
For a tensor of multidegree $(q_i)$, row $i$ in the differential carries the sign $(-1)^{q_1+\cdots+q_{i-1}}$. Each cut in $C$ contributes the normalized tensor of windows with its sign. Repeated contributions to one entry add.

Let $T$ now denote the matrix whose columns are the chosen $t_j$ for a basis of classes. In column coordinates $y,z$ for $F,h$, project by $(y,z)\mapsto T^t y$ the polytope
\[
 (B')^t y=0,\quad |y|\le b\mathbf1,\quad |z|\le c\mathbf1,\quad
      |C^t y+(E')^t z|\le\mathbf1 .
\]
All inequalities are componentwise. For class coordinates $a$ the objective is $(Ta)^t y$ without eliminating auxiliary variables. Only the radius and norm bounds enter the construction. The infinite kernels and dyadic section need never be evaluated.

\section{Effectivity for products}\label{s22}

\subsection{Choice of parameters}

We verify the hypotheses of Theorem~\ref{t21.1} for $n\ge3$. Use maximum degree $n+1$ in Section~\ref{s15}, so $N=M=n+2$. The alternating operator $A_q$ of Section~\ref{s20} gives $S_i$ in Section~\ref{s21}. The star term $Q_q$ of Section~\ref{s20} includes the terminal words, whereas the raw operator of Section~\ref{s15} precedes them.

It is useful to trace the two constructions on the same input. Sampling the reconstructed tuple gives $R_i$ and hence, after alternation, $S_i$. Its nonstar part is accounted for by the cones of Section~\ref{s20}. The remaining star term is compared with the average of the single-factor compressions. For this comparison both outputs must have the same terminal noise. We put that noise on the corrected chain map only after filling its defects.

At each scale rectify the raw operator before taking coinvariants in the full alternating complex, including degree one. Average over the scales, apply independent terminal words, then take coinvariants and pass to $D_i$. This gives $P_i$. The terminal length law uses the same $T$ at all scales. The resulting operator on vertices is equivariant, and independent sampling commutes with the faces and with permutations. On a small alternating chain use its ordered alternating inclusion before the degree-one quotient and integrate the prism
\[
           \sum_{j=0}^q(-1)^j[x_0,\ldots,x_j,y_j,\ldots,y_q]
\]
for the sampled vertices $y_j$. The marginals on faces agree. After alternation and passage to coinvariants, the prism boundary on a genuine small cycle gives the difference between the noisy cycle and the original one. Its tuples have diameter at most $s_0+4T$. We apply this argument only to cycles that already have zero boundary before quotienting out degree one.

Let $a_q$ be the correction coefficients of Section~\ref{s15}. Replacing the raw operator by the identity on the initial tuples costs at most $4M^2L_0s_0/R_0$ in degrees at least two. Adding the rectification cost and the star comparison gives
\[
 \zeta=\xi+\frac{4M^2L_0s_0}{R_0}
       +\frac{100(M+1)^4(1+e+J+L_0s_0)(1+\max_{q\le n+1} a_q)}{R_0}
\]
as a bound on the distance from the star contribution to $P_i$ in degrees two through $n$. In degree zero use the identity. For $R_{i,1}$ take the coincident pair, since no required face comparison reaches degree one.

For the constants of Section~\ref{s21} take
\[
 \eta=\min\left\{\frac12,\,
 \frac{\epsilon}{r[b d_n(n+2^{r-1})+c(n+1)]}\right\}.
\]
We choose the parameters in the order below because the word-insertion error contains $d^m$. The chart diameter $m$ depends on the largest geometric scale. Choosing a word scale before that diameter is fixed would give no control of this error.

Choose $\tau$ so small that $(1+10(M+1)C_M)\xi<\eta/4$. Increase $R_0$ until $\zeta-\xi<\eta/4$ and the initial geometric condition holds. The coefficients $a_q$ are independent of these choices. Determine the finite set of scales and the bound $m$, then choose the integer $L\ge\max(4,m)$ so large that
\[
       10(M+1)C_M(1/L+\sqrt{md^m/L})<\eta/2 .
\]
Choose the finite law of Lemma~\ref{t4.2} to tolerance $\xi$, then $T$. The face estimate and~\eqref{eq-cone-merge} give conditions 1 and 3 of Section~\ref{s21}, and $\|P_i\|\le1+\zeta\le2$ through degree $n$.

To check the error budget, write the difference in condition 3 as the sum of the cone error in~\eqref{eq-cone-merge} and the difference between the star term and $P_i$. Its norm is bounded by
\[
  (1+10(M+1)C_M)\xi+(\zeta-\xi)
   +10(M+1)C_M(1/L+\sqrt{md^m/L}).
\]
The three terms account respectively for the geometric and index comparisons, the relative correction, and the insertion of words. The bound is less than $\eta$ simultaneously in all the required degrees.

The radius must accommodate the rectified tuples \emph{after} the terminal words have been appended. Put
\[
   D_0=R_{\max}+100(M+1)(1+e+b_0+L_0s_0).
\]
Choose $s$ larger in every row than
\[
  \max\{4T+M(2n_*+m),\,s_0+4T,\,4^{n+1}D_0+4T,\,10\Delta+10\}.
\]
Indeed $\rho$ dominates the word metric before the terminal words, which add at most $4T$ to the word diameter. Use strict rational upper bounds and take the maximum of the resulting radii. All relations in a smaller truncation remain valid in a larger one. The search for the law of indices terminates by Lemma~\ref{t4.2}, though the resulting radius may be very large.

\subsection{Reading the input}

In each factor compute a hyperbolicity constant and solve the word problem as in Dahmani--Guirardel~\cite[Section 2.3.1]{b8}. Take $s_0$ at least the Rips threshold in every row. The augmented alternating Rips complex before coinvariants is acyclic by the vertex elimination of Section~\ref{s15}. Its modules are projective over the rational or real group ring because stabilizers of nonempty finite sets are finite and one can average with the orientation sign. Enumerating balls and comparing orbits, with odd stabilizers discarded, gives finite coinvariant bases. Rational elimination computes ordinary homology bases and representative cycles.

For a given ordered cycle one may enlarge $s_0$ to include its support, or enumerate rational boundary relations with the prescribed basis. Apply Alexander--Whitney and alternate before quotienting out degree one. Compute the ordinary K\"unneth decomposition in the finite factor complexes, then project to $D$. In particular $H_2(D_i)$ need not be $H_2(G_i)$.

\subsection{Low degrees and the kernel}

In degree two the terms of bidegree $(1,1)$ have seminorm zero since they are represented by sums of tori. The seminorm of the sum of pure classes is the maximum of their seminorms. Indeed let $z,w$ be alternating cycles in ordered chains of positive masses $a,b$. Write $\boxtimes$ for pairing tuples column by column. The chain
\[
              z\boxtimes |w|/b+|z|/a\boxtimes w
\]
has mass $\max(a,b)$ since the two signs under the product of the normalized absolute measures are independent and uniform. Every individual face of an alternating cycle in positive degree vanishes, being up to sign the boundary divided by the number of positions. Thus this chain is a cycle, and Alexander--Whitney gives just the two pure classes. Zero summands may be omitted. Iterate and take infima, using projections for the reverse inequality. Taking the convex hull of the embedded approximate dual balls of the factors gives the required program. Degree one has zero seminorm and degree zero has the absolute value norm. This completes the proof of Theorem~\ref{t19.1}.

In any degree a factor of degree one gives zero seminorm by the product inequality. All other K\"unneth summands are separated by products of bounded cocycles. Indeed in each degree at least two an ordinary functional on a factor is represented by a cocycle on the finite Rips complex, which pulls back by compression to a bounded cocycle with the prescribed evaluations. This also follows from Mineyev's theorem~\cite{b14}. K\"unneth duality now identifies the kernel independently of the program.

\subsection{Minimization with prescribed ordinary evaluations}

For $n=4$ the only summands of $D_4$ are pure ones and pairs $(2,2)$. Put $V_i=D_{i,2,s}/\partial D_{i,3,s}$. The closedness constraint says precisely that the pure blocks are cocycles and each mixed block is a bilinear form on $V_i\times V_j$, since the only mixed multidegrees in degree five are of type $(3,2)$. One primitive on ordered quadruples serves all tests on five positions. Even for a purely mixed objective, the pure blocks remain free.

More generally, on a rational subspace $E$ of the normed quotient let $\lambda\in E^*$ be rational. The least sup norm $u$ of a cocycle inducing $\lambda$ on $E$ equals its dual norm by Hahn--Banach on cycles. Minimize $t\ge0$ with all bounds of Section~\ref{s21} multiplied by $t$, subject to $F(t_j)=\lambda(e_j)$ on a basis $e_j$ of $E$. Then
\[
                    t_{\min}\le u\le(1+\epsilon)t_{\min}.
\]
Restriction gives the first inequality and the extension of Theorem~\ref{t21.1} the second. Even prescribing every ordinary evaluation allows the bounded cohomology class to change by an element of the kernel of comparison. The same optimization would therefore be insufficient for a prescribed bounded class.

\subsection{Finite complexes and manifolds}

\begin{corollary}\label{t22.1}
Let $Z$ be a connected finite simplicial complex. Given an isomorphism of its fundamental group with a product of finitely presented hyperbolic groups by words in the factor generators, one can approximate the seminorm simultaneously on all of $H_n(Z;\mathbb R)$ to any prescribed relative accuracy.
\end{corollary}

\begin{proof}
Use the maximal tree labelling of Corollary~\ref{t16.4}. Each edge gives a word in every row. Partial products along a simplex give an ordered tuple in the product, and the triangle relations give compatibility with the boundary. This yields a rational matrix from a basis of $H_n(Z;\mathbb Q)$ to ordinary coordinates in the product. Precompose the objective of Theorem~\ref{t19.1} with this matrix. The mapping theorem identifies the seminorms without any asphericity assumption on $Z$.
\end{proof}

Given only the promise that such a decomposition exists, one may search for it. Enumerate finite lists of finite presentations, running the hyperbolicity detection algorithm~\cite{b38} in parallel. Add commutation relations between the factors. Enumerate possible images of generators in both directions and proofs by products of conjugates of relators that these maps respect the relators and their compositions fix the generators. A true decomposition has finite certificates for all these tests. The search need not terminate in the absence of a decomposition.

\begin{corollary}\label{t22.2}
The simplicial volume of a finite product of closed oriented triangulated manifolds with hyperbolic fundamental groups is computable. For products of noncompact rank-one symmetric spaces with the normalizations of Section~\ref{s18}, the ratio of simplicial volume to Riemannian volume of compact oriented quotients is computable, even for irreducible lattices.
\end{corollary}

\begin{proof}
In the first case shuffle the labelled fundamental cycles of the factors. In the second, construct one compact quotient for each geometry by Theorem~\ref{t18.1}. The product has its fundamental group presented by factors. Compute the numerator by the first assertion and divide by the product of the positive Riemannian volumes once its interval excludes zero. The proportionality principle~\cite{b12} transfers this ratio to every compact oriented quotient with the same Riemannian universal cover. For irreducible lattices this argument concerns top degree only.
\end{proof}

\section{Three hyperbolic volume classes}\label{s23}

Let $M_i$ be closed oriented real hyperbolic three-manifolds of curvature $-1$. Write $e_{ij}$ for the product of $[M_i]/\operatorname{Vol}(M_i)$ and $[M_j]/\operatorname{Vol}(M_j)$ in that order, with points in the remaining factors. Thus $e_{ji}=-e_{ij}$. For a skew-symmetric $r\times r$ matrix $A$ put
\[
             N_r(A)=\left\|\sum_{i<j} A_{ij} e_{ij}\right\|_1 .
\]

\begin{lemma}[Duplication]\label{t23.1}
If each row of an $m\times r$ matrix $S$ is zero or has a single nonzero entry equal to $\pm1$, then
\[
                         N_m(SAS^t)\le N_r(A).
\]
The target manifolds may differ from the source manifolds.
\end{lemma}

\begin{proof}
On universal covers define $F$ in each target coordinate by the prescribed source projection followed by an isometry of the prescribed sign, or by a constant for a zero row. The map intertwines the source lattice action with a homomorphism to the product $G$ of the orientation-preserving target isometry groups, by conjugation in active rows and the trivial map elsewhere. Write $\Lambda$ for the target lattice. For each lifted simplex $\sigma$ average $\Lambda g F\sigma$ over the invariant probability on $\Lambda\backslash G$. Right invariance removes the dependence on the lift. Taking faces commutes with averaging.

To obtain ordinary chains, first straighten source simplices by the Cartan barycentre of the vertices with barycentric weights. The minimizer of the weighted sum of squared distances is unique and smooth in the weights, including locally at the boundary by positivity of the Hessian and the implicit function theorem. Straightening commutes with faces and is homotopic to the identity by the geodesic prism. It also commutes with $F$ since barycentres in products are computed coordinatewise.

Round the target vertices to a single $\Lambda$-orbit by a Borel equivariant map of bounded displacement, using a bounded Borel fundamental domain. Straighten again. For each source simplex the rounded tuples have bounded diameter, hence finitely many orbits. Their average gives a finite chain with no increase of mass. On cycles the rounding leaves the average pairing with closed forms unchanged by Stokes applied to the face-compatible geodesic prisms. For finite input the integrands are bounded by compactness after translation and finiteness of the rounded types.

Test on products of closed forms from the individual target manifolds. The averages of the lifted forms separate by row and are invariant under orientation-preserving isometries. In degrees one and two they vanish by isotropy, and in degree zero they are constant. In degree three the average is the volume form times the integral of the original form divided by the target volume, since Haar probability projects to normalized volume. Pulling back, two volume forms on the same source coordinate give zero. On distinct coordinates we get the prescribed signs and the sign of interchanging two odd degrees. Thus the coefficient on target coordinates $k,l$ is
\[
      \sum_{i<j}(S_{ki}S_{lj}-S_{kj}S_{li})A_{ij}=(SAS^t)_{kl}.
\]
K\"unneth duality and passage to the infimum prove the claim.
\end{proof}

Taking $S$ to be the identity in both directions shows that $N_r$ is independent of the quotients. We may therefore take copies of one closed quotient. Theorem~\ref{t19.1} approximates the whole norm to arbitrary relative accuracy. The common volume factor cancels in ratios. For absolute costs one may use the quotient and volume computation of Theorem~\ref{t18.1}, refining the positive volume to the desired relative precision.

\subsection{An exact region and a uniform bound}

Use $e_{ij}$ also for the corresponding elementary skew matrix. Set
\[
 D=N_2(e_{12}),\qquad t=N_3(e_{12}+e_{23}+e_{31})/D .
\]
Here $D>0$ by the product lower bound. A star with edge coefficients $a_i$ has cost $D\max_i|a_i|$ by duplicating the second factor with signs, taking convex combinations of cube vertices and projecting. Thus $1\le t\le3/2$, using three half-stars for the upper bound. Permutations, row sign changes and a global sign allow us to order the moduli $a\ge b\ge c\ge0$ and take all coefficients positive in cyclic order. Write $N_3(a,b,c)$ in these coordinates. Then
\[
 \max\{a,t(a+b+c)/3\}\le N_3(a,b,c)/D
       \le a+(t-1)(b+c-a)_+ .
\]
Projection and cyclic averaging give the lower bound. For $a\ge b+c$ add the stars $(b,b,0)$ and $(c,0,c)$ and the remaining single edge. Otherwise subtract $(b+c-a)(1,1,1)$, leaving a triangle in the first region. This proves the upper bound and equality on the entire cone $a\ge b+c$.

For $a>0$ the ratio of upper to lower bound is at most $6-2\sqrt6$. Normalize $a=1$. On $b+c\ge1$ the ratio is nondecreasing up to $b+c=3/t-1$ and nonincreasing thereafter since $t\le3/2$. Its maximum for fixed $t$ is $6-2t-3/t$, maximized at $t=\sqrt{3/2}$. The exact value of $t$ and a closed formula on the remaining region are open here.

\clearpage
\section{Ideal cycles in the complex hyperbolic plane}\label{kl:ideal}

In the complex hyperbolic plane the orbits of ideal simplices vary
continuously. Fixing the number of orbits in a cycle still leaves an
optimization problem over all their shapes. We separate the linear
constraints on the weights from the geometry of the simplices and
use compression to bound the number of orbits needed for a prescribed
relative accuracy.

\subsection{The Cartan square and the volume class}

Let $X=\mathbb H^2_{\mathbb C}$ have holomorphic sectional curvature
$-1$ and let $B=\partial X=S^3$ in the ball model. The real
orientation-preserving isometry group $G$ contains complex conjugation
since the complex dimension is even. Its identity component is
$\mathrm{PU}(2,1)$. For null lifts $v_i=(z_i,1)$ put
$h_{ij}=\langle v_i,v_j\rangle$ for the Hermitian form with matrix
$\operatorname{diag}(1,1,-1)$, conjugate-linear in the first variable.
On distinct triples put
\[
 c_{ijk}=\frac2\pi\arg(-h_{ij}h_{jk}h_{ki}),\qquad
 \Theta=\Alt(c\smile c).
\]
Here the argument lies in $[-\pi/2,\pi/2]$. The normalized Cartan
invariant $c$ is an alternating cocycle and changes sign under complex
conjugation \cite{klG,klP}. Thus $\Theta$ is $G$-invariant. Substituting
$c_{ijk}=c_{0jk}-c_{0ik}+c_{0ij}$ into the signed average of the cup
product gives, as in \cite[formula (2)]{klP},
\begin{equation}\label{kl:pf}
 3\Theta=c_{012}c_{034}-c_{013}c_{024}+c_{014}c_{023}.
\end{equation}

Write $\omega_{\mathrm{vol}}\in H_c^4(G)$ for the continuous volume class and
let
\[
 N=\inf\left\{\|f\|_\infty:f\in Z^4_{cb}(G),\
                [f]_c=\frac{2}{\pi^2}\omega_{\mathrm{vol}}\right\}.
\]
The infimum ranges over all bounded lifts of the ordinary class.
Restriction to the identity component preserves it by finite-index
transfer. For a closed oriented quotient $M$ of $X$, proportionality
\cite{klBK} and $\Vol(M)=8\pi^2\chi(M)/3$ \cite[Section 3]{klP} give
\begin{equation}\label{kl:normal}
 \frac{\Vol(M)}{\|M\|}=\frac{\pi^2}2 N,\qquad
 \frac{\|M\|}{\chi(M)}=\frac{16}{3N}.
\end{equation}

We recall why $\Theta$ has the required ordinary class. The same
formula for $c$ with negative lifts for interior points also works on
mixed triples, by taking limits from the interior. Set alternating
cochains equal to zero on repetitions. The cocycle identities persist
there by cancellation. On interior triples $c$ integrates the
K\"ahler form divided by $\pi$ over geodesic triangles, up to an
overall sign \cite{klG,klP}. Its cup square therefore represents
$2\omega_{\mathrm{vol}}/\pi^2$, since the square of the K\"ahler form is
twice the volume form.

In the measurable boundary resolution \cite{b28,b22} the comparison
with group cochains can be made by sampling each vertex $g$ independently
from $g_*\nu$ for a probability $\nu$ in the spherical measure class
on $B$. Indeed integration gives an equivariant cochain map extending
the constants, continuous in the group variables by continuity of
transport in $L^1$. For $\Theta$ the expected prism between these
samples and the interior vertices $go$, for fixed $o\in X$, identifies
the resulting class with the interior one. The prism identity follows
by replacing the vertices one at a time and integrating, since the
laws on every face are the corresponding product laws. The same
argument on a discrete subgroup works with the deterministic ideal
vertices $g\xi$ for any fixed $\xi\in B$, using the pointwise cocycle
$\Theta$.

\subsection{Evaluation on finite ideal cycles}

Let $C_j$ consist of finite real chains on distinct $(j+1)$-tuples in
$B$, modulo alternation and the action of $G$, with the quotient
mass norm. The boundary is alternating deletion. An orbit up to
permutations contributes one generator of mass one unless it has an
odd symmetry, in which case it contributes zero.

\begin{proposition}\label{kl:duality}
\[
 N=\sup_{z\in C_4,\ \partial z=0,\ \|z\|_1\le1}|\Theta(z)|.
\]
\end{proposition}

\begin{proof}
Fix a torsion-free uniform lattice $\Gamma<\mathrm{PU}(2,1)$ and
$M=\Gamma\backslash X$. Choose $\xi\in B$ with trivial stabilizer
in $\Gamma$, avoiding the two fixed points of each nonidentity
element. Sending $g$ to $g\xi$ maps the alternating bar complex of
$\Gamma$ in coinvariants contractively to $C_*$. The mixed prism
shows that on the image of any fundamental cycle the value of
$\Theta$ is $2\Vol(M)/\pi^2$. Taking cycles of mass tending to
$\|M\|$ and using \eqref{kl:normal} gives the lower bound for
the supremum.

For the other direction, take an alternating invariant measurable
boundary cocycle $f$ representing a bounded lift of the ordinary
class, with essential norm at most $N+\varepsilon$. This uses the
isometric measurable resolution. By Bucher and Savini
\cite[Theorem 2 and diagram (20)]{hiBS} there are alternating
invariant cochains satisfying
\[
 f-a=\delta b\quad\text{almost everywhere},\qquad
 a-\Theta=\delta H\quad\text{on distinct tuples}.
\]
Indeed the bounded boundary class has a bounded representative $a$
continuous on distinct tuples, giving a bounded measurable primitive
$b$ for the first difference. For the second, the ordinary images
agree and the split torus $A$ has $H_c^3(A)=0$, so the continuous
boundary classes agree after dropping boundedness. The resulting
continuous $H$ may be unbounded. Apply this argument on the identity
component and average over conjugation. In particular $a(z)=\Theta(z)$
on each finite cycle $z$.

To estimate $a(z)$ we must use $f$ without evaluating it on a
prescribed orbit. Choose mass-minimizing representatives of the terms
of $z$. For each face choose a congruence to a representative of its
orbit, allowing a permutation. For a face with odd symmetry include
one such symmetry as well. This gives a finite list of isometries
$g$ and vertex correspondences $\xi\mapsto g\xi$.

Fix $\xi_*\in B$ and choose $g_\xi\xi_*=\xi$ for every vertex in the
list. The stabilizer $P$ of $\xi_*$ is amenable, being a finite
extension of a minimal parabolic. By Reiter's condition take compactly
supported probabilities $m_j$ on $P$ asymptotically invariant in
total variation under left translation by each
$g_{g\xi}^{-1}gg_\xi$ in the list. Choose an absolutely continuous
probability $\nu_j$ on a neighborhood of $\xi_*$ so small that every
$p\in\operatorname{supp}m_j$ sends it within spherical distance $1/j$
of $\xi_*$. Compactness of the support permits this choice. Then
\[
 \mu_{\xi,j}=(g_\xi)_*\int_P p_*\nu_j\,dm_j(p)
\]
is absolutely continuous, tends weakly to the point mass at $\xi$,
and satisfies $\|g_*\mu_{\xi,j}-\mu_{g\xi,j}\|_{\mathrm{TV}}\to0$ for
each listed correspondence.

Replace each ordered quintuple by the product of its five laws to
obtain a signed measure $z_j$ of total variation at most $\|z\|_1$.
On a face the discrepancy after a listed congruence is bounded by the
sum of four marginal discrepancies. Since the laws are absolutely
continuous, almost-everywhere invariance and alternation of $b$
apply for all these finitely many comparisons. The integrals thus
cancel up to $o(1)$ on every face orbit. For an odd symmetry the
integral equals its negative up to $o(1)$. Hence $b(\partial z_j)\to0$.
Boundedness of $a$ and continuity at the original tuples give
\[
 |\Theta(z)|=\lim_j|a(z_j)|=\lim_j|f(z_j)|
             \le (N+\varepsilon)\|z\|_1 .
\]
Let $\varepsilon$ tend to zero.
\end{proof}

\subsection{A bound on the number of orbits}

Let $N_m$ be the supremum in Proposition~\ref{kl:duality} restricted to
cycles supported on at most $m$ orbits up to permutation, including
the zero cycle.

\begin{theorem}\label{kl:support}
The numbers $N_m$ are uniformly computable and increase weakly to $N$.
Besides zero it suffices to consider primitive integral cycles divided
by their mass, with coefficients of absolute value at most $5^{m-1}$.
If $N_m=N$, a single face identification pattern and a single such
integer vector suffice for a sequence approaching $N$.
\end{theorem}

\begin{proof}
Fix $k\le m$ ordered representatives of distinct nonzero quintuple
orbits up to permutation. Among their $5k$ faces mark those admitting
an odd symmetry. Partition the other faces into orbits up to permutation
and record the sign relative to one representative of each orbit.
That sign is unique since the face has no odd symmetry. This gives an
integer boundary matrix $D$ with $k$ columns of $\ell^1$-norm at most
five. The allowed weights form the rational polytope
\[
 P_D=\{x\in\R^k:Dx=0,\ \|x\|_1\le1\}.
\]
There are finitely many patterns. Realizability is effectively
semialgebraic in the $5k$ positions on $S^3$. For congruence of two
ordered tuples quantify a complex matrix preserving the Hermitian
form and nonzero complex scalars identifying the image lifts with
the target lifts. Allow conjugation before the matrix. Take finite
disjunctions over the allowed permutations and negations for required
noncongruences. Include distinctness within each tuple, distinctness
of the top orbits and the symmetry tests in both dimensions.
Quantifier elimination \cite{b1} decides these conditions.

For fixed positions the objective is linear, with the absolute value
absorbed by central symmetry. Enumerate the vertices of $P_D$.
Each nonzero vertex $x$ has mass one by scaling. On its support $I$
of size $s$, the matrix $D_I$ has rank $s-1$. Otherwise its kernel
contains a nonzero vector orthogonal to the sign vector of $x_I$,
allowing small perturbations in both directions. Choose $s-1$
independent rows. Their signed maximal minors give an integral kernel
generator, bounded by $5^{s-1}$ in each coordinate by Hadamard's
inequality, with the empty minor equal to one. Divide by the common
divisor to obtain the primitive vector.

For each pattern project the realization set to the ten phases per
quintuple
\[
 u_{ijk}=\frac{-h_{ij}h_{jk}h_{ki}}{|h_{ij}h_{jk}h_{ki}|},
 \qquad i<j<k .
\]
The denominators are nonzero and the phases lie in the closed right
semicircle. Take the closure of this simultaneous image, so that
all limiting phases can be approached within the same pattern.
The compact set obtained is effectively semialgebraic. For each
vertex $x$ of $P_D$ maximize $\Phi_x=\sum_i x_i\Theta_i$ on it using
\eqref{kl:pf}. The supremum is unchanged by closure.

If each phase moves by chordal distance at most $\eta$, its normalized
angle moves by at most $\eta$, since $2\alpha/\pi\le2\sin(\alpha/2)$
for $0\le\alpha\le\pi$. Each product of normalized angles changes
by at most $2\eta$, hence so does $\Phi_x$. Use a rational box grid
of diameter at most $\eta$ in each phase coordinate. In each box
meeting the compact set choose an algebraic sample by real algebraic
algorithms. Evaluate $\Phi_x$ to error $\rho$ using
$\arg u=2\arctan(\Im u/(1+\Re u))$. If the largest approximation is
$t$, the maximum lies in $[t-\rho,t+\rho+2\eta]$. Taking the largest
value over all patterns and vertices, including zero, proves uniform
computability.

Every finite cycle occurs at some stage. If $N_m=N>0$, one pattern
and one nonzero vertex attain $N$ on the compact closure. Approaching
that point within the pattern gives the asserted sequence. The limit
itself need not correspond to distinct ideal vertices.
\end{proof}

\section{An effective support bound for ideal cycles}\label{kl:effective}

Theorem~\ref{t18.1} already computes $c(X)=2/(\pi^2N)$. We now
control the error from restricting the support in the ideal model.

\begin{proposition}\label{kl:rate}
Fix a torsion-free uniform lattice $\Gamma<\mathrm{PU}(2,1)$ and
a finite generating set. Let $R$ be the radius of
Theorem~\ref{t14.1} in degree four for fixed $s_0\ge10\Delta+10$
and rational $0<\varepsilon<1/2$. For the word ball $B_R$ put
\[
 m_* = 1+\left\lfloor\frac14\binom{|B_R|-1}{3}\right\rfloor .
\]
Then $N/(1+\varepsilon)\le N_{m_*}\le N$. In particular
$1-N_m/N=O_\Gamma(1/\log m)$ as $m\to\infty$.
\end{proposition}

\begin{proof}
The group is hyperbolic by its geometric action on $X$. Write
$M=\Gamma\backslash X$. In the alternating bar coinvariants
$V_*(R)$ the Rips resolution gives $H_4(V_*(R))=H_4(M;\R)\cong\R$.
Thus a fundamental cycle is specified by $\partial_4z=0$ and one
equation $\ell(z)=1$, where $\ell$ vanishes on boundaries and takes
value one on the fundamental class. The functional may be extended
linearly to all chains. Using a representative at radius $s_0$,
Theorem~\ref{t16.1} bounds the minimum mass by
$(1+\varepsilon)\|M\|$.

After splitting weights into positive and negative parts, some optimum
has at most $1+\operatorname{rank}\partial_4$ active coordinates.
Indeed a dependence of active columns permits a feasible perturbation
in both directions. At an optimum the cost is constant along it,
so one can eliminate a coordinate. An unordered tetrahedron has
exactly four distinct translates containing the identity, since its
setwise stabilizer under translation is finite and $\Gamma$ is
torsion-free. The other three vertices lie in $B_R\setminus\{1\}$.
Consequently
\[
 \operatorname{rank}\partial_4\le\dim V_3(R)
 \le\frac14\binom{|B_R|-1}{3}.
\]
The ideal vertex map in Proposition~\ref{kl:duality} increases neither
mass nor support and preserves the evaluation $2\Vol(M)/\pi^2$.
Dividing by the original mass and using \eqref{kl:normal} gives the
claim. Finally $R\le C_\Gamma/\varepsilon$ and the word ball grows
at most exponentially. Thus $m_*\le\exp(C'_\Gamma/\varepsilon)$.
Taking $\varepsilon$ of order $1/\log m$ with sufficiently large
constant and using monotonicity proves the rate.
\end{proof}

This gives a stopping rule for the support hierarchy. It requires no
effective choice of the ideal vertex and gives no bound on the cost
of quantifier elimination.

\clearpage
\section*{Part VII. Relative classes and stable commutator length}

Section~\ref{s17} minimizes the cost of filling a prescribed boundary. On a closed surface two fillings of the same boundary can differ by a multiple of the fundamental class. How does the cost change if we prescribe this multiple as well? Keeping track of it lets us ask when a finite program is exact and how large a program suffices for a given accuracy.

\section{Relative classes on a closed surface}\label{ra:relative}

Let $S$ be a closed oriented surface of genus $g\ge2$ and let $\gamma$ be a list of $m\ge1$ oriented nontrivial loops in $S$. We allow powers, repetitions and intersections. In the mapping cylinder of the map from the disjoint union of the marked circles to $S$, take homology relative to the free ends of the cylinders. Write
\[
 V=H_2(S,\gamma;\R),\quad p(\alpha)=\|\alpha\|_1,\quad
 b=\partial\alpha,\quad B(b)=\sum_i|b_i|,\quad M=4g-4.
\]
There is one more coordinate in a relative class than in its boundary:
\[
 0\longrightarrow\R[S]\longrightarrow V
 \xrightarrow{\partial} W\longrightarrow0,\qquad
 W=\left\{b\in\R^m:\sum_i b_i[\gamma_i]=0\text{ in }H_1(S;\R)\right\}.
\]
We give a criterion for exactness of finite programs on $V$. Section~\ref{ra:poly} gives a polynomial-time approximation even when the curves fill $S$.

For rational $\alpha$, $p(\alpha)$ is the infimum of $-2\chi^-(\Sigma)/n$ over oriented compact surfaces representing $n\alpha$, $n$ a positive integer. Here $\chi^-$ sums the negative Euler characteristics of the components. We may assume monotonicity: on each marked circle separately, all boundary degrees are nonzero and of the same sign \cite[Proposition 2.18]{b13}, \cite[Lemma 4.1]{raMarchand}. We view the maps as maps to $S$ with specified factorizations on the boundary. By the surface description of stable commutator length \cite{b7,b13},
\[
 \min_{\partial\alpha=b}p(\alpha)=4\operatorname{scl}_{\pi_1 S}
 \left(\sum_i b_i\gamma_i\right).
\]
The rational infimum gives the real one by density, and the minimum exists by finite dimensionality after dividing out the kernel. Both sides extend continuously on $W$.

\subsection{Keeping the circles distinct}
In the ordinary alternating bar complex a triangle $[1,x,xy]$ has boundary $[x]+[y]+[(xy)^{-1}]$ in coinvariants. One triangle can thus give three marked edges by changing circles at the vertices.

Put $G=\pi_1 S$, choose based representatives $g_i$ and take the alternating complex on $G\times I$, $I=\{1,\ldots,m\}$, modulo left translation by $G$. Denote this complex by $C$ and the subcomplex of vertices and marked edges
\[
 e_i=[(1,i),(g_i,i)]
\]
by $L$. Before taking coinvariants the full simplex is contractible and the action on cells is free, since $G$ is torsion-free. In the quotient the marked graph consists of disjoint circles. Mapping the marked edges to the prescribed paths and extending equivariantly upstairs gives an equivalence on the ambient spaces and identifies the marked maps up to homotopy. Thus $H_2(C/L)=V$, also with the corresponding integral structures. This identification alone says nothing about norms.

\begin{proposition}\label{ra:colored}
Choose a rational linear section $c_0$ of relative cycles over $V$. Then
\[
 F(\alpha):=\inf_{u\in C_3}\|c_0(\alpha)+\partial u\|_1
 =p(\alpha)+B(\partial\alpha).
\]
\end{proposition}
\begin{proof}
For rational data take rational competitors by approximation on finite supports. Clear denominators by $n$ and take the resulting $T$ oriented triangles with multiplicity. Glue opposite occurrences in each edge orbit by their labels, leaving $k=nB(b)$ edges of constant sign per colour. Splitting disconnected vertex links gives surfaces representing the same class. Each boundary component has constant colour and reads a nonzero power of its marked loop. There are no discs. Discard spheres, which represent zero by asphericity. For the remaining $T'$ triangles there are $k$ boundary vertices and $2E=3T'+k$, so
\[
 np(\alpha)\le -2\chi=T'+k-2\,\#\{\text{vertices}\}\le T-k.
\]

Conversely take a monotone surface for $n\alpha$ without spheres. Give each boundary of degree $d$ exactly $|d|$ edges of unit degree. Triangulate each component with boundary without interior vertices by cutting along arcs between marked vertices to a polygon, allowing identifications. Even the annulus with one mark per circle gives a quadrilateral. Triangulate each closed component with one vertex. This uses $k-2\chi$ triangles plus two per closed component. Before triangulating, take a connected degree $N$ cover of each closed component via a surjection to $\mathbb Z/N$, and $N$ copies of the others. The extra cost divided by $nN$ tends to zero.

In the pullback of the universal cover label lifted vertices equivariantly, using the prescribed lifted edges on the boundary. Extend over simplices in the full simplex. Contractibility upstairs gives the original map up to homotopy relative to the prescribed boundary. Repeated labels only decrease the mass. Taking infima and using continuity of finite seminorms proves the identity.
\end{proof}

\subsection{Two linear functionals on the boundary and the class}
Use geodesic representatives for a hyperbolic metric on $S$. Homotopies of the marked maps induce inverse isometries on relative homology by functoriality. Choose one orientation on each distinct underlying primitive geodesic $\omega_j$ and write $\gamma_i=\omega_{j(i)}^{d_i}$ up to free homotopy. Put
\[
 (Db)_j=\sum_{j(i)=j}d_i b_i,\qquad
 A(\alpha)=\frac1\pi\int_\alpha\omega_S,
\]
where $\omega_S$ is the area form. Project the cylinder to $S$ and straighten before integrating. The cocycle vanishes on peripheral triangles, whose lifts lie on a line. Thus $|A|\le p$ and $A([S])=p([S])=M$.

The kernel of $p$ is generated by annuli between equal powers of commensurable loops. Indeed their boundaries span $\ker D$. Conversely choose a smooth one-form of integral one on $\omega_j$ supported near a short embedded arc missing all other branches and geodesics. Its differential on straight triangles gives a bounded relative cocycle evaluating to $(Db)_j$ by Stokes' theorem. If $p=0$, subtract annuli to kill the boundary and use $A$ on the remaining absolute class.

The functional $A$ is effective. By the relative curvature formula it is $-2$ times the Euler class of $TS$ relative to the tangent framing on the geodesics, which is parallel. In particular it takes integer values on integral classes. Evaluate $c_0$ by sending vertices of colour $i$ equivariantly from a point on the axis of $g_i$. After clearing denominators compute normalized areas to total error less than $1/2$ and round. A regular $4g$-gon with angles $\pi/(2g)$ gives algebraic side pairings and axes. Degeneracy is decidable in the Klein model and otherwise the angle defect computes area. One can choose $c_0$ by triangulating a fundamental polygon and finding rational fillings of a basis of $W$ by increasing finite supports. These searches terminate by exactness. Section~\ref{ra:time} gives an alternative using only cellular coordinates for the annuli.

\subsection{Compression and stabilization}
Identify $I$ with a cyclic group of order $m$. Let $F_R$ restrict $u$ to tuples of diameter at most $R$ in $G\times I$, starting above the diameters needed for $c_0$ and the marked edges. Theorem~\ref{t14.1} applies to this hyperbolic group before taking coinvariants. Take coinvariants by $G$ alone, still of finite index. For a computable $R$ we obtain
\[
 F\le F_R\le(1+\varepsilon)F,
 \qquad P_2(c_0+\partial u)=c_0+\partial P_3u.
\]
No estimate in degree three is needed. On a rational complement of $\ker p$ put $q_R=F_R-B$ and compute $L_R=\max_{q_R\le1}B$ by linear programming in each boundary orthant. This is bounded by the maximum on the $p$-ball. Since
\[
 p\le q_R\le(1+\varepsilon)p+\varepsilon L_R q_R,
\]
halving $\varepsilon$ gives any prescribed relative accuracy. Take the convex hull of the orthant balls to obtain a single rational polytope with the same bounds, then reinstate the kernel by free variables. We did not assume convexity across orthants.

No finite $F_R$ attains $M$ on $[S]$. Each competitor is an absolute cycle since $L_2=0$, and the absolute area of each of the finitely many triangle types with vertices in the hyperbolic plane is strictly less than $\pi$. We therefore allow a direct contribution of the absolute class:
\[
 Q_R(\alpha)=\min_{t\in\R}\bigl(F_R(\alpha-t[S])+M|t|\bigr)-B(b).
\]
Then $p\le Q_R\le F_R-B$ and $Q_R$ decreases to $p$. On each closed boundary orthant $Q_R$ is subadditive and its epigraph is a rational polyhedral cone.

\begin{theorem}\label{ra:stab}
Some $Q_R$ equals $p$ on $V$ if and only if $p$ is rational polyhedral and every rational class has an extremal surface, that is, a surface attaining the normalized infimum.
\end{theorem}
\begin{proof}
Under equality the epigraph of $p$ is a convex union of finitely many rational polyhedral cones, hence generated by their combined generators. A rational optimum for rational $\alpha$ gives, by the gluing in Proposition~\ref{ra:colored}, a surface for $\alpha-t[S]$ up to scaling, of normalized cost at most $F_R(\alpha-t[S])-B(b)$. Add oriented copies of $S$ after clearing denominators. The total cost forces equality.

Conversely, for a rational class $v$ take a monotone extremal surface. Its closed components represent $t[S]$ after normalization and cost at least $M|t|$. Triangulate just the components with boundary as in Proposition~\ref{ra:colored}. Their normalized chain differs from $c_0(v-t[S])$ by the boundary of a finite chain, since $L_2=0$. A radius containing this witness gives $Q_R(v)=p(v)$. Refine the linearity cones of $p$ by boundary orthants and take a common radius for finite rational generating sets, including both signs of lineality generators. Subadditivity on each cone proves equality throughout.
\end{proof}

\subsection{Calibrated cones and disjoint cuts}
We record the covering argument used both here and in the approximation below.

\begin{lemma}\label{ra:cover}
On a connected oriented compact surface with negative Euler characteristic, suppose some boundaries map to circles with degrees $d_j\ne0$. For any common multiple $L$ of the $2|d_j|$ there is a finite cover on which every lift of every specified boundary has absolute composite degree $L$.
\end{lemma}
\begin{proof}
In positive genus take a connected double cover from a handle, trivial on the boundary. In genus zero send the boundary generators to nonzero elements of $(\mathbb Z/2)^2$ generating it and summing to zero. For three use all nonzero elements, for four use a basis twice, then add equal pairs. The regular cover gives two lifts of each boundary, each of degree two. In either construction each specified pair now has absolute composite degree $e_j$ dividing $L$. Assign the pair translations $e_j,-e_j$ on $\mathbb Z/L$ and all other generators zero. The relation holds and each cycle has length $L/e_j$.
\end{proof}

For an annulus use a cyclic cover if just one end is specified or both absolute degrees agree. Across components take copies to make the total covering multiplier common.

\begin{proposition}\label{ra:outer}
There are computable $H>0$ and $R$ such that
\[
 |A(\alpha)|\ge H B(b)\quad\Longrightarrow\quad
 Q_R(\alpha)=p(\alpha)=|A(\alpha)|.
\]
Rational classes in these cones have extremal surfaces.
\end{proposition}
\begin{proof}
For each rational $w\in W$ we first find a lift $v$ with an extremal surface of cost $A(v)$. By Calegari's immersion theorem for closed surfaces \cite[Theorem C]{raFaces}, the reduced chain with coefficients $Dw$ rationally bounds a positive immersed surface with geodesic boundary. Use the empty surface for zero. Gauss--Bonnet gives the asserted cost.

To restore the labels, cancel opposite demands $d_iw_i$ within each primitive block in rational portions. Realize cancellations by annuli after clearing denominators and taking powers divisible by both absolute exponents. For the remaining demands use Lemma~\ref{ra:cover} to make the peripheral degrees on the primitive divisible by all pertinent $|d_i|$. Among multiple copies assign each boundary to the surviving labels in the proportions of their demands, dividing its degree by $d_i$. Taking a common multiplier gives monotonicity on each label. Annuli add neither cost nor area.

In each orthant choose rational generators $w_j$ of $W$ intersected with that orthant, normalized by $B(w_j)=1$. Choose calibrated lifts $v_j$ and take $H\ge1$ bounding their areas. For $b=\sum a_jw_j$ with $a_j\ge0$ we have $\sum a_j=B(b)$. If $A(\alpha)\ge HB(b)$, then
\[
 \alpha=\sum_j a_jv_j+t[S],\qquad
 Mt=A(\alpha)-\sum_j a_j A(v_j)\ge0.
\]
The proof of Theorem~\ref{ra:stab} gives a common radius for the lifts. Subadditivity and calibration give equality, and reversal handles negative area. To find the lifts increase $R$ and solve $\partial v=w_j$, $Q_R(v)\le A(v)$ by rational linear programming. Existence proves termination and rational optimal data give extremal surfaces.
\end{proof}

Thus on $B=1$ the remaining region $|A|\le H$ is compact, since $(\partial,A)$ gives coordinates. Compactness does not imply stabilization.

\begin{proposition}\label{ra:disjoint}
If the loops can be homotoped off an essential simple closed curve $D_0$, the programs $Q_R$ stabilize at a computable radius.
\end{proposition}
\begin{proof}
Cut along $D_0$. In each piece $T$ mark the original loops there and the copies of the cut, obtaining a family $\eta_T$. A class is a tuple of relative classes $\alpha_T$ with opposite cut degrees in the same orientation of $D_0$. Indeed, adding $D_0$ to the marked subspace in the mapping cylinder gives the exact sequence
\[
 0\longrightarrow V\longrightarrow\bigoplus_T H_2(T,\eta_T;\R)
 \longrightarrow H_1(D_0;\R).
\]
Here $H_2(D_0)=0$ and the relative cells off the cut split by pieces, even for two copies in the same piece. Each $\alpha_T$ is determined by its degrees $b_T$ since $H_2(T)=0$. We claim
\[
 p(\alpha)=\sum_T 4\operatorname{scl}_{\pi_1T}
 \left(\sum_j (b_T)_j(\eta_T)_j\right).
\]

For rational classes take a monotone representative up to scaling, transverse to the cut. Compress degree-zero inverse circles by two opposite caps in the cut and push them apart. This preserves the class and does not increase cost. Discard null spheres. No remaining inverse circle bounds a disc, by incompressibility. Cutting is now additive for the cost and gives the lower bound by the relative surface formula.

Conversely the free-group theorem \cite[Theorem 4.24]{b7} gives rational polyhedral local functions and extremal surfaces. Restore separate labels as above, deleting closed components and reducing to primitive chains before adding cancellation annuli. A monotone reduced chain has no annular components since these would pair opposite powers. Uniformize cut degrees by Lemma~\ref{ra:cover}. On an annulus with two cut ends the absolute degrees agree by equality of the lengths of conjugate geodesics in $S$. With a common multiplier, monotonicity and equality of opposite totals now allow pairwise gluing. The exact sequence identifies the resulting class. Costs add, proving the formula by density and giving rational extremals.

Under the stated promise one can enumerate simple cuts in subdivisions, words in the pieces and conjugacies realizing the marks. The free-group programs determine $p$, so one can test $Q_R$ on the generators in Theorem~\ref{ra:stab} until equality holds.
\end{proof}

For non-filling chains Calegari proved piecewise rational linearity of stable commutator length and existence of extremal surfaces \cite[Theorem 4.47(3) and Example 4.51]{b7}. Forester and Malestein gave another proof \cite[Theorem 1.1 and Remark 6.3]{raFM}. In the cutting and covering argument \cite{raSurface,b7} we retain the cut degrees to distinguish relative classes with the same boundary. When the marks cross the cut, matching total degrees no longer suffices.

\section{Polynomial approximation by cutting across the marks}\label{ra:poly}

\begin{theorem}\label{ra:scheme}
Fix $S$ and its standard generators. Given nontrivial words of total length $\ell$ and a rational $0<\epsilon<1$, one can construct a rational linear program with value $U$ satisfying
\[
 p\le U\le (1+\epsilon)p\quad\text{on }V.
\]
Construction takes time polynomial in $\ell+1$, $1/\epsilon$ and the bit length of $\epsilon$. For evaluation at a rational class the running time is also polynomial in the bit length of its coordinates. Minimizing over the fibre of $b$ and dividing by four gives the same relative guarantee for stable commutator length on the span of the marked chains.
\end{theorem}

We cut along a separating circle and retain the winding of each inverse arc, up to a cutoff $K$. Two estimates are needed. A surgery bounds the total winding by the cost and the input length. A separation estimate for geodesics controls the latter error relative to the norm, after removing annuli. This proof does not use hyperbolic compression. For earlier uses of winding data in graphs of groups see Chen \cite{raChen}.

\subsection{The cost of long arcs}
Cut off a one-holed torus $T$ from $S$, leaving $T'$. Insert a cylinder with middle circle $D_0$. Retract each side up to homotopy to a rose. In a fixed orientation and parametrization the circle on the first side reads
\[
 w=abAB,\qquad A=a^{-1},\quad B=b^{-1}
\]
with equal time per letter. On the other side it reads a fixed nontrivial cyclically reduced word. We prescribe the maps on collars to realize these parametrizations. Here letters are local to the rose.

Arrange that mark $i$ crosses the cylinder $2n_i>0$ times at a common basepoint of the circle, inserting a trip out and back if necessary. Keep each occurrence distinct. Even a constant segment between crossings occupies a nondegenerate interval of the marked circle. Between crossings take fixed words on the visited side, using the handle generators. Write $\ell_i$ for the sum of their lengths on $T$ in one circuit. By concatenating fixed paths we have $\sum_i(n_i+\ell_i)=O_S(\ell+1)$. Put
\[
 N(b)=\sum_i n_i|b_i|,\qquad L(b)=\sum_i\ell_i|b_i|.
\]

Take a monotone surface $\Sigma$ for $n\alpha$ without spheres or zero-degree boundaries, reading the prescribed signed repetitions. Transversality gives $h=nN(b)$ proper inverse arcs of $D_0$ and some inverse circles. Orient them as boundary of the portion $U$ on the first side and write $U'$ for the other portion. Each arc runs from the basepoint to itself. Straighten the paths in the circle to monotone paths of their integral windings, constant for zero winding. Let $J$ be the sum of absolute windings on both arcs and circles, counting each once.

\begin{lemma}\label{ra:winding}
Without increasing the cost one can arrange that
\[
 4J\le 4(h-\chi(\Sigma))+nL(b).
\]
Here the right side uses the resulting surface.
\end{lemma}
\begin{proof}
Among such representatives of the same multiple and of no greater cost minimize $J$, then the number of inverse circles. Both are nonnegative integers. No inverse circle has degree zero, since compression with opposite caps as in Proposition~\ref{ra:disjoint} removes it. No global disc is possible because each boundary reads a nonzero power of a nontrivial word.

Compose the map on $U$ with a homotopy equivalence from the first piece to the rose that reads the prescribed boundary word and is constant along radial segments of a collar of $D_0$. Take transverse inverse images of the two edge midpoints. Each inverse arc joins inverse letters by coorientation. Consider the $c$ arcs whose two ends lie on portions reading $D_0$.

\emph{Cancellation.} None joins portions of opposite winding signs. Otherwise, since each oriented letter occurs exactly once in $abAB$, the inverse letters on oppositely traversed periods have the same phase on $D_0$. The connecting arc maps to a constant in the rose. Its image in the piece is therefore homotopic relative to its ends to the common point of $D_0$.

We describe the resulting change of the inverse image. Trim the two ends of the arc at equal small positive collar height on the $T$ side, taking radial terminal paths. The piece truncated at that height still retracts to the rose. Contract the trimmed path there relative to its endpoints and extend the homotopy across a thin strip, fixing its outer boundary. Thus no new intersections with $D_0$ are introduced. A narrow strip about the arc now maps into a cylinder chart. Push the transverse coordinate across zero along the centre of the strip, keeping the outer boundary of the surgery chart fixed. The saddle joins each incoming path to the other outgoing path, with contractible connectors in the circular coordinate. All changes are away from the marked boundary.

The original portions lie on distinct inverse components, by monotonicity of each path in $D_0$. For two arcs write $s,t$ and $s',t'$ for the unsigned lengths before and after the cuts, in turns. All four are positive since the cuts are at letter midpoints and the ends at the basepoint. After straightening, the new absolute windings are $|s-t'|$ and $|t-s'|$, with strictly smaller sum. For an arc and a circle one inserts the entire opposite winding into the arc, and for two circles one adds their signed degrees. Both decrease $J$, a contradiction.

\emph{Counting discs.} Cut $U$ along just the $c$ arcs. Each resulting disc without any prescribed segment has at least four cut sides. Indeed a disc without sides would bound a nonzero power of the incompressible circle. Between successive cut sides the letter midpoints are consecutive. Any skipped midpoint would start an ignored arc ending on a prescribed segment in the same disc. Even a constant prescribed segment counts here. All intervals on this disc run in the same direction around $D_0$, by cancellation. Number the letters of the period in that direction modulo four. Crossing a cut side adds two, passing to the inverse letter. The next interval adds one. Thus three times the number of sides vanishes modulo four.

At most $h$ discs contain prescribed segments. Each cut gives two sides. On the other side every disc contains a prescribed segment. Hence
\[
 \chi(U)+c\le h+c/2,\qquad \chi(U')\le h,\qquad
 \chi(\Sigma)=\chi(U)+\chi(U')-h.
\]
Of the $4J$ letters along the cut at most $nL(b)$ pair with prescribed letters. Thus $4J\le2c+nL(b)$ and $c\le2(h-\chi(\Sigma))$.
\end{proof}

If an arc has absolute winding greater than $K$, concentrate its winding on an interior subinterval and replace it by a constant arc and a circle of the original winding. To do so puncture a small half-disc on either side of the subinterval. Map the diameter constantly and put the missing signed degree on the new hole with its boundary orientation. The total degree on the boundary of each punctured half-disc is zero, so the map extends in the collar, keeping the transverse coordinate on the appropriate side except at the diameter and hole. Glue the two holes and the two diameters. This replaces a disc by a one-holed torus. The relative class is unchanged since the modification lies in a collar with zero second homology. It costs four units. These changes have disjoint supports and at most $J/(K+1)$ are needed.

Consequently, if a program reconstructs surfaces and admits the resulting witnesses, its normalized minimum satisfies
\begin{equation}\label{ra:error}
 p(\alpha)\le U_K(\alpha)\le
 p(\alpha)+\frac{2p(\alpha)+4N(b)+L(b)}{K+1}.
\end{equation}
Indeed, divide $4J$ by $n$ in Lemma~\ref{ra:winding} and take a sequence of surfaces approaching the infimum. Only arcs need a cutoff.

\subsection{A finite program for bounded arc windings}
We describe the constraints and prove both assertions about witnesses. We allow either direction on each marked boundary component, fixed along that component. This includes all monotone witnesses and makes addition of solutions possible. The band and polygon construction uses the turn graphs and surface programs of \cite{raTurn,raCW}. Here words need not be reduced and local discs contribute to the objective.

\emph{Boundary transitions.}
On each side a mixed boundary alternates prescribed segments and cut arcs. Label a segment by mark, direction and position in the oriented period. An arc from the end of segment $i$ to the start of segment $j$ on $T$ has type $(i,j,k)$, $-K\le k\le K$, and reads $w^k$. Its opposite on $T'$ runs from the end of the predecessor of $j$ to the start of the successor of $i$, with winding $-k$ in the common orientation. Predecessors and successors use the marked directions, which are unchanged. Require equal counts of opposite types. Thus gluing at either end continues the marked period exactly.

These rules give a directed graph with a start and end state for each segment, joined by its word, and arc blocks connecting the appropriate end and start states. Add disjoint cycles for pure boundaries reading successive periods of $D_0$, one cycle per sign. Expand all blocks into letter transitions with private internal states. In this encoding only, replace empty blocks by a letter followed by its inverse. Each block count is the count of its first transition. On each mark prescribe the signed difference of the two directional counts at each corresponding segment position to be its degree $b_i$. Require the signed sum of pure periods on both sides to vanish.

\emph{The class.}
Prescribe also the sum on $T$ of arc windings and signed pure periods. To see which number to use, take one vertex, an edge $d$ for $D_0$, the handle generators and two cells with attaching words
\[
 [a_1,b_1]d^{-1},\qquad d\prod_{i=2}^g[a_i,b_i].
\]
Before reading the cellular chain, contract each inverse pair inserted for an empty block, keeping its endpoints fixed. Marked segments use only the handle generators. In the cellular mapping cone a relative class consists of the marked degrees and a two-chain with the corresponding marked boundary. There are no three-cells. The coefficients of the two cells are equal by the equation on $d$. The required number is the coefficient of $d$ in the boundary of the first part, the negative of that common multiplicity. Indeed, cellular approximation on each side relative to the prescribed paths reads exactly this coefficient on its cut boundary. Adding $[S]$ changes the number by one in absolute value, so this last constraint distinguishes all lifts of $b$.

\emph{Rectangles and polygons.}
A rectangle is an oriented band with long sides reading two inverse letter transitions in boundary orientation. Keep both short sides distinguished. If the transitions are $s\to t$ and $u\to v$, the short sides as read on the complementary polygons have types $s\to v$ and $u\to t$. Keep parallel types distinct. A polygon is a directed circuit of these short sides, allowing monogons and bigons. Matching states at a corner says precisely that the preceding and following letters on the outer boundary concatenate.

Use nonnegative rectangle and polygon multiplicities. Read transition counts from long sides and match the supply and use of every short-side type. With $d_p$ polygons, $r$ rectangles and $h'$ mixed arcs counted on one side, minimize
\[
 -2(d_p-r-h').
\]
Each band and each interval gluing lowers Euler characteristic by one. Circle gluings cost zero. A polygon repeating a state splits there into two polygons preserving every prescribed count and increasing $d_p$. Simple circuits suffice.

\emph{From surfaces to the program.}
After the long-arc replacements, take inverse images of generator midpoints in each rose. Compress circular components by caps at the midpoint and discard closed local components, null in a surface with boundary. This does not lower the Euler characteristic retained: a separating compression detaching a closed component of genus $j$ gains $2j$ after discarding it, and a nonseparating compression gains two. Inverse arcs yield bands. The remaining regions map into the tree cut open at the midpoints. Replace each boundary of a region by a separate filled disc. This can only increase Euler characteristic. Splitting repeated states preserves the linear constraints. Divide all counts by the representative's multiplier.

\emph{From the program to surfaces.}
Clear denominators in a rational solution and glue short sides by type, mapping the polygons to the rose vertex. The resulting oriented surfaces have allowed cyclic words on the boundary. Transfer the maps to the pieces by homotopy equivalence, using collars to realize the specified paths exactly, including constant blocks. A local disc cannot have pure boundary by incompressibility.

Apply Lemma~\ref{ra:cover} to pure boundaries, using copies for a common multiplier on all local components, including discs. The annulus case is valid because two pure ends have equal absolute degrees by conjugacy and length. Covers of mixed boundaries only repeat their cycles. Pair opposite pure boundaries on the same side first and push their seams into the piece. The remaining pure degrees on the two sides are opposite, now matchable individually. Glue mixed arcs independently by opposite types. The endpoint rule forces each resulting boundary to read a nonzero power of a single mark. Thus no global disc occurs. Every component using an arc has marked boundary, and components made only from pieces with pure boundaries have nonpositive Euler characteristic. There are no spheres. The cellular equation gives the prescribed multiple of the class, and the normalized cost equals the objective.

\emph{Size.}
Instead of enumerating simple circuits, use one nonnegative circulation on the short-side graph for each state $s$. Sum the flows for the matching equations and count as $d_p$ the sum over $s$ of the outgoing flow at $s$ in its own circulation. Assign any simple circuit to a state on it. Conversely decompose each circulation into simple circuits. Those through its designated state count once, and the others can be reassigned to a state on them, improving the objective without changing any matching equation. The reconstructed surface therefore costs at most the value of the flow solution, with equality at the optimum.

The number of expanded transitions is $H=O_S((\ell+1)^2(K+1)^2)$, since each pair of endpoints allows $2K+1$ windings of word length $O_S(K+1)$. There are $O(H^2)$ rectangle types and $O(H^3)$ flow variables. The entries are counts and signed windings of polynomial bit length.

The constructions give feasibility and \eqref{ra:error} for rational classes by rational linear programming. A negative cost for real data would give one for rational data by rational polyhedrality of the joint constraints. Addition and reversal give a finite seminorm $U_K$, so \eqref{ra:error} holds on $V$. Exactness for a common $K$ is equivalent to the criterion in Theorem~\ref{ra:stab}: an exact program gives rational polyhedrality and extremals by reconstruction. Conversely, cut extremal surfaces for finitely many rational cone generators transversely and take the largest individual arc winding in absolute value. Lemma~\ref{ra:winding} bounds a normalized sum, which by itself gives no such common cutoff.

\subsection{Separation of short geodesics}\label{ra:sep}
Let $\lambda_j$ be the length of $\omega_j$, $R_0=\max_j\lambda_j$ and $\sigma$ the systole of $S$. We need an estimate simultaneous in the coefficients. For related geometric separation arguments see \cite[Section 5]{raCF}.

\begin{lemma}\label{ra:separation}
There is a constant $C_S$ independent of the marks such that
\[
 \sum_j\lambda_j |(Db)_j|\le C_S(1+R_0)p(\alpha).
\]
\end{lemma}
\begin{proof}
Put $T_0=2R_0$ and choose $0<\rho<\min(1,\sigma/10)$. On unit vectors use the metric
\[
 d_*(v,w)=\sup_{|t|\le T_0}d_S(c_v(t),c_w(t)),
\]
where $c_v$ is the unit geodesic starting with velocity $v$. Distinct oriented periodic orbits in our list, including reversals, are at distance at least $\rho$. Otherwise lift two such segments to axes $x,y$ keeping the distance below $\rho$. A nearby lift is unique once the first is chosen, since distinct translates of a point are at distance at least $\sigma$, so it varies continuously. Let $P,Q$ advance on these axes by periods $a,b$ respectively. Since $a+b\le T_0$, the point $Qx(0)$ lies within $2\rho$ of $x(b)$, and $PQx(0)$ within $2\rho$ of $x(a+b)$. The same holds for $QPx(0)=Qx(a)$. Thus $PQ=QP$. Commuting hyperbolic translations have the same axis. Opposite directions give distance at least $2T_0-\rho$ at time $T_0$, leaving only the same oriented orbit.

If $Db\ne0$, orient the primitives with nonzero coefficients according to their signs. Let $E_+$ be the union of the chosen orbits and $E_-$ their reversals. The function
\[
 f(v)=\frac{\min(\rho,d_*(v,E_-))-\min(\rho,d_*(v,E_+))}{\rho}
\]
is odd under reversal, equals one on $E_+$, has modulus at most one and is $2/\rho$-Lipschitz. Integrate it on the velocities of straightened edges, assigning zero to constant edges. The resulting cochain $u$ need not be bounded.

To estimate $\delta u$, split the sides of a lifted triangle according to its comparison tripod. At a vertex with adjacent lengths $a,b$, opposite length $c$ and angle $\theta$, compare the two outward segments of length $r=(a+b-c)/2$. The cosine law gives
\[
 \sin^2(\theta/2)=\frac{\cosh c-\cosh(a-b)}{2\sinh a\sinh b},
 \qquad \sin(\theta/2)\le3e^{-r},
\]
using $a,b\ge r$ for $r\ge1$ and the trivial bound otherwise. At parameter $z$ on the two extended lines their distance $d$ satisfies $\sinh(d/2)=\sinh|z|\sin(\theta/2)$. Thus at $0\le t\le r$ the velocities have $d_*$-distance at most $3e^{t+T_0-r}$. Oddness gives cancellation up to
\[
 \int_0^r\min(2,6e^{t+T_0-r}/\rho)\,dt\le 2T_0+6/\rho,
\]
by separating off the last $T_0$ units. Sum over the three vertices. Collinear triangles give zero by additivity.

Projecting first from the cylinder with geodesic marks, $\delta u$ vanishes on peripheral triangles by the same additivity. It is a bounded relative cocycle. Its evaluation is the boundary integral $\sum_j\lambda_j|(Db)_j|$, proving the estimate.
\end{proof}

\subsection{A stopping rule in the bit model}\label{ra:time}
\begin{proof}[Proof of Theorem~\ref{ra:scheme}]
Retain one marked index per primitive block. By subtracting annuli project to the complement of $\ker p$ where all other boundary coefficients vanish. On this complement $B(b)\le\sum_j|(Db)_j|$. As $\lambda_j\ge\sigma$ and $R_0=O_S(\ell+1)$, Lemma~\ref{ra:separation} gives
\[
 B(b)\le C'_S(\ell+1)p(\alpha).
\]
To avoid geometric constants in the stopping rule compute on this complement
\[
 D_K=\sum_i(4n_i+\ell_i)\max_{U_K(\alpha)\le1}|b_i|.
\]
Each maximum takes two programs. Since $p\le U_K$ and the weights sum to $O_S(\ell+1)$, we have $D_K=O_S((\ell+1)^2)$. By homogeneity $4N+L\le D_K U_K$. Hence \eqref{ra:error} gives
\[
 U_K\le\frac{K+3}{K+1-D_K}\,p\qquad(K+1>D_K).
\]
Double $K$ from one until the denominator is positive and the factor at most $1+\epsilon$. This takes $K=O_S((\ell+1)^2/\epsilon)$. Restore the kernel by free variables. All programs have polynomial encoding length and we use polynomial-time rational linear programming. Neither the degrees of the auxiliary covers nor the number of vertices of the projected ball enters this bound.

Here are the details for constructing the projection. Test conjugacy of $g_i^a$ and $g_j^b$ for nonzero signed exponents of modulus at most $C''_S(\ell+1)$. This suffices since the exponent on a primitive is bounded by the path length divided by $\sigma$, and one may interchange the two exponents for commensurable curves. A constant can be fixed using the generator lengths and a positive lower bound on the injectivity radius of the fixed surface. Conjugacy with a witness takes polynomial time in a fixed hyperbolic group \cite[Theorem 1]{raBH}. Each successful test yields the signed ratio and an annulus with boundary $ae_i-be_j$, here using coordinate vectors.

For its absolute coordinate fill the conjugacy word by Dehn reduction and identify the conjugating sides. The standard surface relator satisfies the small cancellation condition $C'(1/6)$ since pieces have length at most one. Each signed use of the relator contributes one cell of each kind with that sign after subdivision along $d$. Thus the signed sum computes the common cellular multiplicity in polynomial time. Crossing detours cancel and do not change this count. The marked degrees and the common cell multiplicity enter the program as right hand sides. Thus the same constraint matrix works for every relative class. For the fibre minimum only the signed ratios are needed.
\end{proof}

For a single word in the commutator subgroup an additive error $\epsilon$ in stable commutator length needs only $K=O_S((\ell+1)/\epsilon)$. Omit the absolute coordinate constraint. Pairing inverse letters of a word of zero exponent sums gives a surface of genus at most $\ell+1$, so $P=4(\ell+1)$ bounds the minimum of $p$ on the degree-one fibre. Take $2P+4N(1)+L(1)\le4\epsilon(K+1)$ in \eqref{ra:error}. Trivial words can be removed beforehand by Dehn reduction and membership in the commutator subgroup tested by abelianization. These approximations do not decide rationality of the exact value.

\section{Prescribed norms for filling curves}\label{rb:transfer}

The disjoint cut in Proposition~\ref{ra:disjoint} gives no information for a single filling curve. We now construct lists in which every curve fills and the entire relative norm is explicit. A closed curve fills if it has positive geometric intersection with every essential simple closed curve.

\begin{theorem}\label{rb:main}
Let $S$ have genus two. For every sequence of odd integers $h_i\ge3$ there are oriented filling geodesics $\gamma_i$ on $S$, null in integral homology, neither proper powers nor pairwise commensurable, with the following property. For every finite sublist the relative seminorm is
\[
 p(\alpha)=\max\left\{|A(\alpha)|,\,2\sum_i h_i|b_i|\right\},
 \qquad b=\partial\alpha .
\]
Every rational class has an extremal surface with all individual boundary degrees of absolute value one. Moreover
\[
 \operatorname{scl}\left(\sum_i b_i\gamma_i\right)
 =\tfrac12\sum_i h_i|b_i|,\qquad
 \operatorname{cl}(\gamma_i^r)=\lfloor rh_i/2\rfloor+1\quad(r\ge1).
\]
\end{theorem}

Thus the completion of chains modulo the kernel of stable commutator length contains an isometric copy of $\ell^1(\mathbb N)$ with unit vectors $2\gamma_i/h_i$. For each finite sublist Theorem~\ref{ra:stab} gives stabilization. In the coordinates $(A,b)$ the displayed formula itself needs only one auxiliary variable $u_i\ge\pm b_i$ per curve and the constraints $t\ge\pm A$, $t\ge2\sum_i h_i u_i$ for the quantity minimized. This size bound concerns evaluation, not the lengths of the words.

\subsection{A sign test}\label{rb:sign}
Suppose each geodesic $\beta_i$ on a closed oriented hyperbolic surface $Y$ has a lift of degree $d_i>0$ to a simple separating curve in some finite cover, possibly different for each index. Suppose its two sides both have Euler characteristic $-q_i$ and put $w_i=q_i/d_i$. Then $[\beta_i]=0$ since $H_1(Y;\mathbb Z)$ is torsion-free.

\begin{proposition}\label{rb:criterion}
For a finite list the following are equivalent:
\begin{enumerate}
\item $p(\alpha)=\max\{|A(\alpha)|,2\sum_iw_i|b_i|\}$ for every relative class.
\item $\operatorname{scl}(\sum_i\sigma_i\beta_i)=\tfrac12\sum_iw_i$ for every sign vector $\sigma$.
\item For every such vector there is a homogeneous quasimorphism $\phi$ on $\pi_1 Y$ of defect at most one with $\phi(\beta_i)=\sigma_i w_i$.
\end{enumerate}
In this case rational classes have extremal surfaces with individual boundary degrees of absolute value $d_i$ over mark $i$.
\end{proposition}
\begin{proof}
Orient the two sides to induce the same boundary, project and divide by $d_i$. By Gauss--Bonnet these give coordinates $(\pm2w_i,e_i)$ at cost $2w_i$. In particular $\operatorname{scl}(\beta_i)\le w_i/2$, also in any quotient. Minimizing the proposed formula over $A$ gives the second condition. By Bavard duality for chains \cite{b7}, the supremum of the evaluation on a signed sum at defect at most one is twice its stable commutator length. It is attained: subtract homomorphisms to normalize a maximizing sequence to zero on the standard generators, a basis in abelianization. Values on each word are then bounded by its length, so take a diagonal limit. Equality on the signed sum forces equality on every term since $|\phi(\beta_i)|\le w_i$.

Conversely choose the signs of $b$. Duality and area give the two lower bounds. Split $|b_i|$ between the two projected sides, reversing both if needed. This realizes every area in the interval of radius $2\sum_iw_i|b_i|$ at that cost. For larger absolute areas add the appropriate multiple of $[Y]$. The coordinates determine the class and rational data allow rational splittings, hence surfaces after clearing denominators.
\end{proof}

Fix a homomorphism to a free group of finite rank. One can decide whether, for each sign vector, there exists a certificate in the third condition obtained by pulling back a homogeneous quasimorphism of defect at most one on the free group. Apply the second test to the images, using free-group linear programming \cite{b7} and the same compactness argument on a free basis. Global reversal halves the number of tests.

More generally, for marks with homological relations take finitely many homomorphisms $\rho_j$ to finite-rank free groups and suppose
\[
 Q(b)=4\max_j\operatorname{scl}\left(\sum_i b_i\rho_j(\beta_i)\right)
\]
is a norm on $W$. Its ball $P$ is a computable rational polytope. The formula $p=\max(|A|,Q)$ with rational extremals holds precisely when both $(1,v)$ and $(-1,v)$ have surfaces of normalized cost at most one for every vertex $v$ of $P$. Indeed the lower bounds put the ball inside $[-1,1]\times P$, and convex combinations of its vertices give the reverse inclusion, rationally for rational data. For $W=0$ use just $[Y]$. One can search for the witnesses by enumerating triangulated surfaces and simplicial maps of pairs to a triangulated mapping cylinder after subdivision. Simplicial approximation and the area computation in Section~\ref{ra:relative} guarantee termination on success only.

\subsection{A separating curve and a free quotient}
Write $S$ as two one-holed tori joined along $D$, with
\[
 D=y^{-1}xyx^{-1},\qquad D^{-1}=d^{-1}cdc^{-1}.
\]
Put $X=x^{-1}$ and $Y=y^{-1}$ in words. We use the separating simple curve
\[
 E=xDd^{-1}yDc^{-1}X dD^{-1}Yc .
\]
Here is a construction verifying the word and the topology. Mark points $0,\ldots,7$ in order on the first boundary. In a square torus with a small disc removed at the vertex, take two parallel copies of each of the two cutting arcs. The ends in order read $x,x,y,y,X,X,Y,Y$. Match opposite blocks in reverse order, giving directed arcs
\[
 (0,5),\ (1,4),\ (2,7),\ (3,6)
\]
with letters $x,x,y,y$. On the other torus replace each index $i$ by $4-i$ modulo eight and use $c,c,d,d$. Alternating between tori gives the single circuit
\[
 0,5,2,7,4,1,6,3,0 .
\]
Collapse the first boundary except for $7\to0$, of value $D$. The parallel strips identify copies and the remaining disc gives $DxYXy=1$. The corresponding gap in the second torus is $5\to4$ of value $D^{-1}$. To use the first tree, read a second-side arc from $i$ to $j$ of letter $v$ as $t_i^{-1}vt_j$, where $t_i=D^{-1}$ for $i>4$ and $t_i=1$ otherwise. This kills the second gap and gives $D^{-1}$ to $0\to7$. Reading the circuit gives $E$. The arcs are essential, excluding bigons with $D$, and all complementary regions are discs. Thus $E,D$ fill. The zero abelianization of $E$ shows it separates.

Let $E_k$ be obtained by conjugating $c,d$ by $D^k$, a power of a twist about $D$. Any two distinct $E_k$ fill together. Indeed, after untwisting one of them a simple curve disjoint from $E$ and its nonzero twist would also miss $D$ by the single-twist intersection inequality \cite{rbPrimer}. Define $\rho:\pi_1 S\to F(x,y)$ by fixing $x,y$ and sending
\[
 c\longmapsto C=XyXyX,\qquad d\longmapsto F=yX .
\]
Free reduction gives $F^{-1}CFC^{-1}=D^{-1}$. The pair is a basis, since $X=CF^{-2}$ and $y=Fx$. The resulting isomorphism of the two free groups reverses the peripheral element, so it is induced by an orientation-reversing homeomorphism of the one-holed tori by Dehn--Nielsen--Baer \cite{rbPrimer}. For based loops a residual conjugation centralizing the boundary is a power of it and is realized by a boundary twist. Consequently $\rho$ is inclusion of the boundary of the handlebody $T\times[0,1]$ followed by projection to the one-holed torus $T$.

\subsection{All signs from one parameter}
Put $W_k=\rho(E_k)$. Represent $x,y$ by the matrices
\[
 x=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 y_t=\begin{pmatrix}1+t^2&-t\\-t&1\end{pmatrix}.
\]
They are positive definite of determinant one. Use angle divided by $\pi$ on the projective circle. The positive scalar product of a vector with its image selects lifts of the two generators with displacement of modulus less than $1/2$.

For an increasing lift $f$ commuting with integral translations the translation number $\tau(f)=\lim_n f^n(0)/n$ is homogeneous, conjugacy invariant and of defect at most one. Indeed the oscillation of displacement is less than one by monotonicity and periodicity. The maximal and minimal displacements of the iterates are subadditive and superadditive respectively, giving the limit within one of every displacement. Conjugacy invariance follows since lifts have bounded displacement. Write $(fg)^n$ as a product of $f^n$ and $n$ conjugates of $g$. Estimating each displacement within one of its translation number and dividing by $n$ gives the defect bound.

At $t=1$ the translation numbers of $W_0,W_1$ are $-1,+1$. We give the integer check. Apply letters right to left to $(1,0)$ and count signed crossings $j$ of the negative real ray, with argument in $(-\pi,\pi]$. For a step $(p,q)\to(u,v)$ add one if $q\ge0>v$ and $pv-qu>0$, subtract one if $q<0\le v$ and $pv-qu<0$, and otherwise do nothing. Each step changes the angle by less than $\pi/2$. Multiplication gives
\[
\begin{array}{c|r|r|r|r}
 k&\operatorname{tr}W_k&p&q&j\\ \hline
 0&-34&-9599&-6762&0\\
 1&-15309607822&-30007732103&-20381011308&1
\end{array}
\]
The negative hyperbolic eigenvalues force odd integral translation numbers. The displacements lie in $(2j-1,2j-1/2)$, proving the claim. Hyperbolicity and these values persist near $t=1$.

Now $\operatorname{tr}D=2-t^2(1+t)^2$. Just below one, $D$ is elliptic with strictly varying projective rotation number $\theta$. On a small interior interval use $\theta$ as parameter and conjugate $D$ continuously to a rotation by moving its fixed point in the upper half-plane to $\mathrm i$. In the conjugations of $C,F$ replace $D^k$ by the conjugate back of rotation through parameter $u=k\theta\bmod1$. The lift of the conjugator is immaterial because integral translations are central. The resulting lifted word varies continuously in $(\theta,u)$. At an interior $\theta_0$ the two values at $u=0,\theta_0$ persist on rectangles $J\times I_-$ and $J\times I_+$ respectively, by persistence of the hyperbolic fixed lines. Take $J$ a closed interval and $I_\pm$ disjoint closed arcs, all of positive length.

Choose increasing positive multiples $k_i$ of the respective $h_i$ with
\[
 k_1|J|>2,\qquad
 k_{i+1}\min(|I_-|,|I_+|)>2k_i.
\]
For any sign sequence $J$ contains a full inverse interval of $I_{\sigma_1}$ under multiplication by $k_1$. Its length $|I_{\sigma_1}|/k_1$ ensures it contains a full inverse interval for the next sign. Nested compactness gives a single parameter realizing
\[
 \phi_\sigma(W_{k_i})=\sigma_i\quad\text{for all }i
\]
by translation number on the free group. The rectangles can be found by testing small rational boxes with interval arithmetic for the strict trace and displacement bounds. No limiting parameter is needed to choose the integers. Proposition~\ref{rb:criterion} already gives the norm formula with all weights one for the separating curves $E_{k_i}$, which fill in pairs.

\subsection{Making each curve fill}
\begin{proof}[Proof of Theorem~\ref{rb:main}]
Take three arcs of a truncated ideal triangulation of $T$. The products of these arcs with the interval are meridian discs whose boundaries form a pants decomposition $\mathcal M$ of $S$. Indeed the two complementary hexagons double along the boundary intervals to pairs of pants. Each disc is nonseparating since cutting along its arc gives an annulus. All three boundary curves are killed by $\rho$.

Each $E_{k_i}$ meets every meridian in $\mathcal M$. Otherwise it could be pushed into the solid torus obtained by cutting the handlebody along the corresponding disc. Its image would lie in a cyclic free factor, since reattaching a handle recovers the handlebody. Zero homology would then imply trivial image, contrary to the translation numbers. Thus $E_{k_i}$ and $\mathcal M$ fill, as every essential simple curve missing the pants decomposition is parallel to a cuff.

Fix $h=h_i$ and $k=k_i$. Map the free group to the dihedral group of order $2h$ acting on $\mathbb Z/h$ by $x(j)=j+1$, $y(j)=-j$. Then $D$ acts by translation through $-2$, so $D^k$ acts trivially. The word $W_0$ reduces to $xYxxxYXXyXyX$, conjugate to $x^2YX^2y$. Thus $W_k$ acts by translation through $\pm4$, generating the rotations since $h$ is odd.

In the degree $h$ cover $S_h$ given by this action composed with $\rho$, the full inverse image of $E_k$ is one simple curve $B$ of degree $h$. Each side downstairs has connected inverse image since every component has boundary and only one boundary lies over $E_k$. Thus $B$ separates two sides of Euler characteristic $-h$. The meridians lift with degree one. Choose one lift of each in $S_h$ and apply the third power of the product of their positive twists to $B$. Straighten to a geodesic $B'$ and let $\gamma_i$ be its projection parametrized by one circuit of $B'$. Each twist inserts only conjugates of elements killed by $\rho$, so
\[
 \rho(\gamma_i)\ \text{is conjugate to}\ W_k^h .
\]
This construction does not require the twists to descend to $S$. Proposition~\ref{rb:criterion} applies with $d_i=1$ and the simultaneous translation certificates multiplied in value by $h_i$. This proves the norm and stable length formulas and the assertion about extremals. Independent signs exclude conjugacy of any nonzero powers for distinct indices.

\emph{Filling.}
Let $R$ be the regular cover given by the kernel of the dihedral quotient, a double cover of $S_h$. Write $\mathcal B,\mathcal L$ for the full inverse images in $R$ of $E_k,\mathcal M$. There are two components of $\mathcal B$, each stabilized by all rotations because the monodromy of $E_k$ generates that subgroup. Let $\mathcal F$ be the inverse image of the three chosen lifts. Over each meridian it contains two of the $2h$ copies, exchanged by the reflection of the double cover. The dihedral action on copies over that meridian is free and transitive. The two copies thus lie in distinct rotation orbits, so $\mathcal F\cap r\mathcal F=\varnothing$ for every nonidentity rotation $r$.

For a subcollection $P$ of $\mathcal L$ write $T_P$ for the product of its positive twists. Since collars lift with degree one, the full inverse image of $\gamma_i$ contains the geodesic representatives of $T_P^3\mathcal B$ for every dihedral translate $P$ of $\mathcal F$. Suppose an essential simple curve $\delta$ misses this family. For any two translates $P,Q$ put $z=T_P^{-3}\delta$. Then
\[
 i(z,\mathcal B)=i(T_Q^{-3}T_P^3 z,\mathcal B)=0.
\]
Ivanov's multitwist inequality in the mixed-sign form of \cite[Lemma 3.2]{rbIvanov}, summed over components, gives
\[
 i(T_Q^{-3}T_P^3 z,\mathcal B)
 \ge \sum_{w\in P\triangle Q}(3-2)i(z,w)i(w,\mathcal B)-i(z,\mathcal B).
\]
Each $w$ in $\mathcal L$ meets $\mathcal B$ and belongs to some such symmetric difference by transitivity. As all twists preserve $\mathcal L$ componentwise, $i(\delta,w)=i(z,w)=0$ for every $w$. Hence $\delta$ misses $\mathcal B$ as well. This is impossible since $\mathcal B,\mathcal L$ cut $R$ into discs. An essential simple curve missing $\gamma_i$ downstairs would have essential simple lifts missing the full inverse image.

\emph{Primitivity.}
A lift $Z$ of $B'$ in $R$ is the straightening of $T_{\mathcal F}^3 B_0$ for some component $B_0$ of $\mathcal B$. It has degree one since the dihedral monodromy of $\gamma_i$ is trivial. If $\gamma_i=g^l$ with $l>1$, the dihedral image $r$ of the root stabilizes $Z$, as the root travels along the same axis. If $r=1$, the simple curve $Z$ would itself be a proper power. Otherwise note that $\rho(g)$ commutes with a conjugate of $W_k^h\ne1$ in the free group. Its centralizer is cyclic and contains the corresponding conjugate of $W_k$. The dihedral image of this centralizer is therefore cyclic and contains all rotations, so equals the rotation subgroup as $h\ge3$.

It follows that $rB_0=B_0$ and $T_{\mathcal F}^3B_0=T_{r\mathcal F}^3B_0$ up to isotopy. The same multitwist bound now gives
\[
 0\ge\sum_{w\in\mathcal F\triangle r\mathcal F} i(B_0,w)^2.
\]
But $B_0$ projects onto $B$, and $B$ meets every selected lift since it is the full inverse image of $E_k$. Hence some member of $\mathcal F$ meets $B_0$, whereas $r\mathcal F$ is disjoint from $\mathcal F$.

\emph{Powers.}
A genus $g'$ surface with one boundary reading $\gamma_i^r$ gives $2g'-1\ge rh_i$ by stable length. Conversely take one of the two sides of $B'$ and map its first handle generators to translation by one and reflection on $\mathbb Z/r$, the others to the identity. The connected cover has peripheral permutation translation by $\pm2$. For odd $r$ it has one boundary. For even $r$ attach a pair of pants mapped into the circle to join the two degree $r/2$ boundaries. The genera are $(rh_i+1)/2$ and $rh_i/2+1$ respectively.
\end{proof}

There is also simultaneous interpolation. On homogeneous quasimorphisms modulo homomorphisms the map
\[
 \phi\longmapsto(\phi(\gamma_i)/h_i)_i
\]
takes the closed unit ball for defect onto the closed unit ball of $\ell^\infty$, even using only pullbacks from $F(x,y)$. Contractivity follows from the individual stable lengths. On the first $n$ coordinates take a convex combination of the sign certificates for the vertices of the finite cube. Subtract a homomorphism on the free group to normalize both generator values to zero. A diagonal subsequence as in Proposition~\ref{rb:criterion} gives the required interpolant. This asserts no linear choice of interpolants.

\subsection{Simple curves in every even genus}
The same construction before twisting the meridians gives an infinite list of pairwise filling simple separating curves on a single surface of any even genus $h+1$. Indeed take every $h_i=h$ for odd $h\ge3$. Then the dihedral cover of degree $h$ is the same at every step. Each full preimage is connected, and any pair cuts the cover into discs since this holds downstairs. Restricting the simultaneous quasimorphisms multiplies the certified values by $h$. Proposition~\ref{rb:criterion} gives the same formula with all weights $h$. For $h=1$ use the original simple curves and the signs constructed on the base.

\subsection{An explicit family in higher genus}

One can also keep the surface fixed and obtain individual filling curves without selecting any rotation parameter. The two covers in the following construction play different roles. One supplies a separating curve and the other makes its projection lift in a single circuit.

\begin{proposition}
For odd $h\ge1$ there is a surface of genus $3h+1$ carrying, for each $m=3+18t$, $t\ge0$ integral, a primitive filling curve $\xi$ with
\[
 p=\max(|A|,2q|b|),\qquad \operatorname{scl}(\xi)=q/2,\qquad
 \operatorname{cl}(\xi^r)=\lfloor rq/2\rfloor+1,\qquad q=3hm .
\]
Rational classes have extremals of individual boundary degree one in absolute value.
\end{proposition}

\begin{proof}
Double a regular hyperbolic square with angles $\pi/3$. The orbifold group is
\[
 \Pi=\langle a,b,c,d\mid a^3=b^3=c^3=d^3=abcd=1\rangle .
\]
Let $U=ab,V=bc$ be the doubles of segments joining opposite side midpoints. They cross twice and cut off four discs with one cone each. Close the two parts of $V$ along the arc of $U$ adjacent to the sectors of $b,c$, using inverse connecting paths, to read $b,c$. Thus crossings before $b$ and before $c$ have opposite signs. Put
\[
 N=9h,\quad k=3+8hs,\quad
 \gamma=U^k bcb U^{-k} c(bc)^{m-2}\qquad(s\ge0\text{ integral}).
\]

On $m$ sheets numbered from zero use $(a,b,c,d)=(P^{-1},P,Q,Q^{-1})$. Let $P$ cycle consecutive triples in order. Start $Q$ at $(0\,1\,2)$ and enlarge from size $i$ to $i+6$ by replacing its last triple $(x,y,z)$ by
\[
 (x,y,i),\quad(z,i+1,i+3),\quad(i+2,i+4,i+5).
\]
In $PQ$ the arrows from $y,z$ become paths through $i+1,i+4,i+3$ and $i+2,i+5,i$, respectively, to their old targets. Thus $PQ$ remains a single cycle and $PQP(2)=2$ since $Q(0)=1$. All cone permutations are free of order three. The full lift $D$ of $V$ is a separating circle with sides of Euler characteristic $-m/3$ by the orbifold Euler characteristic. Each lift of $U$ has degree one and meets $D$ twice. Starting on sheet two, the crossings before and after $bcb$ lie on the same lift $W$ of $U$ by the identity for $PQP$ (also for its inverse). Twisting $D$ along $W$ therefore gives a simple degree-one elevation of $\gamma$.

For the other cover take sheets $(i,j)\in\{0,\ldots,8\}\times\mathbb Z/h$. On $i$ let $a,b,c$ act respectively by
\[
 (012)(345)(678),\quad(051)(236)(478),\quad(047)(168)(235).
\]
On $j$ they act by $j+u_i,v_i j,w_i j$ with the old index $i$, where
\[
 \begin{aligned}
 u&=(-1,0,1,0,0,0,0,0,0),\\
 v&=(1,-1,-1,-1,-1,-1,1,-1,1),\\
 w&=(-1,1,1,-1,1,-1,-1,-1,-1).
 \end{aligned}
\]
Set $d=(abc)^{-1}$. Composing right to left, all cone permutations are free of order three, $V^9=1$ and $U^4$ fixes $i$. Thus $U^8$ translates each fibre and $U^{8h}=1$. It suffices to compute $\gamma$ for $m=k=3$. It acts by $(025167843)$ on $i$ and $\gamma^9(0,j)=(0,j-2)$. All these affine checks require only $j=0,1$ before reduction. Hence the cover is connected of genus $1+N/3$, and $\gamma$ lifts to one circuit $\xi$ of degree $N$.

To check primitivity split $\Pi$ along $U$ as two copies of $C_3*C_3$ amalgamated over $\langle U\rangle$. This subgroup is malnormal in each vertex group. In the free product tree the axis stabilizer acts faithfully by triviality of edge stabilizers, has no reflections since there is no two-torsion, and $U$ has minimal translation length two. Intersecting a conjugate nontrivially forces the axes to agree. Now write the cyclically reduced syllables of $\gamma$ as $U^{e_i}s_i$ with $s_i$ alternately $b,c$. In the amalgam tree the axis edges are $p_i\langle U\rangle$ for successive prefixes $p_i$. A proper root would shift by an even $0<l<2m$, giving
\[
 U^{a_i+e_i}s_i=U^{e_{i+l}}s_iU^{a_{i+1}}
\]
for integers $a_i$. Malnormality forces $a_{i+1}=0$ throughout, contradicting uniqueness of the exponent $k$. The centralizer of $\gamma^N$ acts by discrete translations along its hyperbolic axis and is generated by $\gamma$. Its first positive power in the second covering subgroup is $\gamma^N$, proving primitivity there.

In the regular cover from the kernel of the first action let $\mathcal D,\mathcal W$ be the full preimages of $V,U$. Their complementary regions are discs. The preimage of $W$ is a proper nonempty subset of $\mathcal W$, and all its deck translates give multitwists of $\mathcal D$ above $\gamma$. Each component of $\mathcal W$ meets $\mathcal D$ and lies in a symmetric difference of two translates. The mixed-sign argument of Theorem~\ref{rb:main}, with $k-2\ge1$, proves that these lifts fill. This persists in a common finite cover with the second surface, where all these lifts lie over $\xi$. Hence $\xi$ fills.

In the diagonal action on the product of the two sheet sets the twisted separating curve has just one lift of degree $N$, projecting once onto $\xi$. Its two sides are connected since every component has boundary. Both have Euler characteristic $-Nm/3=-q$. Finally project to $C_3*C_3$ by taking $a=b^{-1},d=c^{-1}$. The image of $\xi$ is conjugate to $(bc)^{mN}$. Counting $b,c$ positively and their inverses negatively on reduced words has defect at most three, since at most one syllable merges after cancellation. Homogenization has defect at most six and value $2mN$ on the image. Division by six supplies the certificate of Proposition~\ref{rb:criterion}. The same covering argument for powers as in Theorem~\ref{rb:main} completes the proof.
\end{proof}

\section*{Exactness and open questions}

For one class in a product of surfaces we now have three choices. Theorem~\ref{t5.2} uses the area coordinates and all the ranked trees. If the class is supported across two blocks in degree four, Theorem~\ref{t9.3} uses just sign matrices. If the factors are given by hyperbolic presentations, Theorem~\ref{t19.1} works without recognizing surfaces.

Why does the first construction yield equality? At fixed arity the finite set of types stays the same as the recovery probability tends to one. The limiting retraction still takes values in the same finite-dimensional space. In the metric construction the radius grows with the accuracy. Even a sequence of rational polytopes approximating a ball with arbitrarily small relative error need not have a polyhedral limit. In the relative program the loss has another source. A local solution can be glued, but global competitors need not respect the cells used for gluing.

\begin{enumerate}
\item Which other boundary actions admit finite types with asymptotically consistent realizations and recovery of cochains? Computing the homology of the type complex is a separate requirement.
\item Can one obtain a substantially smaller explicit radius in Section~\ref{s22} by avoiding the search for the probability law of Lemma~\ref{t4.2}? Theorem~\ref{t11.1} limits the size reductions possible for simultaneous programs.
\item What is the greatest loss from using only products of two surfaces? Theorem~\ref{t9.5} and Corollary~\ref{t8.5} give
\[
 \frac{10}{9}\le\sup_{r\ge2,\ x\ne0}\frac{D_2(x)}{N_{r,2}(x)}
 \le\frac32(\sqrt5-1).
\]
The lower bound comes from a cycle, the upper bound from individual simplices. A common coboundary correction as in Section 8 might improve the latter.
\item Does $C_k^{1/k}/k$ converge? Theorem~\ref{t25.1} bounds it away from zero and infinity.
\end{enumerate}

\appendix
\section{Finite checks in degree four}
Run the \suppfile{finite-linear-programs-simplicial-seminorms/verify_simplicial_seminorms.py}{Python verifier} \texttt{anc/verify\_simplicial\_seminorms.py} from the source archive with Python 3.10 or later, with assertions enabled. It uses only the standard library.

For the two-row cycle the program compares signed face orbits, retaining the split as well as the cyclic order. It evaluates the alternating cup product in units of $1/120$. For the twelve cyclic orders it sums the conjugates of $(a+\sqrt5 b)(a+\sqrt5 b)^t$ with permutation signs. If an entry is $P+\sqrt5 Q$, multiplication by $\sqrt5-1$ gives $(5Q-P)+\sqrt5(P-Q)$. All 144 entries have $P=Q$ and constant term equal to 100 times the unnormalized cup sum.

For four factors, permutations are transitive on each support type. Vertex signs realize every sign change with positive product around a cycle, and on triangles one also uses the global sign. Thus it suffices to check a single tangent cone of each type. Five active rows with a nonzero vector of signed minors and a sixth active row pairing nontrivially with it certify rank six. The three ray counts are $16,15,16$.

For the pentagon the boundary vanishes in signed orbits. The ten cup numerators are
\[
 (0,-320,320,0,-320,0,320,0,0,320).
\]
For the positive orthant the verifier appends the right hand side as the last column of each system of five equations. Dividing the first five signed minors by the negative of the last gives its unique solution whenever the last minor is nonzero. Of the 22 feasible vertices only $(2/3,\ldots,2/3)$ is fractional.

\section{Verification of the three-factor estimates}
The \suppfile{finite-linear-programs-simplicial-seminorms-proof.zip}{verification archive} and the source directory \texttt{anc/} contain the checks for both appendices. Run with assertions enabled under Python 3.10 or later.
\begin{enumerate}
\item Run \suppfile{finite-linear-programs-simplicial-seminorms/filling.py}{\texttt{filling.py}} for Lemma~\ref{ee:finite}. The certificate consists of two lists of pairs (index, coefficient) in the script. For the input chain to Theorem~\ref{ee:bound} use the exact mass, pairing and boundary in \cite[Section 5]{b4}, reproducible with the scripts and weights archived there.
\item Run \suppfile{finite-linear-programs-simplicial-seminorms/profiles.py}{\texttt{profiles.py}} with NumPy for Theorem~\ref{ee:three} and the interchange test. The common table is \suppfile{finite-linear-programs-simplicial-seminorms/base.csv}{\texttt{base.csv}}. Each of the eight files \texttt{profile}\suppfile{finite-linear-programs-simplicial-seminorms/profile0.json.gz}{0}, \suppfile{finite-linear-programs-simplicial-seminorms/profile1.json.gz}{1}, \suppfile{finite-linear-programs-simplicial-seminorms/profile2.json.gz}{2}, \suppfile{finite-linear-programs-simplicial-seminorms/profile3.json.gz}{3}, \suppfile{finite-linear-programs-simplicial-seminorms/profile4.json.gz}{4}, \suppfile{finite-linear-programs-simplicial-seminorms/profile5.json.gz}{5}, \suppfile{finite-linear-programs-simplicial-seminorms/profile6.json.gz}{6}, \suppfile{finite-linear-programs-simplicial-seminorms/profile7.json.gz}{7} contains four rows of the form $((i,b,d),J,c_J)$ with the indices $J$ of nonzero corrections and their values. The index $i$ denotes an order type in enumeration order starting at zero, with $-2$ for the unconditional inequality and $-1$ for the complement. The script reads both compressed and uncompressed JSON. It prints exact fractions for all endpoints.
\end{enumerate}

\end{document}